\documentclass[11pt]{article}
\usepackage{publication_style}
\RequirePackage{amsmath,amssymb,amsthm,mathtools}
\newtheorem{theorem}{Theorem}[section]

\hypersetup{
  pdftitle={Diffusion Contrast and the Size of Enzyme Networks},
  pdfauthor={Kerem Kat},
  pdfsubject={Enzyme networks, diffusion contrast, Hopf bifurcation and enzyme sharing}
}

\newtheorem*{sizeprinciple}{Theorem A}

\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Ima}{\operatorname{Im}}

\newcommand{\eps}{\varepsilon}

\title{Diffusion Contrast and the Size of Enzyme Networks}
\author{Kerem Kat\\[2pt]\small Independent Researcher\\\small\texttt{keremkat@gmail.com}\\
  \small\href{https://orcid.org/0009-0005-5871-5185}{ORCID iD 0009-0005-5871-5185}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Suppose the ratio of largest to smallest diffusivity is below
$1+\eta$. How many substrate states does an enzyme network need
for stable standing waves to bifurcate at a simple Hopf point?
We study mass-action networks on strongly
connected directed graphs, with reversible binding and irreversible
catalysis. When each conversion uses its own enzyme, the minimum
number of states is $C_*/\eta+B_*/\sqrt{\eta}+O(1)$ as
$\eta\downarrow0$. A geometric bound on an eigenvector gives the
lower estimate even for linear growth. Bidirectional cycles realize
both terms through supercritical Hopf bifurcation on a Neumann
interval. For each sufficiently large number of states, linear growth
and stable onset have the same unattained contrast infimum. We compute
it by minimizing over an angle and an integer. Bounding catalytic rate ratios
multiplies $B_*$ by $\sqrt2$, and identical primitive rates suffice
for this modified law. If just two directed edges may
share an enzyme, three substrate states suffice for every $\eta>0$,
even when each complex diffuses more slowly than its free partners.
\end{abstract}

\section{Introduction}

When every species diffuses at the same rate $d$, a spatial mode
of squared wave number $m>0$ shifts each eigenvalue of the reaction
Jacobian $J$ to the left by $md$. How close to equal diffusion
can a network come and still produce stable waves at Hopf onset?
Two substrate states suffice if the diffusivities can differ widely.
As the diffusivities approach equality, the required number of states
diverges for private enzymes. Sharing one enzyme between two
conversions can remove this divergence.

Consider a finite strongly connected directed graph on $n$ substrate
states. Each conversion uses reversible binding followed by irreversible
catalysis. Its enzyme is \emph{private}, meaning that it serves only
that directed edge. Opposite directions use different enzymes. Let
$D$ be the positive diagonal diffusion matrix and write
$R=\max_X d_X/\min_X d_X$ for the contrast over all species $X$.

On the no-flux interval $(0,\pi)$ we seek positive standing waves
born at a simple supercritical Hopf bifurcation with leading spatial
mode $\cos x$. Stability is local and orbital, with conserved masses
fixed. For $\eta>0$ let $N(\eta)$ be the least $n$ admitting such a
stable onset at $R<1+\eta$. We may choose the graph, rates and masses
anew for each $\eta$. Only diffusion varies through the bifurcation.

\begin{sizeprinciple}[Size required for nearly equal diffusion]
For the class above,
\[
 N(\eta)=\frac{C_*}{\eta}+\frac{B_*}{\sqrt{\eta}}+O(1)
 \qquad(\eta\downarrow0),
\]
where $2<C_*<3\pi/4$ and $B_*=K_*/\sqrt{C_*}>0$. The constants are given in
Theorems~\ref{thm:spiral-contrast} and~\ref{thm:contrast-correction}.
The same two terms apply if we ask only for a growing nonconstant
linear mode, or restrict the stable wave construction to simple
bidirectional cycles with $5n$ species and two diffusivities.
\end{sizeprinciple}

\paragraph{How the bounds meet.}
Fix $n$ and minimize the excess contrast $R-1$. A left eigenvector
of a nondecaying mode assigns a point in the complex plane to each
substrate. As we rotate a line, the point with largest projection
changes at most $n$ times. The spectral equations constrain the
angles over which each point can remain extremal. This gives $C_*$
(Section~\ref{sec:spiral-contrast}). Counting the changes needed
to close one full turn gives a sharper bound
(Section~\ref{sec:exact-contrast-infimum}).

To approach it we divide a bidirectional cycle into two paths.
One accumulates phase through successive conversions. The other
uses substrates and complexes to approximate a delay. A scalar
equation isolates one spatial mode and determines its cubic sign.
Restoring finite positive rates gives stable crossings arbitrarily
close to the bound. The optimal delay uses order $\sqrt n$ states,
which accounts for the second term in Theorem~A
(Section~\ref{sec:finite-size-contrast}).

\paragraph{Which graphs suffice?}
With unrestricted contrast, every strongly connected graph with at
least two vertices admits stable onset. For the two-state cycle,
Sections~\ref{sec:pdehopf}--\ref{sec:one-site-isolation} give a
necessary and sufficient test for any six assigned mobilities.
With just two speeds it requires $R>7+4\sqrt3$ and a specific
assignment. Inserting fast catalytic steps and restoring the remaining
edges extends the construction to every such graph
(Theorem~\ref{thm:private-topology}).

At small contrast the direction of the edges matters. Even over
all sizes, the contrast infimum for unidirectional rings is two
(Section~\ref{sec:private-ring-contrast}). Adding the reverse edges
lowers it to one (Section~\ref{sec:bidirectional}). The appendices
give separate bounds for cycles with uniform kinetics in each
direction and for paths without a closing edge.

\paragraph{How much do catalytic rates matter?}
Under a fixed bound on catalytic rate ratios,
Theorem~\ref{thm:comparable-catalysis} replaces $B_*$
by $\sqrt2 B_*$. The loss comes from how much delay one closing
edge can supply. Even identical primitive rates attain the modified
law if concentrations and enzyme totals are free to vary.

\paragraph{What does one shared enzyme change?}
On a five-edge graph with three substrates, letting two edges use one enzyme
already permits stable waves arbitrarily close to equal diffusion
(Theorem~\ref{thm:shared-pair-wave}). At the other extreme a single
enzyme serving every edge rules out positive nonconstant periodic
solutions (Proposition~\ref{prop:common-catalyst}). We specify
the change of conservation laws in Section~\ref{sec:shared-pair-wave}.

\paragraph{Relation to previous work.}
Among random kinetic Jacobians admitting stationary Turing instability,
Haas and Goldstein~\cite[Figs.~2--3]{HaasGoldstein2021} found numerically that the
fraction with small diffusion thresholds increases with the number
of species. For four to six species they restricted the search to
two diffusivities. For oscillatory instability in three components,
Hata et~al.~\cite{HataNakaoMikhailov2014} give sufficient conditions on a fixed
Jacobian and two diffusivities as the third diffusivity increases.
Here the reaction graph constrains the Jacobian. We minimize the
contrast over realizable kinetics and count substrate states, allowing
arbitrarily many enzymes. With private enzymes stationary instability is
excluded. The bounds therefore concern oscillatory onset, and the
upper bounds include nonlinear stability.

In a four-state, two-site system with distinct enzymes,
Sugai et~al.~\cite[Supplemental Experimental Procedures, (5.1)--(5.4)]{SugaiOdeUeda2017}
study exclusion of Turing patterns under a Michaelis--Menten
approximation. They also report instability for three states when
only the kinase or only the phosphatase is shared. Here we retain
the enzyme complexes as diffusing species and separate stationary
from oscillatory instability on arbitrary strongly connected graphs
with private enzymes. Enzyme sharing also occurs
in the double phosphorylation network.
Conradi et~al.~\cite[Theorem~3.5]{ConradiMinchevaUecker2026} study destabilization
at long wavelengths in that nine-species system. Our construction in
Section~\ref{sec:shared-pair-wave} asks how little sharing suffices
for stable waves at arbitrarily small diffusion contrast.

\paragraph{Why spatial oscillation is possible.}
For the two-state enzymatic futile cycle,
Angeli and Sontag~\cite[Corollary~3.3 and the application on pp.~137--138]{AngeliSontag2008}
prove global chemical convergence by monotonicity in reaction
coordinates. For all graphs with private enzymes a conservative linear
equation for the difference from equilibrium gives exponential
convergence and excludes spatially varying stationary profiles
(Theorem~\ref{thm:private-graph}). Diffusion can preserve contraction
under a weighted logarithmic norm bound on the full reaction field
\cite[Theorem~3]{AminzareSontag2012}. Here the contraction uses
conserved totals. A nonconstant spatial mode can redistribute
those totals locally, so only the homogeneous mode is restricted
to the mass tangent. The equal-diffusion shift of
Villar-Sep{\'u}lveda and Champneys~\cite[Theorem~3]{VillarSepulvedaChampneys2023} still applies to
the full spectrum, including its conservation zeros.

\setcounter{tocdepth}{1}
\makeatletter
{\small\renewcommand*\l@section{\@dottedtocline{1}{0em}{1.7em}}\tableofcontents}
\makeatother

\section{Directed substrate graphs with private enzymes}
\label{sec:private-graph}

Let a finite strongly connected directed graph have $n$ vertices $i$ and
edges $e:i\to j$. Parallel edges and loops are allowed. Each edge has its own
free enzyme and its own complex, with reactions
\[
 S_i+E_e\ \mathop{\rightleftharpoons}^{a_e}_{b_e}\ C_e
         \ \xrightarrow{k_e}\ S_j+E_e,
 \qquad a_e,b_e,k_e>0.
\]
Use mass action and constant positive diagonal diffusion $D$ with
entries $d_X$ indexed by species $X$. For the PDE take a connected
bounded smooth domain with homogeneous Neumann conditions.
Write $\langle\cdot\rangle$ for normalized spatial integration or
the identity in the ODE. Fix positive masses
\[
 M=\left\langle\sum_i S_i+\sum_e C_e\right\rangle,\qquad
 R_e=\langle E_e+C_e\rangle .
\]
Each enzyme must occur on just its assigned edge. The two opposite
edges on two vertices give the one-site modification cycle. In a
multisite chain with shared enzymes the private totals $R_e$
would generally fail to be conserved.

Explicitly, on $e:i\to j$ put $F_e=a_e S_i E_e$. The field
$\mathcal F$ consists of
\[
 \mathcal F_{C_e}=F_e-(b_e+k_e)C_e=-\mathcal F_{E_e},\qquad
 \mathcal F_{S_i}=\sum_{e:\,j\to i} k_e C_e+
          \sum_{e:\,i\to j}(b_e C_e-F_e).
\]
The PDE for the concentration vector $c$ is
$c_t=D\Delta c+\mathcal F(c)$, and the ODE omits the diffusion term.
The affine constraints on the averages specify the mass leaf.
The displayed conservation laws are complete. Indeed any conserved
linear functional must assign to $C_e$ the sum of its coefficients
on $S_i$ and $E_e$ by binding, and likewise on $S_j$ and $E_e$ by
catalysis. Strong connectivity therefore gives one common coefficient
on substrates, and the enzyme coefficients may be chosen independently.

\begin{theorem}[Private enzymes and the type of instability]
\label{thm:private-graph}
The following conclusions hold on every such
mass leaf.
\begin{enumerate}[label=(\roman*)]
\item There is one nonnegative homogeneous equilibrium. It is
strictly positive and attracts every nonnegative ODE trajectory
exponentially. Its reaction linearization on the mass tangent
space is Hurwitz.
\item Every classical nonnegative stationary solution of the PDE
is that equilibrium. For its full reaction Jacobian $J$ and every
$\mu>0$, all coefficients of $\det(zI-J+\mu D)$ in $z$ are strictly
positive. Hence any nonconstant linear mode with nonnegative
growth must have nonzero temporal frequency.
\item If $d_{E_e}=d_{C_e}$ on each edge, every solution from
nonnegative continuous data exists globally and converges
exponentially in the uniform norm to the same equilibrium.
Different edges may have different diffusivities, and the $d_{S_i}$
are unrestricted positive numbers.
\end{enumerate}
\end{theorem}

\subsection{Effective totals and positive propagation}

First consider auxiliary constants $r_e,h_e>0$ and eliminate
$E_e=r_e-h_e C_e$ in the substrate and complex reaction equations.
Writing $F_e=a_e S_i E_e$ on $e:i\to j$, the reduced vector field $f$ is
\[
 f_{S_i}=\sum_{e:\,j\to i} k_e C_e+
          \sum_{e:\,i\to j}(b_e C_e-F_e),\qquad
 f_{C_e}=F_e-(b_e+k_e)C_e .
\]
There is a homogeneous zero of $f$ with total substrate $M$.
Indeed, on the compact convex set
\[
 S_i\ge0,\quad 0\le C_e\le r_e/h_e,\quad
 \sum_i S_i+\sum_e C_e=M
\]
the map $I+\epsilon f$ preserves the set for all sufficiently small
$\epsilon>0$. Each loss is at most a fixed multiple of its source,
and $F_e\le a_e M h_e(r_e/h_e-C_e)$ protects the upper faces.
Brouwer's theorem gives the zero. No complex can attain its upper
bound there. If a substrate vanishes, all incoming complexes vanish,
hence all its predecessor substrates vanish. Strong connectivity
and the complex equations would give $M=0$. Thus the zero, denoted
by stars, has all species positive.

For any other state with the same effective constants let $U$ be the
vector of substrate and complex differences from this zero. On each
edge use the exact identity
\[
 S_i E_e-S_i^* E_e^*
   = E_e^*(S_i-S_i^*)-h_e S_i(C_e-C_e^*).
\]
Consequently $f(S,C)=A U$ for a matrix $A$ with zero column sums
and nonnegative off-diagonal entries. Regard its columns as outgoing
rates. Each edge contributes the transfers
\[
 S_i\xrightarrow{a_e E_e^*} C_e,\qquad
 C_e\xrightarrow{b_e+a_e h_e S_i} S_i,\qquad
 C_e\xrightarrow{k_e} S_j .
\]
For a single vertex without edges the dynamics are pure heat diffusion
and the assertions hold directly. Otherwise the first and last transfers form a strongly connected
graph on the enlarged vertex set. Their rates have a common positive
lower bound.

\begin{lemma}[Contraction for conservative transfers]
\label{lem:private-graph-contraction}
Suppose the substrate profiles above are
nonnegative and bounded in space and time. Let $P(t,s)$ be the
propagator of $U_t=D_0\Delta U+A(x,t)U$, where $D_0$ is the
substrate and complex part of $D$. The ODE version omits diffusion.
With $\|U\|_1=\langle\sum_l|U_l|\rangle$ it is nonexpansive.
There are $\eta>0$ and $B<\infty$ independent of $s$ such that
\[
 \|P(s+1,s)U\|_\infty\le B\|U\|_1,\qquad
 \|P(s+1,s)U\|_1\le(1-\eta)\|U\|_1
 \quad\text{if }\left\langle\sum_l U_l\right\rangle=0 .
\]
The first bound also holds without the zero-sum condition.
\end{lemma}

\begin{proof}
Choose $b$ with $A+bI$ entrywise nonnegative and bounded, and expand
the propagator by iterated Duhamel with this matrix, multiplying by
$e^{-b(t-s)}$. The terms are positive operators. Total integral is
preserved by the zero column sums and no-flux boundary conditions,
giving nonexpansion for signed inputs as well.

At time one every path of transfers with prescribed intervening
durations $\tau_l$ has heat factors with times $d_l\tau_l$.
After bounding the multiplication factors by constants, the heat
operators compose to the scalar Neumann heat operator at time
$\sum_l d_l\tau_l\in[\min d_l,\max d_l]$. On this compact positive
time interval its kernel relative to normalized volume has positive
minimum and finite maximum by continuity and strict heat positivity
on the connected closed domain. For the ODE the kernel is one.
If there are $N$ coordinates and each multiplication entry is at
most $K$, the terms of order $m$ have at most $N^m$ paths per
pair and time simplex volume $1/m!$. Summing gives a uniform kernel
upper bound. For the lower bound select one directed path of length
$m\le N-1$ between each pair, using just the fixed transfers with
common lower bound $\delta>0$. Its contribution is at least the
heat kernel minimum times $e^{-b}\delta^m/m!$. Include the empty
path at equal endpoints. Thus each kernel entry exceeds some
$\eta/N>0$. Subtract the constant kernel with all entries $\eta/N$.
The remainder is positive and retains mass $1-\eta$ per unit
input, and the subtracted operator kills zero-total inputs.
\end{proof}

\subsection{The return to physical masses}

\begin{proof}[Proof of Theorem~\ref{thm:private-graph}, dynamical assertions]
For the ODE take $r_e=R_e$, $h_e=1$. The physical mass polytope
is invariant by nonnegativity of the gains at zero and the
conservation laws. The exact difference identity gives the linear
evolution of the lemma along each trajectory. Its total difference
vanishes, proving exponential convergence and uniqueness. At the
equilibrium itself the reduced derivative is $A$ evaluated there.
The same contraction on zero-total vectors gives the Hurwitz
assertion, since fixing the private enzyme totals eliminates just
the enzyme coordinates.

At a stationary PDE solution, adding the enzyme and complex equations
gives $\Delta(d_{E_e}E_e+d_{C_e}C_e)=0$. This weighted sum is constant
by the Neumann conditions. Divide it by $d_{E_e}$ to get $r_e>0$,
and set $h_e=d_{C_e}/d_{E_e}$. Construct the homogeneous comparison
zero with these effective constants and the actual $M$. The difference
has zero total integral and satisfies $D_0\Delta U+A(x)U=0$.
Freezing this matrix field gives $P(1,0)U=U$, impossible by the
lemma unless $U=0$. Each enzyme is then constant as well, so the
original totals identify the physical equilibrium.

Finally, under the matching assumption in (iii), $E_e+C_e$ solves
the scalar heat equation. These totals bound the enzymes and complexes
and converge uniformly and exponentially to $R_e$ by heat smoothing
and the positive Neumann spectral gap. The PDE preserves nonnegativity
by the signs of the reactions on the coordinate faces. The gains to
each substrate are bounded by a constant, so comparison prevents
finite-time blowup. Moreover, after time one the mild equation on the
preceding unit interval bounds every $S_i$ uniformly by a heat kernel
upper bound times $M$ plus its gain bound. These estimates give global
classical solutions for positive times by the local semilinear heat
equation theory.

Use the physical equilibrium and $h_e=1$ in the difference identity.
In addition to the linear evolution it gives the forcing
\[
 g=\sum_{e:\,i\to j} a_e S_i(E_e+C_e-R_e)
             (\mathbf e_{C_e}-\mathbf e_{S_i}),
\]
where $\mathbf e_l$ are coordinate vectors. This term has zero total
and is uniformly $O(e^{-\lambda t})$ for some $\lambda>0$. Hence
\[
 \|U(t+1)\|_1\le(1-\eta)\|U(t)\|_1+O(e^{-\lambda t}).
\]
Iteration gives exponential decay, with any smaller positive rate
than both $\lambda$ and $-\log(1-\eta)$. On a final unit interval
apply the first estimate in Lemma~\ref{lem:private-graph-contraction}
to the initial difference. The forcing term obeys the corresponding
uniform decay since the propagator has bounded uniform norm on
intervals of length at most one by the same Duhamel expansion.
Recover the free enzymes by subtraction from their heat evolutions.
\end{proof}

\subsection{A positive forest polynomial for every nonconstant mode}

\begin{proof}[Proof of Theorem~\ref{thm:private-graph}, determinant assertion]
Let $q_X=z+\mu d_X$, $x_e=a_e E_e^*$ and $y_e=a_e S_i^*$.
In $zI-J+\mu D$ add each complex row to the corresponding enzyme
row. The new row is $q_{E_e}\delta E_e+q_{C_e}\delta C_e$.
Eliminate these enzyme variables and multiply each remaining
complex column by $q_{E_e}$, accounting for the entire determinant
of the eliminated diagonal block. This computation over rational
functions gives a polynomial identity, including at the zeros of
the pivots.

The resulting matrix has a column for each substrate and complex.
A killing term at $v$ contributes its weight times $\mathbf e_v$
to column $v$. An edge $v\to w$ contributes its weight times
$\mathbf e_v-\mathbf e_w$ to that column. The complete weights are
\[
\begin{array}{c|c}
 \text{term}&\text{weight}\\ \hline
 \text{killing at }S_i&q_{S_i}\\
 \text{killing at }C_e&q_{C_e}q_{E_e}\\
 S_i\to C_e&x_e\\
 C_e\to S_i&b_e q_{E_e}+y_e q_{C_e}\\
 C_e\to S_j&k_e q_{E_e}
\end{array}
\]
Expand by multilinearity, choosing one term per column. A directed
cycle among the chosen edges gives determinant zero because its
column vectors sum to zero after extracting weights. Every acyclic
choice ends at killing terms. Ordering vertices towards these roots
gives a triangular matrix with unit diagonal after extracting
weights. Thus each surviving forest contributes its weight product
with positive sign. All weights have nonnegative coefficients in
$z,\mu$ and the positive parameters. The choice of killing at every
vertex already contributes $\prod_X(z+\mu d_X)$, proving strict
coefficient positivity for $\mu>0$.
\end{proof}

The forest test excludes real nonnegative eigenvalues, while the
contraction proof excludes nonconstant stationary solutions at any
amplitude. The two arguments apply even when a complex conjugate
pair is unstable. In a shared-enzyme chain the elimination would
couple different edges, so the private column expansion does not
yield a stationary exclusion there.

\subsection{What changes if all edges share one enzyme?}

\begin{proposition}[A common catalyst]\label{prop:common-catalyst}
If every $E_e$ is replaced by the same species $E$, a strongly
connected graph with at least one edge has no positive nonconstant
time-periodic solution for any positive diagonal diffusion.
\end{proposition}
\begin{proof}
We use the entropy dissipation identity for complex balance
\cite[Proposition~2.1]{DesvillettesFellnerTang2017}. The point to
check here is that the prescribed masses admit a balanced equilibrium.
The reaction graph on the formal complexes $S_i+E$ and $C_e$ is
strongly connected. Choose a positive stationary vector $\pi$
for its linear rate matrix, which exists by irreducibility of the
finite Markov chain. Thus the incoming and outgoing fluxes agree at
every formal complex.
Write $A=\sum_i\pi_{S_i+E}$ and $B=\sum_e\pi_{C_e}$.
For total enzyme $R$ and substrate $M$, choose $0<r<R/B$ from
\[
 M=rB+\frac{rA}{R-rB}.
\]
The right side increases strictly from zero to infinity. Taking
$C_e^*=r\pi_{C_e}$, $E^*=R-rB$ and $S_i^*=r\pi_{S_i+E}/E^*$
balances flux at each formal complex.

For the concentration vector $c$, put $p_X=c_X/c_X^*$ and
$p^y=\prod_X p_X^{y_X}$ for each formal complex $y$.
Differentiate the spatial integral of
$\sum_X(c_X\log p_X-c_X+c_X^*)$ and integrate by parts.
Its negative derivative is the integral of
\[
 \sum_X d_X |\nabla c_X|^2/c_X+
 \sum_{y\to z} F^*_{yz}
 \left(p^y\log(p^y/p^z)-p^y+p^z\right),
\]
where $F^*_{yz}$ denotes the equilibrium reaction flux. The last
two terms in parentheses cancel after summation by flux balance.
Both sums are nonnegative. Periodicity forces spatial constancy
and equality of monomial ratios across every reaction, hence
zero net reaction by the same balance. This argument uses a single
common enzyme throughout. It does not cover two shared enzymes
acting on different edge sets.
\end{proof}

\section{How many substrate states does linear onset require?}
\label{sec:graph-size}

For an arbitrary directed graph in our class we give two bounds
on the diffusion contrast $R$. The first exploits the length of the
longest simple cycle and is strongest when these cycles are short.
The second gives a bound of order $1/n$ on $R-1$ for every graph,
using a different representation of the same spectral equation.

\subsection{A bound using directed cycles}

\begin{theorem}[Uniform exclusion at fixed substrate count]
\label{thm:private-size}
Let $n\ge2$ count substrate vertices, and let
$\ell$ be the greatest number of distinct vertices on a simple
directed substrate cycle. Set $R=\max_X d_X/\min_X d_X$.
For every choice of positive kinetics and masses,
\[
 R-1\le \frac{1}{n}\min\{1,\pi/\ell\}
 \quad\Longrightarrow\quad
 J-\mu D\ \text{is Hurwitz for every }\mu>0.
\]
In particular $R-1\le\min\{1/n,\pi/n^2\}$ suffices regardless of
the number of edges. This is a linear exclusion, with no assertion
of optimal constants.
\end{theorem}

\begin{proof}
Suppose $z$ is an eigenvalue with $\Rea z\ge0$. By conjugation
and Theorem~\ref{thm:private-graph} take $\omega=\Ima z>0$.
Put $a=\Rea z+\mu\min_X d_X$, $\gamma=\arctan(a/\omega)$.
Then $q_X=z+\mu d_X$ has argument in $(0,\pi/2-\gamma]$.
The spread $\alpha$ of these arguments satisfies
\[
 \alpha\le\arctan(Ra/\omega)-\arctan(a/\omega)
 \le (R-1)\frac{a\omega}{a^2+\omega^2}
 \le (R-1)\min\{\gamma,1/2\}.
\]
The middle bound uses concavity. For $R>1$ it is strict.

Eliminate the free enzymes as above, this time leaving the complex
columns unscaled. The equation for a nonzero vector $u$ on substrates
and complexes is
\[
 (\operatorname{diag}(q_v)+L)u=0.
\]
Here $L$ is the column Laplacian with directed weights
$x_e$ from $S_i$ to $C_e$, and
$r_e=b_e+y_e q_{C_e}/q_{E_e}$ and $k_e$ from $C_e$ to $S_i$
and $S_j$, respectively. Divide all tree and cycle products below
by the same number $\prod_e(r_e+k_e)$. Each of
\[
 \frac{r_e}{r_e+k_e},\qquad \frac{k_e}{r_e+k_e},\qquad
 \frac{1}{r_e+k_e}
\]
has absolute argument at most $\alpha$, since $\arg(r_e+k_e)$
lies between zero and $\arg r_e$.

\emph{Why the edge count drops out.}
Let $\mathcal T_v$ consist of directed spanning trees pointing to
$v$. Each nonroot vertex has one outgoing edge. If $a_{ij}$ denotes
the weight of an individual directed transition $i\to j$, put
\[
 c(T)=\frac{\prod_{i\to j\text{ in }T}a_{ij}}
                 {\prod_e(r_e+k_e)},\qquad
 w_v=\sum_{T\in\mathcal T_v}c(T).
\]
Treat parallel transitions as distinct. A complex with no
incoming binding edge in the tree can choose either exit freely
unless it is the root. Summing the two choices cancels its denominator.
Indeed, changing the exit of a nonroot complex with no incoming edge
only reattaches a leaf. It cannot change any other vertex's path to
the root. The sum over its exits contributes exactly
$(r_e+k_e)/(r_e+k_e)=1$, independently for all such leaves.
For a substrate root there are $n-1$ binding edges. For a complex
root there are $n$, one entering the root since a tree is connected
and has more than one vertex. Thus at most $n$ factors with nonzero
argument remain in each grouped product, including any root denominator.
Strong connectivity supplies a tree for every root. Consequently
$w_v\ne0$, $|\arg w_v|\le n\alpha<\gamma$ and
$\Rea(q_v w_v)>0$.

\emph{How cycles control the remaining phase.}
Write $u_v=w_v t_v$ and multiply the equation on the left by $t^*$.
The diagonal contributes strictly positive real part. By the column
convention for $L$ the other term is
\[
 t^*Lu=\sum_v\sum_{T\in\mathcal T_v}\sum_{v\to j}
 c(T)a_{vj}\bigl(|t_v|^2-\overline{t_j}t_v\bigr).
\]
In each summand add the edge $v\to j$ to the tree rooted at $v$.
This gives a spanning directed graph with one cycle, all other
vertices pointing towards it. Conversely cutting any cycle edge
recovers a rooted tree and the added edge. Thus each such graph
contributes its normalized product times
\[
 \sum_{v\to j\text{ on the cycle}}
      (|t_v|^2-\overline{t_j}t_v).
\]
Again sum freely over the exits of every complex with no incoming
binding edge. These choices do not affect the cycle. Exactly $n$
binding edges remain, so the grouped product has absolute argument
at most $n\alpha\le\pi/(2\ell)$.

A cycle of length $p$ has $2\le p\le2\ell$, including the two-edge
binding returns. The cyclic shift on its vertices is unitary.
In Fourier coordinates the displayed sum is a nonnegative linear
combination of $1-\exp(2\pi i j/p)$, hence lies in the sector of
absolute angle at most $\pi/2-\pi/p$ about the positive ray, or
is zero. Every rotated contribution therefore has nonnegative real
part. This contradicts the strictly positive diagonal contribution.
\end{proof}

\subsection{A bound using one distance function per substrate}

The cycle estimate loses a factor of order $n$ when the longest
cycle has length proportional to $n$. We can avoid this loss by
transposing the spectral equation. The resulting error from unequal
enzyme and complex mobilities is supported on complexes, each of
which receives only one incoming binding edge.

\begin{theorem}[A rate-independent inverse size bound]
\label{thm:private-inverse-size}
For every graph of Theorem~\ref{thm:private-graph}
with $n$ substrate vertices, if $J-\mu D$ has an eigenvalue in the
closed right half-plane for any $\mu>0$, then
\[
 R-1>\frac{1}{2n}.
\]
\end{theorem}

\begin{proof}
We estimate the error caused by the diffusion contrast in two ways.
At a largest component of a transposed eigenvector, the error must
offset at least one unit of damping after normalization. To bound it
from above, we group all complexes that bind the same substrate.
A single distance estimate will control each group.

Put $\delta=R-1$. Use the unscaled complex columns of the previous
proof and transpose the reduced equation. Divide the entire equation,
including all transition rates, by $\Rea z+\mu\min_X d_X$ and
denote the rescaled quantities by the same symbols. Thus
$q_v=a_v+i\omega$ with $1\le a_v\le 1+\delta$ and
$s=\sqrt{1+\omega^2}$. Replace $r_e$ by $r_e^0=b_e+y_e$.
Let $Q$ be the resulting real row generator, so
$(Qt)_v=\sum_w Q_{vw}(t_w-t_v)$, with nonnegative off-diagonal
rates. A nonzero left null vector of the original reduced matrix,
written as a column $t$, satisfies
\[
 (\operatorname{diag}(q)-Q)t=f,\qquad
 f_{S_i}=0,\qquad
 f_{C_e}=y_e\frac{q_{C_e}-q_{E_e}}{q_{E_e}}(t_{S_i}-t_{C_e})
 \quad(e:i\to j).
\]
In particular $|f_{C_e}|\le(\delta/s)y_e|t_{S_i}-t_{C_e}|$.

Normalize $\max_v|t_v|=|t_o|=1$ and define the row
$\rho=\mathbf e_o^T(\operatorname{diag}(a)-Q)^{-1}$.
The inverse is nonnegative by the minimum principle at a negative
minimum, and is nonsingular by strict diagonal dominance. Thus
$\sum_v\rho_v a_v=1$. At each vertex project the equation onto the
unit direction of $t_v$, using zero at a zero component. Convexity
of the modulus gives $(\operatorname{diag}(a)-Q)|t|\le |f|$
componentwise. Consequently
\[
 B:=\sum_v\rho_v |f_v|\ge1.
\]
In particular $\delta>0$, since otherwise $f=0$.

For each substrate $S_i$ set $F_i(v)=|t_v-t_{S_i}|$. Let $g_v$
be real orthogonal projection onto the direction of $t_v-t_{S_i}$,
as a signed scalar, and zero when the difference vanishes.
Convexity gives $(QF_i)_v\ge g_v((Qt)_v)$, with the entire
nonnegative outgoing sum retained as slack at $S_i$. Therefore
\[
\begin{aligned}
 \rho_{S_i}\sum_{e:i\to j}x_e F_i(C_e)
 &\le \sum_v\rho_v\big((QF_i)_v-g_v((Qt)_v)\big)\\
 &=-F_i(o)+\sum_v\rho_v
       \big(-g_v(q_v t_{S_i})+g_v(f_v)\big)\\
 &\le -F_i(o)+s+B .
\end{aligned}
\]
Indeed $g_v(q_v(t_v-t_{S_i}))=a_v F_i(v)$, and
$|q_v|\le s a_v$. This is where the same imaginary part at every
vertex matters.

Each complex has only one incoming binding edge. Its column in
the equation defining $\rho$ gives
\[
 \rho_{C_e}(a_{C_e}+r_e^0+k_e)=\rho_{S_i}x_e+\mathbf1_{o=C_e}.
\]
Multiplying by $F_i(C_e)$ and summing over edges costs at most
$\sum_i F_i(o)$ for the indicator terms, even if the maximizing
vertex is a complex. The negative terms above pay this cost. Since
$B>0$, there is at least one strictly positive weighted difference.
Using $y_e<a_{C_e}+r_e^0+k_e$ yields
\[
 B<\frac{\delta}{s}\,n(s+B),\qquad
 1<n\delta\left(\frac1B+\frac1s\right)\le 2n\delta .
\]
This proves the assertion independently of all rates and edge counts.
\end{proof}

For short cycles Theorem~\ref{thm:private-size} can give a better
constant. For unrestricted graphs the second proof gives the
correct order, as quantified in Theorem~\ref{thm:contrast-correction}.

\section{Hopf bifurcation with the masses fixed}
\label{sec:pdehopf}

From now on take the interval $(0,\pi)$ with Neumann conditions,
except where we specify the circle of length $2\pi$. Let $Z$ have
as its rows the mass covectors in Section~\ref{sec:private-graph}.
For deviations $u$ from a positive equilibrium write
\[
 u_t=D\partial_{xx}u+Ju+\tfrac12 H(u,u),\qquad
 X=\{u\in L^2:Z\langle u\rangle=0\}.
\]
The Hessian $H$ is a constant symmetric bilinear map, since only
association is nonlinear. The modal matrices are $L_k=J-k^2D$.
On the mean mode take $L_0=J|_{\ker Z}$ throughout. A multiplier
of diffusion, when present, is included in $D$ in this section.

\begin{proposition}[Local reduction and stability]\label{prop:pdehopf}
Suppose the data vary smoothly, the matrix $L_1$ has a simple pair
$\pm i\omega$ with $\omega>0$ crossing transversely in one parameter,
and the remaining spectrum on $X$ is strictly stable.
There is an attracting local reduction of any prescribed finite
smoothness in $H^1\cap X$. For Neumann conditions it has real
dimension two. Normalize eigenvectors of $L_1$ for $i\omega$ by
$p^Tq=1$, with $p^T$ the left row. In the coordinate with first-order
profile $(zq+\bar z\bar q)\cos x$, write $c_3$ for the coefficient
of $z|z|^2$ in Hopf normal form. With $b=H(q,\bar q)$, $d=H(q,q)$,
\begin{equation}\label{eq:cosine-cubic}
\begin{aligned}
 c_3=\tfrac14 p^T\big[&
 -2H(q,L_0^{-1}b)-H(q,L_2^{-1}b)\\
 &+H(\bar q,(2i\omega I-L_0)^{-1}d)
 +\tfrac12H(\bar q,(2i\omega I-L_2)^{-1}d)\big].
\end{aligned}
\end{equation}
A negative real part gives positive standing stripes on the side
of positive linear growth, locally exponentially orbitally stable
on their mass leaf. A positive real part gives unstable stripes on
the other side. On the circle the same spectral hypotheses on the
matrices give an $O(2)$-equivariant reduction of real dimension four,
whose reflection-fixed subsystem has the Neumann coefficient above.
\end{proposition}

\begin{proof}
Both the reaction and the spatially integrated diffusion preserve
$X$. Only the mean is constrained, and $ZH=0$. The linearization
on $X$ with the corresponding $H^2$ boundary conditions generates
an analytic semigroup with compact resolvent by the Fourier expansion
and bounded perturbation by $J$. Its shifted square-root domain is
$H^1\cap X$. The nonlinear term is smooth there because $H^1$ is
an algebra in one dimension. The real parts on mode $k$ are bounded
above by $\|J\|_2-k^2\min_j D_{jj}$. This gives a uniform stable gap
on the complement for nearby parameters, by continuity on the
finitely many remaining modes. In the simple Neumann case no other
integer multiple of $i\omega$ lies in the spectrum. These conditions
give the parabolic Hopf bifurcation \cite[Theorem~I.8.2]{Kielhofer2012}.

For the dynamical assertion use the local invariant manifold
construction of Henry~\cite[Theorems~6.1.2 and~6.1.7, Corollary~6.1.5]{Henry1981}. The spectral
projection is a smooth finite-mode projection. For each required
order, shrink the parameter neighborhood so that the growth bound
in either time direction on its range, multiplied by that order,
lies below the complementary decay rate. A smooth cutoff in the
squared $H^1$ norm makes the nonlinear Lipschitz bound arbitrarily
small. The semigroups also have the required smooth dependence on
the parameters. Indeed, differentiating the mode exponentials by
Duhamel gives bounds on high modes by a polynomial in
$t(1+k^2)$ times $\exp(-c k^2t)$ for some $c>0$, uniformly
for $t\ge0$. This gives the local attracting graph and exponential
decay transverse to it. On the circle the two spatial harmonics
$e^{\pm ix}$ double the dimension. The projection, cutoff and
graph construction commute with reflection and translation.
Even periodic profiles restrict to Neumann profiles.

On the Neumann center manifold the quadratic forcing has only
spatial modes zero and two, since $\cos^2x=(1+\cos 2x)/2$.
The mean and second spatial coefficients multiplying $|z|^2$
are $-L_k^{-1}b/2$ for $k=0,2$. Those multiplying $z^2$ are
$(2i\omega I-L_k)^{-1}d/4$. Pair these responses with the
first-order profile using $H$, project by $p^T$ and use the factor
$1/2$ of the first cosine in $\cos x\cos 2x$. This gives
\eqref{eq:cosine-cubic}. Equivalently, if some linear variables are
eliminated analytically, the resonant projection is the residue of
the corresponding resolvent. For a scalar equation $D(z)u=f$ with
a simple zero at $z_*$ this divides the forcing by $D'(z_*)$,
as follows by taking the Laurent coefficient at that pole.

With $\lambda$ the real part of the critical eigenvalue as local
parameter, the radial equation to leading orders is
$\dot r=r(\lambda+\Rea(c_3)r^2+o(|\lambda|+r^2))$.
The nonzero small branch has radial exponent
$2\Rea(c_3)r^2+o(r^2)$. The transverse gap transfers this stability
test to the PDE. Time translation supplies the neutral direction.
The embedding of $H^1$ into continuous functions keeps sufficiently
small solutions positive, and the leading harmonic makes them
spatially nonconstant.
\end{proof}

\section{A sharp mobility test for an isolated one-site wave onset}
\label{sec:one-site-isolation}

The single-site modification cycle has two opposite arrows between two
substrate states. For this graph we can decide linear feasibility from
the six mobilities alone. First we reduce the spectral problem to a phase
inequality. We then eliminate frequency from this inequality and finally
construct a supercritical crossing whenever the strict test holds.

On arm $j=0,1$ let $a_j,e_j,b_j$ denote the positive diffusivities of
$S_j,E_j,C_j$, respectively. In this section the kinetic constants are
$k_j^+$ for binding, $u_j$ for unbinding and $c_j$ for catalysis.
Write $x_j=k_j^+E_j^*$ and $y_j=k_j^+S_j^*$ for the two derivatives
of the binding rate at equilibrium. The eight positive parameters
$(x_j,y_j,u_j,c_j)_{j=0,1}$ are independent. At unit catalytic current
on each arm take
\[
 f_j=1+u_j/c_j,\qquad
 (S_j^*,E_j^*,C_j^*)=(f_j/x_j,f_j/y_j,1/c_j),\qquad
 k_j^+=x_jy_j/f_j .
\]
The resulting masses are fixed through each bifurcation. The use of
$a_j,b_j$ for mobilities is local to the two-arm calculation.
Elsewhere the graph rates carry edge subscripts $a_e,b_e,k_e$. Let $J$ be
the reaction Jacobian and $D$ the diagonal of mobilities. On the tangent
space of fixed masses $J$ is Hurwitz by Theorem~\ref{thm:private-graph}.
We call a component of $\{\mu>0:\max\Rea\operatorname{spec}(J-\mu D)>0\}$
attached if its infimum is zero and detached otherwise.

Put
\[
 \begin{aligned}
 p_j&=a_jb_j,& \Sigma_j&=a_j+b_j,& \Gamma_j&=p_j-e_j \Sigma_j,\\
 P_j(s)&=(s+a_j)(s+b_j),&
 R_j(t)&=e_jp_j+(\Sigma_j-e_j)t,&
 Q_j(t)&=(t+a_j^2)(t+b_j^2).
 \end{aligned}
\]
The strict phase test asks for an ordering
$(\ell,u)$ and a $t>0$ with
\begin{equation}\label{eq:one-site-phase}
 t<\Gamma_\ell,\qquad R_u(t)<0,\qquad
 \Phi(t)=(\Gamma_\ell-t)(-R_u(t))-R_\ell(t)(t-\Gamma_u)>0 .
\end{equation}
Here $\ell$ denotes the arm with negative binding angle and $u$
the one with positive binding angle. A strict solution requires
$e_u>\Sigma_u$ and $\rho_u=e_u p_u/(e_u-\Sigma_u)<t<\Gamma_\ell$,
so only one ordering can qualify.

\begin{theorem}[One attached band and one isolated Hopf mode]
\label{thm:one-site-isolation}
For fixed $D$ the following are equivalent.
\begin{enumerate}[label=(\roman*)]
\item The strict phase test \eqref{eq:one-site-phase} holds.
\item Some positive choice of $(x_j,y_j,u_j,c_j)_{j=0,1}$ gives a non-Hurwitz $J-\mu D$
for some $\mu>0$.
\item For some positive choice of the same eight parameters there
is a $\mu_*>0$ such that
$J-\mu D$ has precisely one conjugate pair in the open right
half-plane for $0<\mu<\mu_*$ and is Hurwitz for $\mu>\mu_*$.
The pair crosses simply and transversely to the left at $\mu_*$,
with the rest of the spectrum strictly stable throughout $\mu>0$.
\end{enumerate}
In (iii) one may prescribe any fixed $\alpha_\ell,\alpha_u>0$
and use, for all sufficiently small $\eps>0$,
\begin{equation}\label{eq:one-site-scaling}
 x_j=\alpha_j/\eps,\quad c_j=1/\eps,\quad
 y_j=g_j\alpha_j/\eps^2,\quad u_j=1,
 \quad h_\ell=1,\quad h_u=r,\quad g_j=1/h_j .
\end{equation}
An open interval of admissible $r$ is given below. At the crossing
on the Neumann interval $(0,\pi)$ with diffusion $\mu_*D$, only
mode one is critical on the fixed mass leaf. This is a linear
classification. Nonlinear stability requires the sign of a cubic.
\end{theorem}

\begin{proof}
A disturbance transmitted around the two arms must reproduce itself
after one circuit. We use this condition twice. First it bounds
the relative phases of the two transfers. Then, given strict phase
separation, we choose the binding rates to isolate a single crossing.

For $\mu>0$ put $z=\mu s$ for the spectral
variable. Elimination of free enzyme and substrate in the two
eigenvector equations for each complex gives the normalized loop
\[
 N_\ell N_u=1,\qquad N_j=1+\mu F_j,\qquad
 F_j=g_jG_j(s)+A_j(s+a_j)+B_j(s+b_j)+\mu K_jP_j(s),
\]
where
\[
 G_j=\frac{P_j}{s+e_j},\qquad
 g_j=\frac{y_j}{x_jc_j},\quad
 A_j=\frac{1+u_j/c_j}{x_j},\quad B_j=\frac1{c_j},\quad
 K_j=\frac1{x_jc_j}<A_j B_j.
\]
Indeed an eigenvector with complex component $v_j$ has free enzyme
component $-(s+b_j)v_j/(s+e_j)$. Substitution in the binding row
and then in the substrate-plus-complex balance gives
$c_j N_jv_j=c_{j'}v_{j'}$, where $j'$ is the opposite arm.
The eliminated pivots are nonzero near the imaginary axis for
$\mu>0$, preserving algebraic multiplicity. For real $s\ge0$ each
module exceeds one.

\emph{Necessity of strict phase separation.}
We use
\[
 G_j(i\sqrt t)=\frac{R_j(t)+i\sqrt t(t-\Gamma_j)}{e_j^2+t}.
\]
At a loop root with $t>0$, some module must have nonpositive
imaginary part. This forces $t<\Gamma_\ell<p_\ell$ on that arm.
Its real part then exceeds one, so equality of the imaginary
part to zero would force the other module to be real and less
than one, an impossibility by the same reasoning. Thus
$V=N_\ell-1$ lies strictly between $G_\ell$ and the positive
real axis in angle, since $p_\ell>t$ places all its other summands
in the first quadrant. Write $W=N_u-1=\mu g_u G_u+X$.
The nonbinding part $X$ satisfies
\[
 \operatorname{Im}X>0,\quad
 \Rea X+(\operatorname{Im}X)^2
 \ge \mu(A_u a_u+B_u b_u)+\mu^2\{K_u p_u+
 [(A_u+B_u)^2-K_u]t\}>0 .
\]
Since $V=-(W+|W|^2)/|1+W|^2$, we have
$\Rea W+|W|^2<0$. If $\Rea G_u\ge0$, then
$\Rea X<0$ would imply $t>p_u>\Gamma_u$, so
$\operatorname{Im}G_u>0$ and the displayed inequality gives a
contradiction. Hence $\Rea G_u<0$ and $\operatorname{Im}G_u>0$.
Now $|W|^2\ge(\operatorname{Im}X)^2$, so
\[
 \operatorname{Im}\big(\overline{G_u}(W+|W|^2)\big)
 =\Rea G_u\,\operatorname{Im}X
  -\operatorname{Im}G_u\,(\Rea X+|W|^2)<0 .
\]
It follows that
$\arg G_\ell<\arg V<\arg(-G_u)<0$,
which gives $\Phi>0$. Large $\mu$ gives strict stability by diagonal
dominance, so (ii) implies (i) by continuity.

\emph{The reciprocal response.}
In \eqref{eq:one-site-scaling} the coefficients are
$A_j=\eps(1+\eps)/\alpha_j$, $B_j=\eps$ and
$K_j=\eps^2/\alpha_j$. Divide the loop difference by
$\mu F_\ell F_u$ near the imaginary axis. On bounded $s,\mu$
there with $\mu\ge0$, the resulting equation extends analytically
to $\eps=0$ and becomes
\begin{equation}\label{eq:one-site-reciprocal}
 \mu+H_\ell(s)+r H_u(s)=0,\qquad H_j(s)=\frac{s+e_j}{P_j(s)}.
\end{equation}
The omitted factors are nonzero on each compact portion of this
axis for small $\eps$, since $F_j\to g_jG_j$.
At $s=i\sqrt t$ the real and imaginary numerators of $H_j$ over
$Q_j$ are $R_j$ and $\sqrt t(\Gamma_j-t)$. Thus on the phase interval
the imaginary equation is
\[
 f_r(t)=(\Gamma_\ell-t)Q_u(t)-r(t-\Gamma_u)Q_\ell(t)=0,
 \qquad
 r=r(t)=\frac{(\Gamma_\ell-t)Q_u(t)}{(t-\Gamma_u)Q_\ell(t)} .
\]
At this ratio the real equation gives
$\mu=\Phi(t)/[(t-\Gamma_u)Q_\ell(t)]$.
Since $e_u>\Sigma_u$ and $e_\ell<p_\ell/\Sigma_\ell$,
the leading coefficient $-(e_u-\Sigma_u)-(\Sigma_\ell-e_\ell)$
of $\Phi$ is negative. Moreover $\Phi$ is negative at both endpoints
of $(\rho_u,\Gamma_\ell)$. Under (i) it has two distinct zeros
$t_-<t_+$ inside. Their ratios are positive and distinct, since
at $\mu=0$ the cleared equation is the cubic
\[
 C_r(s)=(s+e_\ell)P_u(s)+r(s+e_u)P_\ell(s)
\]
and it cannot have two distinct imaginary pairs. Take any $r$
strictly between $r(t_-)$ and $r(t_+)$.

\emph{Counting roots without sampling the dispersion curve.}
Only roots in $(t_-,t_+)$ can yield positive strengths. We first
bound the number of positive roots on the entire half-line, counting
multiplicity. We then use a sign change on the shorter interval.

At a feasible point, $R_\ell>\Sigma_\ell t$, $t-\Gamma_u>e_u\Sigma_u$
and $-R_u<e_ut$ give
\[
 (\Gamma_\ell-t)e_ut>(\Gamma_\ell-t)(-R_u)
 >R_\ell(t-\Gamma_u)>\Sigma_\ell t\, e_u\Sigma_u.
\]
Thus $\Gamma_\ell>t+\Sigma_\ell\Sigma_u$. Since
$p_\ell=\Gamma_\ell+e_\ell\Sigma_\ell$, we have
$\min(a_\ell,b_\ell)>p_\ell/\Sigma_\ell>\Sigma_u$.
Thus $\Sigma_\ell>2\Sigma_u$, giving
$\Gamma_\ell>2\Sigma_u^2\ge8p_u$ and
$-\Gamma_u>\Sigma_u^2-p_u\ge3p_u$.
Put $M_j=a_j^{-2}+b_j^{-2}$. Then
\[
 M_u-1/\Gamma_\ell>M_\ell+1/(-\Gamma_u)
\]
since $M_u\ge2/p_u$ and $M_\ell<2/\Sigma_u^2\le1/(2p_u)$.
Write $A=\Gamma_\ell p_u^2$ and $B=r(-\Gamma_u)p_\ell^2$, both
positive. Since $Q_j(t)=p_j^2(1+M_j t)+t^2$, the constant and
linear coefficients of $f_r$ are
\[
 A-B,\qquad A(M_u-1/\Gamma_\ell)-B(M_\ell+1/(-\Gamma_u)).
\]
Whenever the first is positive, the second is positive as well.
But a cubic $-(1+r)\prod_{i=1}^3(t-t_i)$ with all $t_i>0$ has
positive constant term and negative linear coefficient. This excludes
three positive roots, even allowing repeated roots.
To localize the roots, factor
\[
 f_r(t)=(t-\Gamma_u)Q_\ell(t)\bigl(r(t)-r\bigr).
\]
The prefactor is positive on the closed feasible interval. Our choice
of $r$ therefore gives opposite nonzero endpoint signs. The total
multiplicity inside is odd, and the bound of two forces it to be one.

\emph{Uniform return to finite kinetic parameters.}
More generally, suppose that on the closed feasible interval
$[t_-,t_+]$ the limit has just one positive-strength root,
transverse and simple, and no zero-strength root. Then the same
unique crossing persists for all sufficiently small $\eps>0$.
Indeed every finite neutral point has $t\in(t_-,t_+)$ by strict
phase necessity. There $\Rea N_\ell>1$ and
$\operatorname{Im}N_u\ge\mu g_u\operatorname{Im}G_u$, whose
factor multiplying $\mu$ has positive minimum on the closure.
Since $|N_u|<1$, this bounds $\mu$ independently of $\eps$.
Compactness therefore forces all finite neutral points into
any chosen neighborhood of the limit crossing. For
$L(s)=H_\ell(s)+r H_u(s)$, the nonzero derivative of
$\operatorname{Im}L(i\sqrt t)$ at the simple root of $f_r$
implies $\Rea L'(i\sqrt t)\ne0$. Thus the limit root is simple,
$\Rea(ds/d\mu)=\Rea(-1/L')\ne0$, and the two real equations
in $\mu,t$ have invertible Jacobian. These properties persist
by the implicit function theorem. At neutrality the real part
of $dz/d\mu$ is $\mu\Rea(ds/d\mu)$.

Starting on the stable large-$\mu$ side gives the asserted direction
of the unique crossing and the right-half-plane count below it.
Real nonnegative roots have already been excluded. For spatial mode
$k\ge2$ the strength $k^2\mu_*$ lies strictly above the crossing.
This proves (iii), and (iii) implies (ii).
\end{proof}

\subsection{Two triples of mobilities decide linear feasibility}

\begin{theorem}[Mobility cubics]\label{thm:mobility-cubic}
For arms numbered $0,1$ form the unordered pair of triples
\[
 U=(a_0,b_0,e_1),\qquad V=(a_1,b_1,e_0).
\]
Write $P_W(z)=\prod_{d\in W}(z+d)=z^3+A_Wz^2+B_Wz+C_W$
with multiplicities and $\delta_W=A_WB_W-C_W>0$.
The equivalent conditions of Theorem~\ref{thm:one-site-isolation}
hold precisely when
\[
 (A_U-A_V)(B_U-B_V)>
 (\sqrt{\delta_U}+\sqrt{\delta_V})^2.
\]
If so, one triple is strictly above the other in every pairwise
comparison. Calling them $H$ and $L$ in decreasing order, one has
$(C_H/C_L)^{1/3}>7+4\sqrt3$.
For only two distinct mobilities this requires $H$ and $L$
each to be constant triples, and the strict ratio bound then suffices.
\end{theorem}
\begin{proof}
Put $\theta_d=\arctan(\omega/d)$ for $\omega>0$. The angle of
$G_j(i\omega)$ is $\theta_{a_j}+\theta_{b_j}-\theta_{e_j}$
in $(-\pi/2,\pi)$. Thus \eqref{eq:one-site-phase} for some ordering
means precisely that
$\big|\sum_{d\in U}\theta_d-\sum_{d\in V}\theta_d\big|>\pi$
at some frequency. Indeed the larger angle must exceed $\pi/2$,
the smaller must be negative, and the sign of the sine of the
difference is the sign of $-\Phi$ in those quadrants. Pairing any one entry from each
triple gives a strictly positive difference of angles in the winning
direction, since the two other differences each fall short of $\pi/2$.

Add $\sigma>0$ to all mobilities. Each paired difference
$\arctan(\omega/(l+\sigma))-\arctan(\omega/(h+\sigma))$
for $l<h$ strictly decreases to zero. A strict gap can therefore
be reduced to exactly $\pi$, giving
$P_U(\sigma+i\omega)+tP_V(\sigma+i\omega)=0$ for some $t>0$.
Conversely a right-half-plane root is nonreal by coefficient
positivity. At the upper root the shifted angle sums differ by
$\pi$, forcing the same ordering. Removing the shift gives a strict
gap. The cubic Hurwitz test for a right-half-plane root is
\[
 \delta_U+
 t(A_U B_V+A_V B_U-C_U-C_V)+t^2\delta_V<0 .
\]
Minimizing after division by $t>0$ proves the equivalence.
For each pair the maximum angular difference occurs at
$\omega=\sqrt{hl}$ and equals $f(\log(h/l))$ with
$f(x)=\arcsin(\tanh(x/2))$.
Since $f'(x)=1/(2\cosh(x/2))$, concavity bounds the sum by
$3f(\frac13\log(C_H/C_L))$. Solving $3f(x)>\pi$ gives the claimed
ratio. For two constant triples all maxima coincide.
\end{proof}

\begin{remark}[A constraint on complex mobility]
The larger triple contains the substrate and complex of one arm,
say $\ell$, and the enzyme of the other. The smaller triple contains
$e_\ell$. Thus $b_\ell>e_\ell$ is necessary. For two speeds the ratio
$b_\ell/e_\ell$ exceeds $7+4\sqrt3$. Requiring every complex to
diffuse at most as fast as its own free enzyme therefore rules out
one-site wave onset. The bidirectional cycles of
Section~\ref{sec:bidirectional} meet this requirement, and the shared
enzyme construction in Section~\ref{sec:shared-pair-wave} gives strict
inequalities against both free partners.
\end{remark}

\begin{lemma}[Prescribing a neutral frequency]\label{thm:single-site-phase-gain}
For fixed $D$ and $t>0$, some choice of positive kinetics and
equilibrium gives $i\sqrt t\in\operatorname{spec}(J-D)$ if and only
if \eqref{eq:one-site-phase} holds at this $t$ in one of the two orders.
\end{lemma}
\begin{proof}
Necessity was proved in Theorem~\ref{thm:one-site-isolation}.
For sufficiency let $A=G_\ell(i\sqrt t)$, $B=G_u(i\sqrt t)$.
Then $A$ lies in the fourth quadrant and $B$ in the second, and
\[
 \Delta=\operatorname{Im}(\bar A B)=
 -\frac{\sqrt t\,\Phi(t)}{(e_\ell^2+t)(e_u^2+t)}<0 .
\]
The two positive numbers
\[
 p=-\frac{\Delta}{|A|^2\operatorname{Im} B},\qquad
 q=\frac{\Delta}{|B|^2\operatorname{Im} A}
\]
solve $(1+pA)(1+qB)=1$. The Jacobian determinant of the real and
imaginary parts of this product with respect to $(p,q)$ at the
solution is $-\Delta$. Use \eqref{eq:one-site-scaling} at $\mu=1$
with $\alpha_j=1$, allowing both $g_j$ to vary. The factors
$N_j=1+g_jG_j+\eps(2s+a_j+b_j)+\eps^2(s+a_j)(1+s+b_j)$
are analytic through $\eps=0$. Hence the two gains continue from
$(p,q)$ to positive values with $N_\ell N_u=1$ for each sufficiently
small positive $\eps$. This realizes the frequency with finite rates.
\end{proof}

\paragraph{Exact frequency and growth envelope.}
At strength one, for mobilities in $[l,h]$ with $0<l<h$, the union
of eigenvalues $\sigma+i\omega$ with $\sigma>-l$ and $\omega>0$
over positive kinetic parameters and assignments is the part of the disk
\[
 \left(\sigma+\frac{h+l}{2}\right)^2+
 \left(\omega-\frac{h-l}{2\sqrt3}\right)^2
 <\frac{(h-l)^2}{3}
\]
in that region. In fact the largest possible gap at fixed frequency
is three times the paired difference at $l+\sigma,h+\sigma$.
Taking the tangent of that difference gives the disk. Its indicated
interior is attained by the two constant triples via
Lemma~\ref{thm:single-site-phase-gain} applied to $D+\sigma I$.
This is a union over kinetics. A single system need not trace the
boundary or fill the disk.

\subsection{No detached band near first phase contact}

\begin{theorem}[Uniform exclusion of detachment at phase contact]
\label{thm:one-site-no-detachment}
Suppose at a positive mobility vector $D^0$ one has $e_u>\Sigma_u$,
$\rho_u<\Gamma_\ell$, and $\Phi$ has a double zero $t_0$ inside
$(\rho_u,\Gamma_\ell)$. In a neighborhood of $D^0$, simultaneously
for all positive kinetic parameters, either $J-\mu D$ is Hurwitz for every
$\mu>0$, or it has precisely the single attached instability band
described in Theorem~\ref{thm:one-site-isolation}(iii).
\end{theorem}

\begin{proof}
It suffices to prove that every imaginary
crossing nearby is simple and directed strictly to the left as
$\mu$ increases. Indeed the count in the right half-plane can then
only drop, by two at each crossing. To see that it can never start
above two, recall that the homogeneous Jacobian has exactly three
conservation zeros and three strictly stable eigenvalues. For fixed
kinetics at most three eigenvalues can therefore enter the right
half-plane for small $\mu$, and nonnegative real roots are excluded.
Use large-$\mu$ stability at the other end.

Consider any sequence of neutral points with $D\to D^0$, allowing
the kinetics and strengths $\mu_0>0$ to vary arbitrarily. Strict
phase necessity and compactness give $t\to t_0$. Replace $\mu$ by
$q\mu_0$ and absorb $\mu_0$ into each of $g_j,A_j,B_j$, and
$\mu_0^2$ into $K_j$. The same formulas hold with $\mu$ replaced
by $q$, still with $0<K_j<A_j B_j$. The points have $q=1$.
At these points the angle inequalities in the proof of
Theorem~\ref{thm:one-site-isolation} give
\[
 \arg V-\arg G_\ell\longrightarrow0,\qquad
 \arg V-\arg(-G_u)\longrightarrow0 .
\]
The two limiting directions coincide by $\Phi(t_0)=0$.
Neither is an axis direction.

First, $|W|<2$ bounds $g_u,A_u,B_u$ because all contributions
to $\operatorname{Im}W$ are nonnegative and their linear factors
are bounded below. The coefficient $K_u$ is bounded as well.
The second angle limit forces
$\operatorname{Im}(\overline{G_u}(W+|W|^2))\to0$, using
$W+|W|^2=-|1+W|^2 V$. But
\[
 \operatorname{Im}(\overline{G_u}(W+|W|^2))
 =\Rea G_u\,\operatorname{Im}X
  -\operatorname{Im}G_u\,(\Rea X+|W|^2).
\]
Both terms are nonpositive, with
$\Rea X+|W|^2\ge A_u a_u+B_u b_u$ as proved above.
Thus $A_u+B_u\to0$, then $X\to0$, $W\to0$ and $g_u\to0$.
Also $V\to0$. All contributions to $\Rea V$ are positive with
factors bounded below, so $g_\ell,A_\ell,B_\ell\to0$.

In fact $A_j+B_j=o(g_j)$ on both arms. Otherwise pass to a
subsequence after dividing $F_j$ by $g_j+A_j+B_j$.
The quadratic term drops out by $K_j<A_jB_j$. On the lower arm
the limiting nonbinding contribution lies strictly in the first
quadrant, so its sum with a nonnegative multiple of $G_\ell$
cannot point along $G_\ell$. On the upper arm use $W/V\to-1$
and the same argument with the second-quadrant $G_u$. In either
case the limit of the normalized sum is nonzero and the angle
limit is contradicted. Hence $K_j=o(g_j^2)$. The loop now gives
$g_\ell/g_u\to r(t_0)=r_0$ by cancellation of the leading terms.

Multiply the reciprocal equation by $g_\ell$ to obtain
\[
 \mathcal L(s,q)=qg_\ell+g_\ell/F_\ell+g_\ell/F_u=0.
\]
At the neutral points its $s$ derivative tends to
$L_0'(i\sqrt{t_0})$ for $L_0=H_\ell+r_0 H_u$ evaluated at
$D^0$, while $\partial_q\mathcal L=g_\ell(1+o(1))$
by $K_j=o(g_j^2)$.
To determine the sign, evaluate the exact limiting equation at
$r=r(t)$ and $\mu(t)=\Phi(t)/[(t-\Gamma_u)Q_\ell(t)]$
for $D^0$. Both $\mu$ and its derivative vanish at $t_0$.
After multiplication by $P_\ell P_u$, the imaginary part of
$C_{r(t)}(i\sqrt t)$ divided by $\sqrt t$ is
\[
 p_u+e_\ell \Sigma_u-t+r(t)(p_\ell+e_u \Sigma_\ell-t).
\]
Its derivative vanishes at $t_0$, whence
$r'(t_0)=(1+r_0)/(p_\ell+e_u \Sigma_\ell-t_0)>0$.
Differentiating the original imaginary equation gives
\[
 \Rea L_0'(i\sqrt{t_0})
 =-2\sqrt{t_0}\,r'(t_0)\operatorname{Im}H_u(i\sqrt{t_0})>0 .
\]
It follows that the roots are eventually simple and
$g_\ell^{-1}\Rea(ds/dq)\to-\Rea(1/L_0')<0$. The physical
derivative has the same sign at $q=1$. Since the sequence was
arbitrary, a neighborhood with the asserted property exists.
\end{proof}

\begin{proposition}[A positive contrast gap for detachment]
\label{prop:one-site-detachment-gap}
There is a $\delta>0$ such that a detached single-site oscillatory
band requires $\max D_{ii}/\min D_{ii}\ge 7+4\sqrt3+\delta$.
\end{proposition}
\begin{proof}
Put $M=7+4\sqrt3$ as in Theorem~\ref{thm:mobility-cubic}.
Normalize the smallest mobility to one by rescaling $\mu$.
If detached bands have contrasts tending to $M$, take a converging
subsequence of mobilities with the same ordering of arms and a
neutral point on each band boundary. The corresponding $t$ stay
in a compact positive interval since $p_u<t<p_\ell$.
For contrast $m$ and $w=\sqrt t$, the phase difference satisfies
\[
 \pi<\arg G_u-\arg G_\ell
 \le 3(\arctan w-\arctan(w/m))\le 3(2\arctan\sqrt m-\pi/2).
\]
Indeed each binding angle is the sum of the substrate and complex
angles minus the enzyme angle. The last maximum is unique at
$w=\sqrt m$. The limiting right side equals $\pi$, forcing equality
in every individual angle bound at the limit. Thus
$a_\ell=b_\ell=e_u=M$, $a_u=b_u=e_\ell=1$, and $t_0=M$.
Here $\rho_u<M<\Gamma_\ell$, and $\Phi(M)=0$ with no positive
values on the phase interval. Its strict concavity and quadratic
form give a double root. Theorem~\ref{thm:one-site-no-detachment}
contradicts detachment along this sequence. The gap is existential.
\end{proof}

\subsection{Six prescribed mobilities and a stable one-site onset}
\label{sec:all-six-supercritical}

The same phase test also decides whether some choice of kinetics
gives stable waves. The key freedom is to keep one equilibrium substrate
concentration finite as the other tends to zero. This changes one
entry of the limiting transfer function without changing any physical
diffusivity. We can then approach phase contact, where a single
second harmonic decides the cubic sign.

\begin{theorem}[Supercritical onset in the full six-species system]\label{thm:all-six-supercritical}
On the two-arm cycle prescribe arbitrary positive
diffusivities $(a_j,e_j,b_j)$ of substrate, free enzyme and complex.
The strict phase test of Theorem~\ref{thm:one-site-isolation} is necessary
and sufficient for positive kinetics and masses with a simple isolated
supercritical first-mode Hopf crossing on the Neumann interval
$(0,\pi)$. One can take unit equilibrium catalytic current. As the
common diffusion multiplier decreases through the crossing,
positive locally exponentially orbitally stable standing waves
bifurcate on the fixed three-mass leaf. The linear instability band
can be taken attached and unique.
\end{theorem}

\begin{proof}
Necessity follows from Theorem~\ref{thm:one-site-isolation}. Under strict
feasibility label the arms so that every member of
$H=(a_\ell,b_\ell,e_u)$ exceeds every member of $L=(a_u,b_u,e_\ell)$,
as in Theorem~\ref{thm:mobility-cubic}.
For $\tau\ge0$ put
\[
 d=\frac{b_u+\tau e_u}{1+\tau},\qquad
 L_d=(a_u,d,e_\ell),\qquad
 P_W(s)=\prod_{v\in W}(s+v).
\]
The phase excess is governed by
\[
 \psi_d(w)=\sum_{v\in L_d}\arctan(w/v)
               -\sum_{v\in H}\arctan(w/v).
\]
Its maximum starts above $\pi$. At $d=e_u$ one angle cancels and
the maximum is strictly below $\pi$. The function decreases strictly
with $d$ for each $w>0$ and tends uniformly to zero at both frequency
ends. Thus at a unique $d_0\in(b_u,e_u)$ the maximum is $\pi$.
At contact every member of $H$ still strictly exceeds every member
of $L_{d_0}$, since any failed comparison would leave two angle
differences each strictly below $\pi/2$. The maximizing frequency
$w_0>0$ is unique. Indeed
$\operatorname{Im}(P_{L_{d_0}}(iw)\overline{P_H(iw)})/w$
is a polynomial of degree at most two in $w^2$. It is positive for
small $w>0$, nonnegative everywhere and zero at each maximizer.

\emph{The deformed linear problem.}
Take $b_u<d<d_0$, eventually sufficiently close to $d_0$. Apply
the reciprocal-response construction of Theorem~\ref{thm:one-site-isolation} to the auxiliary
tuple with $b_u$ replaced by $d$. In its notation choose $r>0$
strictly between $r(t_-)$ and $r(t_+)$, for example their midpoint.
Write
\[
 G_\ell(s)=\frac{(s+a_\ell)(s+b_\ell)}{s+e_\ell},
 \qquad G_d(s)=\frac{(s+a_u)(s+d)}{s+e_u}.
\]
The limiting equation at strength $m$ and spectral parameter $ms$ is
\[
 m+1/G_\ell(s)+r/G_d(s)=0 .
\]
By the root count there is a unique neutral point
$(m,s)=(m_*,iw_*)$ with $m\ge0$, $w_*>0$. It is simple and transverse,
with $m_*>0$. Indeed a root at zero strength would require opposite
phases, hence an endpoint ratio. As $d\uparrow d_0$, the feasible
frequency interval shrinks to $w_0$ by compactness and uniqueness.
The endpoint ratios therefore have the common limit
$r_0=|P_{L_{d_0}}(iw_0)/P_H(iw_0)|$, and
$(m_*,w_*)\to(0,w_0)$ by the reciprocal equation.

\emph{Realization with the original diffusivities.}
Let $g_\ell=1$, $g_u=1/[r(1+\tau)]$ and $\kappa=\tau g_u>0$.
In the unit-current parametrization take
\[
 c_j=1/\varepsilon,\quad u_j=1,\quad f=1+\varepsilon,
 \qquad A_\ell=\varepsilon,\quad A_u=\kappa,\qquad
 x_j=f/A_j,\quad y_j=g_jx_jc_j .
\]
Thus $S_j^*=A_j$, $E_j^*=A_j\varepsilon/g_j$,
$C_j^*=\varepsilon$ and $k_j^+=x_j y_j/f$. The original normalized
loop factors $1+mF_j$ have
\[
 F_j=g_j\frac{(s+a_j)(s+b_j)}{s+e_j}
       +A_j(s+a_j)+\varepsilon(s+b_j)
       +m\frac{\varepsilon A_j}{f}(s+a_j)(s+b_j).
\]
Consequently $F_\ell\to G_\ell$ and $F_u\to G_d/r$.
For fixed $d$ the simple crossing persists and is unique for small
$\varepsilon>0$. To see global uniqueness, every finite neutral
frequency $s=iw$ lies in the compact closure of the \emph{original}
phase interval. There $\Rea(1+mF_\ell)>1$, so
$|1+mF_u|<1$ at neutrality. The binding part of
$\operatorname{Im}F_u$ has a positive minimum there and the other
parts are positive. Thus $m$ stays bounded. On this compact set the
reciprocal equation $m+1/F_\ell+1/F_u=0$ extends regularly to
$\varepsilon=0$, even at zero strength. Every neutral point must
approach the unique limiting one, where the implicit function theorem
applies. Large strengths are stable, and the loop excludes real
nonnegative roots. Hence the pair crosses to the left with increasing
strength, higher Neumann modes are stable and the band below is
attached. The mean is stable on the mass tangent by Theorem~\ref{thm:private-graph}.

\emph{The limiting cubic for fixed $d$.}
Denote concentration deviations by brackets and put
\[
 X_j=[S_j+C_j]/\varepsilon,\qquad
 T_j=[E_j+C_j]/\varepsilon^2,\qquad
 W_j=[C_j]/\varepsilon^2.
\]
With $\mu$ the common diffusion multiplier and $k$ the opposite arm,
the exact equations are
\begin{align*}
 \partial_t X_j&=\mu\Delta(a_jX_j+\varepsilon(b_j-a_j)W_j)
                 +W_k-W_j,\\
 \partial_t T_j&=\mu\Delta(e_jT_j+(b_j-e_j)W_j),\\
 \frac{\varepsilon A_j}{f}(\partial_t-\mu b_j\Delta)W_j
 &=X_j-(\varepsilon+A_j)W_j+g_j(T_j-W_j)
   +\frac{\varepsilon g_j}{A_j}(X_j-\varepsilon W_j)(T_j-W_j).
\end{align*}
At $\varepsilon=0$ the two fast equations give
\[
 W_\ell-T_\ell=X_\ell-F,\quad
 F=X_\ell^2-X_\ell^3+O(X_\ell^4),\qquad
 (g_u+\kappa)W_u=X_u+g_u T_u .
\]
For spatial strength $m>0$ and temporal argument $z=ms$, addition
of the substrate rows and elimination of $T_j$ now yield
\[
 X_u=-\frac{s+a_\ell}{s+a_u}X_\ell,\quad
 W_\ell=\frac{s+e_\ell}{s+b_\ell}(X_\ell-F),\quad
 W_u=r\frac{s+e_u}{s+d}X_u .
\]
The scalar response $X_\ell=B(m,z)F$ therefore has
\[
 B(m,z)=\frac1{D_d(m,z/m)},\qquad
 D_d(m,s)=1+r\frac{P_H(s)}{P_{L_d}(s)}+mG_\ell(s).
\]
At the mean the mass constraints set both $T_j$ and $X_\ell+X_u$
to zero, giving $B(0,z)=1/(z+1+r)$ even at $z=0$.

Normalize the leading $X_\ell$ coefficient of the ordinary cosine
to one and write $z_*=im_*w_*$. The limiting cubic in physical time is
\[
 c(d)=\frac{m_*}{\partial_s D_d(m_*,iw_*)}
 \left[-\frac94+2B(0,0)+B(4m_*,0)
             +B(0,2z_*)+\tfrac12 B(4m_*,2z_*)\right].
\]
Indeed the constant and double temporal terms of the square have
cosine coefficients $1$ and $1/2$ at both spatial modes zero and two.
Returning through the square gives a factor two, with spatial weight
$1/2$ for mode two. The cube contributes $-3\cdot3/4$, and the
prefactor is the residue of $B$ at the simple pole.
This is the limit of the finite-system coefficient by regular
elimination at each of these finitely many harmonics. The fast
pivots tend to $1,g_u+\kappa$, the mean and second spatial solves
are invertible by the preceding formulas and isolation, and the
simple resonant residue varies continuously. This argument uses
only Taylor coefficients through order three.

\emph{Sign at phase contact.}
Set $D_0(s)=1+r_0P_H(s)/P_{L_{d_0}}(s)$. Then $D_0(iw_0)=0$ and
\[
 D_0'(iw_0)=\sum_{v\in L_{d_0}}\frac1{iw_0+v}
             -\sum_{v\in H}\frac1{iw_0+v}=-i\beta,\qquad \beta>0 .
\]
The real part vanishes by stationarity of $\psi_{d_0}$, and the
imaginary part is strictly negative by the strict ordering of the
triples. Furthermore $0<\psi_{d_0}(w_0/2)<\pi$, so
$\operatorname{Im}D_0(iw_0/2)<0$. In the limit
\[
 \lim_{d\uparrow d_0}\frac{c(d)}{m_*}
 =\frac{i}{\beta}\left[-\frac94+\frac3{1+r_0}
       +\frac1{D_0(0)}+\frac1{2D_0(iw_0/2)}\right]
\]
the bracket thus has strictly positive imaginary part. The real part
of the limit is strictly negative. Choose $d<d_0$ sufficiently close
first, then $\varepsilon>0$ sufficiently small for this fixed $d$.
The resulting finite positive kinetics have negative real cubic.
Proposition~\ref{prop:pdehopf} now gives
the stated PDE conclusion, including positivity and attraction on the
fixed mass leaf.
\end{proof}

\begin{corollary}
For every strictly feasible tuple the same construction on the circle
of length $2\pi$ selects standing waves. Immediately below the crossing
they are locally exponentially orbitally stable on the mass leaf
modulo translations of space and time, and the travelling waves are
unstable.
\end{corollary}
\begin{proof}
Use the two travelling exponentials with amplitude normalization
$X_\ell=1$ in each eigenvector. In the limit at fixed $d$, the
self-interaction coefficient is
\[
 c_s(d)=\frac{m_*}{\partial_s D_d(m_*,iw_*)}
        \left[-3+4B(0,0)+2B(4m_*,2z_*)\right].
\]
Indeed a single direction generates only the constant and the doubled
space-time harmonic, with respective square coefficients two and one.
With $c_c$ the cross coefficient, restriction to equal amplitudes gives
$c_s+c_c=4c(d)$ by the cosine normalization. Only the doubled
space-time response contributes to the limiting real parts after
division by $m_*$. Thus
\[
 \lim_{d\uparrow d_0}\frac{\Rea c_s(d)}{m_*}
   =4\lim_{d\uparrow d_0}\frac{\Rea c(d)}{m_*}<0 .
\]
It follows that $\Rea c_s$, $\Rea(c_s+c_c)$ and
$\Rea(c_s-c_c)$ are strictly negative for the successive choices
of $d$ and $\varepsilon$ above. The $O(2)$ reduction in Section~\ref{sec:pdehopf}
then gives both branch types. On the standing branch these last two
signs govern the common and difference radial perturbations, while
the two phase directions are translations. On a travelling branch
the missing direction grows since
$1-\Rea c_c/\Rea c_s>0$. The attracting reduction transfers these
conclusions to the PDE.
\end{proof}

\subsection{Two diffusion values suffice for stable one-site stripes}

The linear phase test also gives a sharp nonlinear threshold when only
two diffusion values are allowed. Here the steady concentrations and
hence the conserved masses may be chosen with the kinetics. They remain
fixed while the diffusion multiplier is varied.

\begin{theorem}[Sharp two-speed threshold for stable standing waves]
\label{thm:binary-contrast}
Let $0<L<H$ and assign values in $\{L,H\}$ to the six mobilities of
the single-site cycle. On the Neumann interval $(0,\pi)$ some positive
mass-action kinetics with common equilibrium catalytic current one
admit a simple isolated, supercritical first-mode Hopf crossing with
locally exponentially orbitally stable positive standing waves on the
three-mass leaf if and only if, up to exchanging the arms,
\[
 (a_\ell,e_\ell,b_\ell)=(H,L,H),\qquad
 (a_u,e_u,b_u)=(L,H,L),\qquad \frac{H}{L}>7+4\sqrt3 .
\]
The bifurcation parameter multiplies the whole diffusion matrix.
An equal-mobility assignment never suffices.
\end{theorem}

\begin{proof}
Apply Theorem~\ref{thm:all-six-supercritical} and the binary
specialization of Theorem~\ref{thm:mobility-cubic}.
\end{proof}

\paragraph{A crossing with a prescribed frequency.}
The preceding proof lets the frequency vary. Can the binary threshold
also be reached with a prescribed relation between frequency and
contrast? We choose the frequency that maximizes the angular gap
of the two constant triples and compute the crossing explicitly.

Absorb $L$ into the multiplier, denoting the new multiplier by $\mu$,
and put $R=H/L$. Use $j=1,2$ for the
ordered arms $\ell,u$, with common substrate and complex mobilities
$(d_1,d_2)=(R,1)$ and free enzyme mobilities $(e_1,e_2)=(1,R)$.
Write
\[
 \omega=\sqrt R,\quad z=i\omega,\quad K=R^2-14R+1,\quad
 \rho=R+1/R-14=K/R>0 .
\]
At unit diffusion multiplier the phase variable in
\eqref{eq:one-site-phase} is $t=\omega^2$.

Take \eqref{eq:one-site-scaling} with $\alpha_j=1$, allowing both
$g_j$ to vary. Their limiting values are
\[
 p=\frac{(R-1)K}{R(R+1)^2(3R-1)},\qquad
 q=\frac{(R-1)K}{(R+1)^2(R-3)},\qquad a=1/p,\quad b=1/q.
\]
At $\mu=1$ the limiting loop difference is
$(1+g_1 A)(1+g_2 B)-1$, where $A=(z+R)^2/(z+1)$ and
$B=(z+1)^2/(z+R)$. At $(p,q)$ it vanishes and its real Jacobian
determinant in the two gains is $\omega(R-1)K/(R+1)^2>0$. The finite
modules are analytic in $\eps$ at zero, so positive real analytic
gains $g_1(\eps),g_2(\eps)$ keep this exact crossing for all
sufficiently small $\eps>0$.

For a mode of strength $m=\mu k^2$ and spectral parameter $w$ put
$U=w+m$, $V=w+Rm$. The two normalized modules are
\[
 N_1=1+g_1 V^2/U+2\eps V+\eps^2 V(V+1),\qquad
 N_2=1+g_2 U^2/V+2\eps U+\eps^2 U(U+1).
\]
Direct elimination gives
$\eps^4\det(wI-J+mD)=UV(N_1 N_2-1)$ for the normalized $D$.
After division by $g_1g_2$ the limit is
\[
 P(m,w)=U^2V^2+aU^3+bV^3 .
\]
In particular $P(1,z)=0$ and all coefficients of $P(m,w)$ are
positive at $m>0$. The quotient at $m=1$ by $w^2+R$ is a quadratic
with positive coefficients, so the pair is simple and the other roots
are strictly stable. For $m>0$ the third leading Hurwitz determinant
of the polynomial $P(m,ms)/m^3$ in $s$ is
\[
 \frac{R(R+1)^4(m-1)}{K^2}
       \big(2Km+3(R+1)^2\big)^2 .
\]
It is strictly positive above one, implying a positive second
determinant there by the quartic formula. The derivative of the
critical real part at $m=1$ is
\[
 \Rea\frac{-P_m(1,z)}{P_w(1,z)}
 =-\frac{(R+1)\rho(5\rho+48)}
          {2(\rho^3+65\rho^2+1008\rho+4608)}<0 .
\]
The slope persists by analytic dependence. On bounded $m$ the two
fast roots, multiplied by $\eps^2$, tend to $-p,-q$ by the scaled
six-dimensional matrix. The other four roots converge with multiplicity
to the quartic roots by polynomial convergence on bounded $w$.
For unbounded $m$ use the compactness argument of
Theorem~\ref{thm:one-site-isolation}. The continued gains stay bounded
away from zero, so the same upper-arm imaginary-part estimate bounds
$m$ for any neutral root. Any further neutral mode at $m>1$ would
therefore limit to a quartic neutral point with $m\ge1$. The only
possibility is the simple crossing at one, locally unique by its
nonzero slope. Large-$m$ stability now gives stability for all $m>1$.
The mean on the mass tangent is Hurwitz. Thus the original finite
system has just the required critical pair.

\paragraph{Cubic sign at that frequency.}
To see which side of this crossing supports waves, let brackets
denote deviations and set
\[
 X_j=[S_j+C_j]/\eps,\quad T_j=[E_j+C_j]/\eps^2,\quad
 W_j=[C_j]/\eps^2.
\]
Write $\mathcal A_j=\partial_t-\mu d_j\Delta$ and
$\mathcal B_j=\partial_t-\mu e_j\Delta$. For $k\ne j$,
\[
\begin{aligned}
 \mathcal A_jX_j&=W_k-W_j,\qquad
 \mathcal B_j T_j=(\mathcal B_j-\mathcal A_j)W_j,\\
 \eps^2\mathcal A_j W_j
 &=X_j-\eps(2+\eps)W_j+g_j(T_j-W_j)
 +\frac{g_j}{1+\eps}(X_j-\eps W_j)(T_j-W_j).
\end{aligned}
\]
At $\eps=0$ the last equation gives
$W_j=T_j+(X_j-F_j)/g_j$ with
$F_j=X_j^2-X_j^3+O(X_j^4)$. Here $F_j$ denotes the nonlinear
forcing in this calculation alone. At each frequency used below
the two pivots for $W_j$ tend to $-p,-q$. The elimination thus
converges through degree three. The mean constraints are
$\langle T_j\rangle=\langle X_1+X_2\rangle=0$.

For prescribed forcing $(F_1,F_2)=(f,g)$ denote the linear response
in $(X_1,X_2)$ at $(m,w)$ by $\mathcal R(m,w)(f,g)$. At $m>0$ the
equations give $VX_1+UX_2=0$, $VW_1=aU(X_1-f)$ and
$UW_2=bV(X_2-g)$. They and the mean constraints yield
\[
 \mathcal R(m,w)(f,g)=
 \begin{cases}
 (1,-1)(af-bg)/(w+a+b),&m=0,\\[2pt]
 (U,-V)(aU^2f-bV^2g)/P(m,w),&m>0 .
 \end{cases}
\]
Normalize the leading coefficient of $\cos x$ by
$h=(1+z,-R-z)$. In the next formulas products of vectors are
componentwise. The constant and doubled temporal frequencies of
the quadratic forcing give
\[
 L=\bigl(\mathcal R(0,0)+\tfrac12\mathcal R(4,0)\bigr)|h|^2,\qquad
 M=\bigl(\mathcal R(0,2z)+\tfrac12\mathcal R(4,2z)\bigr)h^2/2 .
\]
The halves in front of $\mathcal R(4,\cdot)$ come from projecting
$\cos x\cos 2x$ onto $\cos x$. For the direct cubic, the resonant
time multiplicity is three and the first coefficient of $\cos^3x$
is $3/4$. Thus with $G=\tfrac94 h|h|^2-2(hL+\bar h M)$ the residue
of the response at $z$ gives the limiting coefficient
\[
 c=\frac{-a h_1^2G_1+b h_2^2G_2}{P_w(1,z)},\qquad
 -\frac{\Rea c}{(R+1)^3}=\frac{N(\rho)}{D_0(\rho)} .
\]
The denominators of the mean and second-harmonic responses stay
nonzero by the spectral calculation above. The pole at $z$ stays
simple. Hence the finite-system coefficient in these coordinates
converges to $c$.

Table~\ref{tab:contrast-cubic} gives the exact numerator and
denominator. One can obtain them by substituting $R=t^2$ and
$z=it$ in the expression on the left and cancelling common factors.
Each resulting polynomial in $t$ is reciprocal of degree $48$ with
only even powers. Divide both by $t^{24}$ and replace
$t^{2j}+t^{-2j}$ by $B_j$, where $B_0=2$, $B_1=\rho+14$ and
$B_{j+1}=(\rho+14)B_j-B_{j-1}$. Positivity of every entry and
$\rho>0$ give $\Rea c<0$. Thus for each fixed $R>7+4\sqrt3$
the prescribed-frequency crossing also yields stable small standing
waves for sufficiently small $\eps>0$.

\begin{table}[htbp]
\centering
\caption{Coefficients of the cubic sign test at frequency $\sqrt R$.
Read from the bottom up, the two columns give the inputs to
Horner's rule for the numerator and denominator.}
\label{tab:contrast-cubic}
\small
\begin{tabular}{rrr}
\toprule
$j$ & $[\rho^j]N$ & $[\rho^j]D_0$\\
\midrule
0 & 13025089620541440 & 865667494780600320\\
1 & 13372286186815488 & 766476427670323200\\
2 & 6234680290443264 & 310873821693345792\\
3 & 1732003057631232 & 76291096593825792\\
4 & 318261800730624 & 12594631950729216\\
5 & 40757083824128 & 1470052529602560\\
6 & 3738472417280 & 124048008658944\\
7 & 248364906496 & 7600883466240\\
8 & 11908924000 & 334472542464\\
9 & 403427120 & 10268538432\\
10 & 9187818 & 207856752\\
11 & 126361 & 2477820\\
12 & 792 & 13068\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{How small must the reaction parameter be?}
At $R=20$ the requirement of this particular frequency already
limits $\eps$. At $m=1,w=i\sqrt{20}$ write
$N_1=C+g_1 A$ and $N_2=D'+g_2 B$ with $A,B$ as above. The condition
$N_1N_2=1$ implies $g_2=(1-D'N_1)/(BN_1)$, so real gains require
\[
 Q(g_1)=\Ima\bigl((1-D'N_1)\overline{BN_1}\bigr)/\sqrt{20}=0.
\]
At $\eps=0$ this quadratic is $1180g_1^2-(2299/441)g_1$.
Let $P_{\rm disc}(\eps)$ denote its discriminant in $g_1$. Expanding
$(1+x)^8P_{\rm disc}(x/(1+x))$ gives a positive constant term
and eight negative higher coefficients. Thus $P_{\rm disc}$ has
one simple zero in $(0,1)$, and substitution brackets it between
$0.00052895$ and $0.00052896$. Above that zero through $\eps=1$
there are no real gains in this construction. This necessary bound
neither guarantees stability below the zero nor restricts other
choices of kinetic scaling or frequency.

\subsection{An exact example at the first admissible integer ratio}

Take $D=\operatorname{diag}(1,14,1,14,1,14)$
in the order $(S_i,E_i,C_i)$, $\omega=15/4$, $K=(999+i)/1000$
and $x=c=10^8$ on both arms. Use the triples
$(N,A,E)=(K,1+i\omega,14+i\omega)$ and
$(1/K,14+i\omega,1+i\omega)$. Set
\[
 B=(N-1)/A,\quad k=A/E,\quad
 y=\frac{x^2\operatorname{Im}B-\omega}{\operatorname{Im}k},
 \quad u=x^2\Rea B-\Rea A-2x-y\Rea k .
\]
This solves the two arm equations with positive rational parameters
at unit current. The replay in \path{code/finite_amplitude_binary_stripe.py}
forms the Jacobian directly from mass action. For
$\det(\lambda I-J+\mu D)=\sum_{j=0}^6 a_j\lambda^{6-j}$
it checks strict coefficient positivity in $\mu$ of
\[
 a_j/\mu^{\max(j-3,0)},\quad
 \Delta_1,\quad\Delta_2,\quad\Delta_3,\quad
 \Delta_4/\mu,\quad\Delta_5/[\mu^3(\mu-1)]
\]
with $\Delta_j$ the leading Hurwitz minors and
$\Delta_6=a_6\Delta_5$. Thus the Routh column has two sign
changes for $0<\mu<1$ and none for $\mu>1$. The quotients after
removing $\lambda^3$ at zero and $\lambda^2+\omega^2$ at one
are Hurwitz.

Normalize the right and transposed left eigenvectors at $i\omega$ by
$q_{S_0}=p^Tq=1$. Applying \eqref{eq:cosine-cubic} with the mean
inverse on the mass tangent gives the following exact rational bounds
\[
 -0.001444<\Rea(-p^TDq)<-0.001443,\qquad
 -9.693<10^{-12}\Rea c_3<-9.692.
\]
The replay independently checks the slope by implicit differentiation.
Thus this example realizes the supercritical crossing at specified
finite rates. The choice $x=c=10^8$ still imposes a large separation
of reaction scales.

\section{Which directed graphs with private enzymes admit stable stripes?}
\label{sec:private-topology}

Return to the graph and reaction notation of Section~\ref{sec:private-graph}.
Scale the diagonal diffusion matrix by $\rho>0$. The one-site cycle
now gives a starting point for the construction on any strongly
connected directed graph.

\begin{theorem}[Topology with private enzymes]\label{thm:private-topology}
The graph admits positive orbitally exponentially
stable standing stripes bifurcating from a simple mode-one Hopf point
for some positive constants, masses and diagonal mobilities if and only
if it has at least two vertices. For every such graph and every
prescribed $R>7+4\sqrt3$, two mobility values with ratio $R$ suffice.
One mobility value never suffices. The construction selects the
positive masses and holds them fixed through the bifurcation.
This sufficient bound is sharp for the one-site cycle. The next
two sections show how the graph can lower it.
\end{theorem}

\begin{lemma}[Subdivision of a catalytic return]\label{lem:private-subdivision}
Suppose an edge in a private-enzyme graph is subdivided by a new vertex,
using the old arm into the new vertex and one additional arm out of it.
A simple transverse mode-one Hopf point with strictly stable complementary
spectrum on the mass leaf and strictly negative real cubic coefficient
persists for a suitable choice of the new arm and a small change in
$\rho$. The new species may all use any one of the old mobilities.
\end{lemma}

\begin{proof}
Let $I=k_e C_e^*>0$ be the old edge current at equilibrium and $d$
the chosen mobility. Keep the old equilibrium concentrations. For the
new substrate, enzyme and complex choose respectively
\[
 S_* = I\eps(1+\eps),\qquad E_* = I(1+\eps),\qquad C_* = I\eps,
 \qquad
 (a,b,k)=\left(\frac1{I\eps(1+\eps)},1,\frac1\eps\right).
\]
The added arm transmits current $I$, so this is an equilibrium for
the enlarged network. Use its masses for each fixed $\eps>0$.
The new total enzyme solves an autonomous heat equation and has fixed
mean. Its fluctuations contribute only strictly stable modes. We can
work on the invariant subspace of constant new total enzyme for the
Hopf calculation.

Write $u$ for the old deviations, $f(u)=k_e u_{C_e}$ for the old
outgoing flux deviation and $\mathbf e_j$ for the unit vector of the
old receiving substrate. Write the new deviations as
$(\eps Z,-\eps W,\eps W)$. The old equations acquire exactly the term
$\mathbf e_j(W-f(u))$ and the new equations are
\[
 \begin{aligned}
 \eps(\partial_t-\rho d\Delta) Z
    &= f(u)-Z+2\eps W+\frac{\eps ZW}{I(1+\eps)},\\
 \eps(\partial_t-\rho d\Delta) W
    &= Z-(1+2\eps)W-\frac{\eps ZW}{I(1+\eps)} .
 \end{aligned}
\]
On a nonzero cosine mode $n$ put $\mu=\rho n^2$,
$s=\eps(\lambda+d\mu)$. The linearized equations give
\[
 W=H(s) f(u),\qquad
 H(s)=\frac{1}{(1+s)^2+2\eps s}.
\]
Both poles are real and negative and their product is one, so
$|H(s)|\le1$ for $\Rea s\ge0$. Every root with $\Rea\lambda\ge0$
therefore has $u\ne0$ and satisfies
\[
 (\lambda I_{\rm old}+\mu D)u
    = Ju+\mathbf e_j(H(s)-1) f(u),
\]
where $J$ is the old reaction derivative and $I_{\rm old}$ is the
identity. Each diagonal modulus on the left is at least
$(|\lambda|+\mu\min D_{ii})/\sqrt2$. This gives a common bound on
$|\lambda|+\mu$ independent of small $\eps$ and of $\rho$ near its
positive critical value. Only finitely many modes require a local
comparison. On compact spectral sets $H\to1$ analytically, including
the derivatives in $\lambda,\rho$. The eliminated block is invertible
there, so the simple pair continues with its multiplicity and crossing
direction. The implicit function theorem adjusts $\rho$ to the
crossing. Compactness and isolation of the old pair exclude all other
closed-right-half-plane roots for small $\eps$. The mean is Hurwitz
on the enlarged mass tangent by Theorem~\ref{thm:private-graph}.

For the cubic calculation the mean requires particular care. Its
old substrate mass deviation is $-\eps(Z+W)$ on that mode, while
the old enzyme constraints are unchanged. Eliminate one old substrate
by this relation, dropping its redundant equation. At $\eps=0$ the
last two rows impose $Z=W=f(u)$, with invertible coefficient matrix
in $(Z,W)$. The remaining mean equations reduce exactly to the old
mass tangent equations. The same elimination without mass constraints
works on nonzero modes. Hence the quadratic solves at spatial modes
$0,2$ and temporal frequencies $0,2\omega$ converge to the old ones
on the old coordinates. The extra quadratic forcing in the scaled
rows is $O(\eps)$. For the resonant solve write the scaled pencil as
$\lambda M_\eps-A_\eps$ with the two new entries of $M_\eps$ equal
to $\eps$ and the others one. Normalize the right vector $q$ by an
old nonzero coordinate and the left row $p$ by $pM_\eps q=1$.
At zero this pairing is the old simple pairing after elimination.
Thus both vectors remain bounded and the old components have the old
normalization. Projection of the resonant cubic forcing by $p$
converges to the old cubic coefficient, preserving its strict real
sign. The decoupled heat modes are unforced throughout this calculation.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:private-topology}]
For a graph with one vertex every loop combines its two reverse
channels into a single rate $b_e+k_e$. Each resulting pair is
detailed balanced at the positive homogeneous equilibrium $c^*$.
For positive solutions the integral of
$\sum_l(c_l\log(c_l/c_l^*)-c_l+c_l^*)$ has derivative equal to the
negative sum of the diffusion dissipations
$\rho D_{ll}\int|\partial_x c_l|^2/c_l$ and the reaction terms
$\int(F_e-B_e)\log(F_e/B_e)$, with $F_e=a_e S_i E_e$ and
$B_e=(b_e+k_e)C_e$. Periodicity forces every term to vanish,
excluding stripes. On any graph a scalar $D$ simply shifts the
reaction eigenvalues to the left on each nonconstant mode. The
conservation zeros are semisimple since the mass tangent is Hurwitz
and contains the image of the reaction derivative.

Now choose a directed simple cycle of length at least two, which
exists by strong connectivity. Start with the two-arm cycle of
Theorem~\ref{thm:binary-contrast} and subdivide edges by
Lemma~\ref{lem:private-subdivision} until the selected cycle is
obtained. At each step fix a sufficiently small positive parameter
before the next step. This gives the desired Hopf point on the cycle.

For every vertex outside the cycle select one outgoing edge that
strictly decreases directed distance to the cycle. Give those edges
positive kinetics. On all other unused edges start with zero
association and positive unbinding and catalytic constants. Choose
any positive totals for the new enzymes and the same mobility $d$
from the cycle for all added species. Keep the cycle substrate mass
as the enlarged total substrate mass. At this limiting equilibrium
all added complexes and outside substrates vanish, and all added
enzymes are free. The cycle subspace is invariant.

The added total-enzyme fluctuations again contribute stable heat
modes. After removing them the unused complexes decay autonomously.
Ordered from larger distance to smaller, each outside substrate and
its selected complex give a diagonal block
\[
 \begin{pmatrix}-x&b\\x&-b-k\end{pmatrix}
       -\rho n^2 d I_2,\qquad x=aE^*>0.
\]
Its negative trace and positive determinant give strict stability
including at $n=0$. Other added inputs enter only in triangular
order. At the mean eliminate one cycle substrate using the enlarged
total substrate constraint. The cycle remains the final diagonal
block on its original mass tangent. Thus the original simple pair,
isolation and cubic sign persist at the limit, the last because the
invariant cycle contains the center dynamics.

Turn on all omitted association constants by a common small positive
factor. Use the fixed masses just constructed. The mean derivative
is invertible on the tangent at the limiting equilibrium, so the
equilibrium continues smoothly. To verify positivity, take the
positive equilibria given by Theorem~\ref{thm:private-graph} for positive
factors. They stay in the compact nonnegative mass polytope. At any
limit the unused complexes vanish. The vanishing current balance
at the most distant vertices then forces their selected complexes
and substrates to vanish. Descending in distance gives the same
conclusion at every outside vertex, leaving the unique cycle
equilibrium. Thus the positive equilibria coincide locally with the
implicit continuation. The Jacobians stay bounded, so the diagonal
diffusion estimate again reduces isolation to finitely many modes.
Transversality adjusts $\rho$, and the simple normalized eigenvectors
and quadratic solves vary continuously. The strict cubic sign survives.
At these fixed positive kinetics Proposition~\ref{prop:pdehopf} gives
positive, orbitally exponentially stable standing
stripes on the supercritical side. The entire construction uses only
the two original mobility values.
\end{proof}

\section{Sharp diffusion contrast on unidirectional rings}
\label{sec:private-ring-contrast}

Consider $n\ge2$ substrate states, indexed cyclically, with a different
enzyme for every directed step,
\[
 S_j+E_j \ \mathop{\rightleftharpoons}^{k_j}_{u_j}\ C_j
 \ \xrightarrow{c_j}\ S_{j+1}+E_j.
\]
Write $D$ for diagonal diffusion with entries $(a_j,e_j,b_j)$ on
$(S_j,E_j,C_j)$. The case $n=2$ is the one-site cycle.
For a fixed spatial mode the linearized equations reduce to a product
of complex numbers, one per arm. We distinguish nonpositive from positive
total winding when the product equals one. The former needs the
same angle spread as in the two-arm case. The latter lowers the
least contrast once $n\ge4$.

\subsection{The linear threshold}
\label{sec:ring-contrast}

\begin{theorem}[Sharp frequency and contrast envelope]
\label{thm:ring-contrast}
Let $0<L\le H$, $R=H/L$ and
$\alpha_d(\omega)=\arctan(\omega/d)$. At fixed $\omega>0$, there
exist positive kinetics, positive equilibrium concentrations and
mobilities in $[L,H]$ such that $i\omega$ is an eigenvalue of $J-D$
if and only if
\begin{equation}\label{eq:ring-envelope}
 3(\alpha_L-\alpha_H)>\pi
 \qquad\text{or}\qquad
 2\alpha_L-\alpha_H>\frac{\pi}{2}+\frac{\pi}{n}.
\end{equation}
The angles on the left are evaluated at $\omega$. The two endpoint
mobilities suffice whenever either inequality holds.

Define $R_n=7+4\sqrt3$ for $n=2,3$. For $n\ge4$ let $R_n$ be the
unique $r>2$ satisfying
\[
 2\arctan v-\arctan(v/r)=\frac{\pi}{2}+\frac{\pi}{n},
 \qquad v=\sqrt{\frac{r(2r-1)}{r-2}}.
\]
Then $R_n$ decreases strictly from $n=3$ onwards to $2$.
If $R\le R_n$, then $J-\mu D$ is Hurwitz for every $\mu>0$
and every positive realization with mobilities in $[L,H]$.
If $R>R_n$, a strictly unstable conjugate pair is attainable using
only $L,H$. In fact, for $H>L$, at fixed
$\mu>0$ the supremum of the spectral abscissa over these choices is
\[
 \mu\,\frac{H-R_n L}{R_n-1}.
\]
This supremum is never attained.
\end{theorem}

\begin{proof}
\emph{The arm equation.}
Suppress the arm index and put $x=kE^*$, $y=kS^*$. Every positive
$(x,y,u,c)$ is realizable independently by taking unit catalytic
flux in each arm, so that
\[
 C^*=1/c,\qquad k=xyc/(u+c),\qquad S^*=y/k,\qquad E^*=x/k .
\]
At spectral parameter $z$ with $\Rea z\ge0$, put
$A=z+a$, $B=z+b$, $Q=z+e$. Denote the
perturbations by hats and write $h_j=c_j\widehat C_j$. The enzyme
and complex equations give $Q\widehat E=-B\widehat C$ and
$x\widehat S=(B+u+c+yB/Q)\widehat C$. Adding the substrate and
complex equations gives $h_{j-1}=M_j h_j$, where
\[
 M=P+\frac{y}{xc}G,\qquad
 P=(1+A/x)(1+B/c)+\frac{uA}{xc},\qquad G=\frac{AB}{Q}.
\]
Thus $\prod_j M_j=1$ is necessary and sufficient. Indeed a nonzero
solution of the cyclic recursion determines every other component,
and $h=0$ forces the whole vector to vanish. At a real $z\ge0$ each
$M_j>1$, excluding real nonnegative roots as well.

\emph{A bound on the logarithm of the modulus.}
Now take $z=i\omega$, $\omega>0$. Set $\delta=\arg P$,
$f=\arg G=\alpha_a+\alpha_b-\alpha_e$,
$\theta=\arg M$ with principal arguments. The two summands of $P$
give $0<\delta<\alpha_a+\alpha_b$, hence
$-\pi/2<f-\delta<\pi$. The angle $\theta$ lies between $\delta$ and
$f$. Both $1+B/c$ and
\[
 P/(1+B/c)=1+A/x+\frac{uA}{xc(1+B/c)}
\]
have real part greater than one, since
$\Rea(A/(1+B/c))>0$. Their arguments add to $\delta$,
so convexity of $-\log\cos$ gives
\[
 \log|P|> \mathfrak b(\delta),\qquad \mathfrak b(v)=-2\log\cos(v/2).
\]
If $\theta\le\delta$, adding the $G$ term increases the modulus
since $-\pi/2<f-\delta\le0$. If $\theta>\delta$, projection
perpendicular to $G$ gives
\[
 \log|M|=\log|P|+
 \log\frac{\sin(f-\delta)}{\sin(f-\theta)}
 >\mathfrak b(\delta)+\int_\delta^\theta\cot(f-v)\,dv .
\]

Let $\ell=\min_j f_j$, $U=\max_j f_j$. If $U\le\pi/2$ every
modulus exceeds one by these bounds. Suppose $U>\pi/2$.
For $\theta\ge0$ the same bounds yield $\log|M|>\theta\cot U$.
Indeed $\cot U<0$, and when $\theta>\delta$ the integrand is
at least $\cot U$ over $[\delta,\theta]$.
If $\theta<0$, necessarily $\ell\le f<\theta<0<\delta$, and
\[
 \log|M|>\int_\theta^\delta\cot(v-f)\,dv
 \ \ge\ \theta\cot\ell .
\]
Indeed $0<v-f<\pi/2$ in this integral and $v-f\le-\ell$ up to
$v=0$. Consequently if $U-\ell\le\pi$, every arm satisfies
$\log|M|>\theta\cot U$, since for negative angles
$\cot\ell=\cot(\ell+\pi)\le\cot U$. Summing gives
$0>\cot U\sum_j\theta_j$ whenever the product is one. Hence a
return with nonpositive total angle requires $U-\ell>\pi$.
Since $U-\ell\le3(\alpha_L-\alpha_H)$, this forces the first
inequality of \eqref{eq:ring-envelope}.

For a positive winding use $p=2U-\pi$ and $s=-\cot U=\tan(p/2)>0$.
We claim that
\[
 \log|M|>s(\theta-p).
\]
For $\theta\le\delta$ this follows from $\mathfrak b'(p)=s$ and convexity
of $\mathfrak b$. For $\theta>\delta\ge p$ use in addition
$\cot(f-v)\ge\cot(U-p)=s$ on $[\delta,\theta]$.
For $\theta>\delta$ and $\delta<p$, we have
$\mathfrak b'(v)=\tan(v/2)\ge\cot(U-v)$ on $[0,\delta]$. Thus
$\log|M|>\int_0^\theta\cot(U-v)\,dv$. This last integral is convex
on $[0,U)$, vanishes at $p$ and has slope $s$ there. This proves
the claim in all cases. Summing at a positive winding gives
$2\pi\le\sum_j\theta_j<np$, forcing the second inequality of
\eqref{eq:ring-envelope} since $U\le2\alpha_L-\alpha_H$.

\emph{Exact realization.}
For the first inequality choose two arms with triples
$(H,L,H)$ and $(L,H,L)$. Their angles satisfy $f_2-f_1>\pi$.
In particular $f_1<0<f_2$. The system
\[
 1+\frac{1}{g_1G_1}+\frac{1}{g_2G_2}=0
\]
is a real linear system in $1/g_1,1/g_2$ with a unique strictly
positive solution, since the negative real ray lies strictly inside
the cone generated by $1/G_1,1/G_2$ and the rays are independent.
It is equivalent to $(1+g_1G_1)(1+g_2G_2)=1$. Set
$x=c=1/\eps$, $u=1$ throughout, $y_j=g_j/\eps^2$ on the two
chosen arms and $y=1$ on any others, whose mobilities may be
chosen at either endpoint. At $\eps=0$ the normalized factors
extend analytically to the two displayed factors and ones elsewhere.
The product equation has invertible real derivative in $(g_1,g_2)$
there, since the linear system above differs from the product
residual only by multiplication by a nonzero complex factor and a
nonsingular change of variables. The implicit function theorem
therefore gives strictly positive finite realizations at small
$\eps>0$.

For the second inequality use $(L,H,L)$ on every arm. Put
$\zeta=\exp(2\pi i/n)$. The angle of $\zeta-1$ is
$\pi/2+\pi/n$, strictly between $\arg A$ and $f$.
With $u=1$, $c=1/\eps$, $x=1/t$ and $y=g/(\eps t)$ the equation
$M=\zeta$ is
\[
 t[A+\eps A(B+1)]+gG=\zeta-1-\eps B .
\]
This linear system has a strictly positive solution at zero, hence
also for small $\eps>0$. Each arm then contributes $\zeta$ and
their product is one.

\emph{Optimization and spectral shift.}
Write $v=\omega/L$. The difference $\alpha_L-\alpha_H$ is
maximal at $v=\sqrt R$ with value $2\arctan\sqrt R-\pi/2$.
The first test thus becomes $R>7+4\sqrt3$ after optimizing over
frequency. The derivative in $v$ of $2\arctan v-\arctan(v/R)$ has
the sign of $R(2R-1)+(2-R)v^2$. The supremum is $\pi/2$ for
$R\le2$. For $R>2$ the maximum is attained at the displayed $v$,
increases strictly and continuously from $\pi/2$ to $\pi$ as $R$
increases from $2$ to infinity. At $R=7+4\sqrt3$ this maximum is strictly
less than $5\pi/6$ since $\alpha_L<\pi/2$ and
$\alpha_L-\alpha_H\le\pi/3$. It is strictly greater than
$3\pi/4$, the value at $v=\sqrt R$ where the derivative is positive.
This proves the stated choice of threshold and its dependence on $n$.

Finally at $\mu>0$, any prospective root $\sigma+i\omega$ with
$\sigma>-\mu L$ corresponds to a purely imaginary root with
mobilities $\mu d+\sigma$. Frequency zero is excluded by the
real-root test. The ratio of the bounding endpoints
must exceed $R_n$, so
$\sigma<\mu(H-R_nL)/(R_n-1)$. For $H>L$ the right side exceeds
$-\mu L$, and every intermediate $\sigma$ is realized by applying
the construction to these shifted endpoints and undoing the shift.
For $H=L$ the phase inequalities fail for every $\sigma>-\mu L$.
In particular, at threshold $R=R_n$ every nonconstant mode is
strictly stable, although the supremum of its growth rate is zero.
\end{proof}

\subsection{Attaining stable onset arbitrarily close to the threshold}

\begin{theorem}[Sharpness for stable waves]
\label{thm:private-ring-contrast}
For every $n\ge2$ the infimum of contrasts at a simple first-mode
Hopf onset of locally exponentially orbitally stable positive standing
waves is $R_n$ of Theorem~\ref{thm:ring-contrast}. Kinetics and
positive masses may be chosen for each realization and are held
fixed during the bifurcation.
For $n=2,3$ every contrast $R>R_n$ is realizable. For each
$n\ge4$ there is a $\kappa_n>0$ such that every contrast in
$(R_n,R_n+\kappa_n)$ is realizable with identical kinetics on
all arms and diffusivities
$(1,R,1)$. In this last construction the bifurcation parameter
is the common free-enzyme diffusivity, and the stable waves occur
on the higher-contrast side of the crossing. The infimum over
all unidirectional rings is two. Neither the fixed-size infima
nor the overall one are attained.
\end{theorem}

\begin{proof}
Theorem~\ref{thm:ring-contrast} gives every lower bound.
For $n=2,3$ the sufficiency follows from
Theorem~\ref{thm:private-topology}, with the overall diffusion
scale as parameter. Now fix $n\ge4$. Put
\[
 H_{\mu,R}(z)=\frac{(z+\mu)^2}{z+R\mu},\quad
 \phi_R(v)=2\arctan v-\arctan(v/R),\quad
 \lambda=\exp(2\pi i/n).
\]
Here $\mu$ is a squared spatial wavenumber. Write
$\omega_n=\sqrt{R_n(2R_n-1)/(R_n-2)}$, so that
$\phi_{R_n}$ attains its unique maximum at $\omega_n$.

\emph{Realizing the crossing near the phase maximum.}
Write $z_*=i\omega_n$, $H_*=H_{1,R_n}$ and
$g_*=(\lambda-1)/H_*(z_*)>0$, using the defining angle.
Use diffusivities $(1,R,1)$ for $(S_j,E_j,C_j)$ and choose
\[
 C^*=1,\quad S^*=1+\eps,\quad E^*=\eps(1+\eps)/g,\qquad
 k=\frac{g}{\eps^2(1+\eps)},\quad u=1,\quad c=1/\eps .
\]
This balances the homogeneous reaction at every arm and gives
binding derivatives $x=1/\eps$, $y=g/\eps^2$ with respect to
substrate and enzyme. For the cyclic shift $(Pv)_j=v_{j-1}$
let $\xi$ range over its eigenvalues, the $n$th roots of unity.
The arm equation at $\mu>0$ on $Pv=\xi v$ is
\begin{equation}\label{eq:ring-dispersion}
 F=1-\xi+g H_{\mu,R}(z)+2\eps(z+\mu)
                   +\eps^2(z+\mu)(z+\mu+1)=0 .
\end{equation}
Elimination divides only by nonzero rates and by $z+R\mu$.
Equivalently, multiplying $F$ by $z+R\mu$ and dividing by $\eps^2$
gives the monic characteristic polynomial.

Set $\xi=\lambda,\ \mu=1,\ z=z_*$. At the limiting solution
$(R,g,\eps)=(R_n,g_*,0)$ the two real columns for $(g,\eps)$,
written as complex numbers, are $H_*(z_*)$ and $2(1+z_*)$.
Their arguments are respectively above and below $\pi/2$, with
difference less than $\pi$. The implicit function theorem gives
analytic $g(R),\eps(R)$. Taking the imaginary part of the
differentiated equation after division by $H_*(z_*)$ yields
\[
 2\operatorname{Im}\frac{1+z_*}{H_*(z_*)}\,\eps'(R_n)
    +\frac{g_*\,\omega_n}{R_n^2+\omega_n^2}=0.
\]
Thus $\eps(R)>0$ on a sufficiently small right neighborhood.
To test transversality, now hold the kinetics fixed and vary only
the enzyme diffusivity. Since $|H_*(iv)|$ increases strictly with
positive derivative at $\omega_n$ and $\phi'_{R_n}(\omega_n)=0$,
$H_*'(z_*)/H_*(z_*)$ is strictly negative imaginary. Thus the root is
simple and its limiting velocity
\[
 \left.\partial_R z\right|_{g,\eps\ {\rm fixed}}
     =\frac{H_*(z_*)}{H_*'(z_*)}\,\frac{1}{z_*+R_n}
 \quad\text{at }(g,\eps,R)=(g_*,0,R_n)
\]
has positive real part. Both strict conclusions persist.

\emph{All spatial modes.}
At $\mu=0$ the enzyme masses eliminate the enzyme variations.
For $\xi\ne1$ the remaining quadratic is
$\eps^2 z^2+(g+2\eps+\eps^2)z+1-\xi=0$.
Its roots lie in the open left half-plane since
$1+(g+2\eps+\eps^2)z+\eps^2 z^2$ factors as
$(1+d_1z)(1+d_2z)$ with $d_1,d_2>0$. Its modulus
is greater than one at every nonzero $z$ in the closed right
half-plane. At $\xi=1$ the total substrate
constraint removes the zero root, leaving a negative root.
At $R=1$ equal diffusion therefore stabilizes every $\mu>0$ as well,
including the shifted mass directions.

Fix the constructed kinetics at a proposed crossing $R=R_c$ and
vary the diffusion parameter from one to $R_c$. Real nonnegative
roots are impossible by \eqref{eq:ring-dispersion}. For $\Rea z\ge0$
divide the same equation by $z+\mu$. The real part is at least
$g/R-2/\mu$, so the relevant $\mu$ are uniformly bounded as
$R_c\downarrow R_n$. For $z=i\omega$, $\omega>0$, we also have
\[
 \operatorname{Im}H_{\mu,R}(i\omega)
 =\omega\,\frac{(2R-1)\mu^2+\omega^2}{R^2\mu^2+\omega^2}
 \ge\omega/R,
 \qquad \omega\le R/g ,
\]
where the second inequality follows from the imaginary part of
\eqref{eq:ring-dispersion}. Any additional imaginary crossing along a sequence
$R_c\downarrow R_n$ would therefore limit, after passage to a
subsequence, to
\[
 g_*\mu H_{1,R}(i\omega/\mu)=\xi-1,\qquad
 1\le R\le R_n,\quad \mu\in\{1,4,9,\ldots\}.
\]
Zero frequency is impossible. The smallest argument of $\xi-1$
with positive imaginary part is $\pi/2+\pi/n$. The phase maximum
forces $\xi=\lambda$, $R=R_n$ and $\omega/\mu=\omega_n$.
The modulus then forces $\mu=1$. Simplicity and the nonzero
crossing speed make the real system in $(R,\omega)$ locally
invertible, excluding the additional crossing. This proves stability
of the full complementary spectrum at $R_c$.

\emph{The cubic from two phases.}
Use deviations $s=S-S^*$,
$f=-g(E-E^*)/\eps$, $w=g(E+C-E^*-1)/\eps$ and
$T=s+\eps(w+f)/g$. Products below are componentwise.
The exact transformed equations are
\[
 \begin{aligned}
 T_t&=\Delta T+(P-I)(w+f)/g,\\
 w_t&=\Delta w-(R-1)\Delta f,\\
 (\eps^2/g) f_t&=(R\eps^2/g)\Delta f+s-f-sf/(1+\eps)
                       -\eps(1+\eps)(w+f)/g .
 \end{aligned}
\]
The spatial means of $w$ and the mean of $\sum_j T_j$ vanish.
In the limiting coefficient calculation set $\eps=0$, $g=g_*$
and $R=R_n$. This gives $T=s$ and
$f=s/(1+s)=s-s^2+s^3+O(s^4)$. Eliminating $w$ on a harmonic
with temporal exponent $z$, spatial eigenvalue $\mu$ and chemical
character $\xi$ gives
\[
 H_{\mu,R_n}(z)s=\frac{\xi-1}{g_*}f .
\]
At $\mu=0$ use $w=0$ and $H_{0,R_n}(z)=z$, imposing $s=0$ for
the mean character $\xi=1$ there.

Normalize the first term of $s$ as
$A v_\lambda\cos x+\bar A\bar v_\lambda\cos x$,
where $(v_\xi)_j=\xi^{-j}$ and $\dot A=z_* A$ at linear order.
Products of characters multiply their eigenvalues. The $A\bar A$
correction to $s$ has $\xi=1$ and vanishes in both spatial
harmonics, by the mean constraint at $\mu=0$ and by
$H_{4,R_n}(0)>0$ at $\mu=4$. For $A^2$ put
\[
 K=\frac{\lambda^2-1}{g_*},\qquad
 B_\mu=\frac{K}{H_{\mu,R_n}(2z_*)-K},\qquad \mu=0,4 .
\]
The $A^2$ coefficient of $s$ is
$-v_{\lambda^2}(B_0+B_4\cos(2x))/2$ by the cosine square identity.
Consequently the resonant coefficient of $-s^2+s^3$ is
$B_0+B_4/2+9/4$, since $\cos x\cos(2x)$ contributes half to
$\cos x$ and $\cos^3 x$ contributes three quarters. The cubic
coefficient in $\dot A=z_*A+\ell A|A|^2+\cdots$ is
\[
 \ell=\frac{H_*(z_*)}{H_*'(z_*)}
 \left(\frac34+\frac{2z_*}{2z_*-K}
       +\frac12\frac{H_{4,R_n}(2z_*)}{H_{4,R_n}(2z_*)-K}\right).
\]
Indeed the linear resonant residual contributes $H_*'(z_*)\ell$,
as follows by applying the linear operator to
$\partial_z e^{zt}$ at $z_*$, or by clearing its denominator
before taking the derivative. The right side forcing is
$H_*(z_*)(B_0+B_4/2+9/4)$.

The prefactor is strictly positive imaginary. Since $\Rea K<0$,
the first fraction in parentheses has positive imaginary part.
For the second fraction use
\[
 0<\arg H_{4,R_n}(2z_*)=\phi_{R_n}(\omega_n/2)
  <\frac{\pi}{2}+\frac{\pi}{n}
  <\arg K=\frac{\pi}{2}+\frac{2\pi}{n}\le\pi .
\]
Thus $K/H_{4,R_n}(2z_*)$ lies in the open upper half-plane, as does
the reciprocal of one minus that quotient. This gives
$\Rea\ell<0$, including the case $n=4$ where $K$ is negative real.

\emph{Persistence of the sign.}
Only finite harmonic solves enter this limiting argument. In the
transformed equations the coefficient of $f$ in the linear algebraic
equation at $\eps=0$ is nonzero. The mean restriction is regular in
$(T,w,f)$, and after eliminating $f$ the zero-frequency and
double-frequency forced blocks are invertible. Indeed the only
imaginary roots of the limiting nonconstant blocks are the
identified pair, by the same phase and modulus argument. At zero
spatial frequency the reduced mean spectrum consists of
$(\xi-1)/g_*$ for $\xi\ne1$. The critical equation with its
$s$ amplitude fixed has the nonzero derivative $H_*'(z_*)$.
Hence the quadratic solves and cubic solvability condition depend
continuously on the coefficients at $\eps=0$, without dividing the
last evolution equation by $\eps^2$. The strict sign persists for
each sufficiently close $R_c>R_n$.

For each such positive realization Proposition~\ref{prop:pdehopf}
applies on the mass leaf. Increasing $R$ slightly past $R_c$ at
fixed kinetics and masses gives the stated stable branch.
Positivity follows by uniform closeness
to the strictly positive equilibrium. No uniform amplitude interval
as $n\to\infty$ or $R_c\downarrow R_n$ is needed.
\end{proof}

\section{Stable waves on bidirectional cycles near equal diffusion}
\label{sec:bidirectional}

Why does adding a reverse edge at each vertex remove the contrast
gap of a unidirectional ring? For the first Fourier mode around
the graph, put $\theta=2\pi/n$. The two directed differences have
symbols $e^{\pm i\theta}-1$. Their real parts add and their imaginary
parts cancel. A small imbalance acts on the scale of $\sin\theta$,
whereas each real part has magnitude $1-\cos\theta$. Their ratio is
\[
 \frac{\sin\theta}{1-\cos\theta}=\cot(\pi/n)\sim\frac n\pi.
\]
Thus an imbalance of order $1/n$ can compete with the damping.
We produce it by changing only the diffusivity of the free enzymes
in one direction. We must still isolate a single crossing among all
graph and spatial modes and prove that its waves attract.

\begin{theorem}[No uniform contrast gap on private-enzyme graphs]
\label{thm:bidirectional}
For every $\eta>0$ there is a finite bidirectional cycle with a
distinct enzyme on each directed edge and diagonal diffusivities in
$\{1,1+\delta\}$, $0<\delta<\eta$, supporting a positive locally
exponentially orbitally stable standing stripe on the Neumann
interval $(0,\pi)$. It arises by an isolated supercritical first-mode
Hopf bifurcation at fixed masses. The well-mixed system is globally
attracting on each positive mass leaf, and there is no nonconstant
nonnegative stationary solution there. Thus the infimum of the
contrast for this onset over finite private-enzyme graphs is one.
It is not attained.
\end{theorem}

\begin{proof}
Theorem~\ref{thm:private-graph} gives the chemical and stationary statements.
When diffusion is scalar each nonconstant spatial mode shifts the
chemical spectrum strictly left. For the construction, index $n$
substrates modulo $n$. The plus edge from $j$ converts to $j-1$ and
the minus edge to $j+1$, each by one reversible binding followed by
irreversible catalysis. Write $\theta=2\pi/n$, $\zeta=e^{i\theta}$,
and scale $h$ to keep the first graph harmonic's damping fixed
as $n$ increases. We use a fixed $b>0$ and take
\[
 h(1-\cos\theta)=b,\qquad
 x=c=1/\eps,\qquad y=1/(h\eps^2),\qquad u=1.
\]
We choose $b$ below by minimizing the limiting coefficient of
$n\delta_n$ within this family.
Use the unit-current realization of Section~\ref{sec:one-site-isolation}.
The concentrations and association constant are
\[
 S_j^*=\eps(1+\eps),\qquad E_\pm^*=h\eps^2(1+\eps),\qquad
 C_\pm^*=\eps,\qquad k^\text{+}=\frac1{h\eps^3(1+\eps)} .
\]
This choice is consistent on both outgoing edges.
Only the plus enzymes diffuse at
$1+\delta$. In this proof $n$ is taken large first, then $\eps>0$
small depending on $n$.

\emph{The two transfer terms.}
Scale deviations of free substrate, bound complex and free enzyme as
$\eps s,\eps^2 v_\pm,\eps^2 f_\pm$. For spatial eigenvalue $m=j_x^2$
and time exponent $z$ put $A=z+m$, $\delta_+=\delta$,
$\delta_-=0$. On graph harmonic $\zeta^{kj}$ the exact equations
are
\[
\begin{aligned}
 A(s+\eps(v_++v_-))&=(\zeta^k-1)v_++(\zeta^{-k}-1)v_-,\\
 (A+\delta_\pm m) f_\pm&=-A v_\pm,\\
 (\eps^2 A+\eps(1+\eps))v_\pm
 &=s+f_\pm/h+[s f_\pm]/[h(1+\eps)] .
\end{aligned}
\]
Brackets in the numerator mean the indicated harmonic of the pointwise product.
At $m=z=0$ the enzyme masses set $f_\pm=-v_\pm$. At the
additional graph mean $k=0$ the first row is replaced there by the
vanishing substrate mass deviation. For $m>0$ and $\Rea z\ge0$
the linear solution has $v_\pm=W_\pm s$, where
\[
 W_\pm=\left(\eps^2 A+\eps(1+\eps)+
                 \frac{A}{h(A+\delta_\pm m)}\right)^{-1}.
\]
It has positive real part and modulus at most $h(1+\delta)$
since the real part of $A/(A+\delta_\pm m)$ is at least
$1/(1+\delta)$. The first row forces $|A|\le4h(1+\delta)$.
This excludes loss through unbounded spatial or temporal frequencies
as $\eps\downarrow0$ for fixed $n$.

\emph{A single critical pair.}
At $\eps=0$ the linear scalar equation has symbol
\[
 D_k(z,m)=A+T_k,\qquad
 T_k=2b_k+\delta m (b_k-i d_k)/A,\qquad
 b_k=h(1-\cos k\theta),\quad d_k=h\sin k\theta.
\]
At $\delta=0$ it is strictly stable for $m>0$. By conjugacy consider
$0<k\theta\le\pi$. The graph mean has $D_0=A$.
At a neutral point $z=i\omega$ the real and imaginary parts after
multiplication by $A$ give
\[
 \omega^2=m^2+(2+\delta)b_k m,\qquad
 2\omega(m+b_k)=\delta m d_k .
\]
At $k\theta=\pi$ the second equation would force $\omega=0$,
contradicting the first. Otherwise $\omega>0$ and with $p=m/b_k$ the test is
\[
 (1+p)^2(1+(2+\delta)/p)
   =\tfrac14\delta^2\cot^2(k\theta/2).
\]
For $k=m=1$, choose the unique positive solution $\delta_n$ of
\[
 \delta_n\cot(\theta/2)=2(1+1/b)\sqrt{1+(2+\delta_n)b}.
\]
Indeed the squared equation is quadratic with roots of opposite
signs. Its positive root tends to zero as $\theta\to0$, and
\[
 n\delta_n\longrightarrow C(b)=2\pi(1+1/b)\sqrt{1+2b},
 \qquad
 \frac{C'(b)}{C(b)}=\frac{b^2-b-1}{b(1+b)(1+2b)}.
\]
The unique minimum in this family occurs at $b=\varphi$, with value
$2\pi\varphi^{5/2}$ since $1+2\varphi=\varphi^3$. For comparison
$C(3/2)=20\pi/3$. We treat both $b=\varphi$ and $b=3/2$.

For large $n$ and
$0\le\delta\le\delta_n$, the right side of the test for $k\ge2$
is at most one quarter of its critical value, since
$\cot(k\theta/2)\le\cot\theta<\frac12\cot(\theta/2)$.
The critical value tends to $C(b)^2/(4\pi^2)\le100/9$.
The left side exceeds eight by $(1+p)^2/p\ge4$.
For $k=1$ and $m\ge4$, $p\ge4/b>12/5$ and the left side exceeds
$(17/5)^2>100/9$.
This leaves just the claimed pair. The complex polynomial $A D_k$
has derivative $2(A+b_k)$ at the root. There the real part of
$dz/d\delta$ has the sign of
\[
 d_k\omega-b_k(m+b_k)
 =(m+b_k)\left(\frac{2\omega^2}{\delta m}-b_k\right)>0
\]
by the two neutral equations.
Thus the crossing is simple and transverse.

\emph{The sign that selects stable waves.}
At $\eps=0$ the binding relation yields $f_\pm=-h\phi(s)$ with
$\phi(s)=s/(1+s)$. The substrate equation is therefore
$A s+T_k[\phi(s)]=0$, with $T_k$ evaluated at each output
harmonic. Normalize the leading substrate wave as
$\zeta^j e^{zt}\cos x$ plus its conjugate, $z=i\omega$.
The temporally constant responses have graph index zero. Their
substrate components vanish by the mass condition at $m=0$ and by
$D_0(0,4)=4$ at $m=4$. Write
\[
 R_m=\frac{2z+m}{D_2(2z,m)},\qquad m=0,4.
\]
At twice the temporal frequency the two substrate corrections are
$(1-R_m)/2$ since $\cos^2x=(1+\cos 2x)/2$. The cubic in $\phi$
contributes $9/4$ at resonance. The two second-order corrections
subtract $(1-R_0)+(1-R_4)/2$. Using $T_1=-A$ at resonance and the
simple pole of $D_1^{-1}$ gives the ordinary cosine cubic
\[
 c_3=\frac{1+z}{\partial_z D_1(z,1)}
        \left(\frac34+R_0+\frac12R_4\right).
\]
Put $w=\sqrt{1+2b}$. At $\delta_n$ as $n\to\infty$ we have
$z\to iw$, $b_2\to4b$, $\delta_n d_1\to2w(1+b)$ and
$\delta_n d_2\to4w(1+b)$. Using the derivative of $A D_1$ at
the root gives
\[
 \frac{1+z}{\partial_z D_1(z,1)}
 \longrightarrow \frac{-b+iw}{1+b+iw}
 =\frac{1+b-b^2+iw^3}{(1+b)^2+w^2}.
\]
The two response factors satisfy
\[
 R_0\longrightarrow\frac{iw}{4b+iw},\qquad
 R_4\longrightarrow\frac{(4+2iw)^2}{12w^2}.
\]
In the second denominator the imaginary terms cancel because
$16w+16bw=16w(1+b)$. At the minimizing $b=\varphi$ the limiting
prefactor is purely imaginary with positive imaginary part. Both
response factors have positive limiting imaginary parts, so the
limiting real cubic is strictly negative. At $b=3/2$ the prefactor
tends to $(1+32i)/41$ and $(R_0,R_4)\to((1+3i)/10,2i/3)$,
giving $\Rea c_3\to-233/492<0$.

\emph{Return to the PDE.}
Fix $n$ sufficiently large. The complex and enzyme pivots and
the simple critical residue continue analytically in $\eps$.
For the mean spatial mode the enzyme constraints give $f_\pm=-v_\pm$.
At zero temporal frequency the graph mean mass equation then has
a unique limiting solution, with $s=0$ and both $v_\pm$ determined
by the binding equations. At other graph indices the homogeneous
limiting scalar symbol is $z+2b_k$ off the conserved graph mean.
At the graph mean and nonzero temporal frequency it is $z$.
Thus all second-order solves used above are regular. For the finite
homogeneous mode, strict stability on the mass tangent also follows
from the chemical contraction. The high-frequency bound and
compactness exclude any other critical modes for small $\eps$,
and the implicit function theorem continues the crossing to
$\delta=\delta_n+O_n(\eps)$. Stability up to the crossing follows
by continuation from equal diffusion. The finite cubic converges
to the one just computed because the four harmonic solves and
simple residue suffice for the third-order projection.

Choose $n$ so that $\delta_n<\eta/2$, then $\eps$ sufficiently
small and finally $\delta$ just above this crossing but below $\eta$.
For this fixed positive system the Neumann Laplacian with positive
diagonal coefficients generates an analytic semigroup on the
fixed-mass tangent. The polynomial reaction is smooth on the
one-dimensional $H^1$ algebra. Proposition~\ref{prop:pdehopf} gives an attracting periodic
branch on that leaf. Smallness in $H^1$ preserves positivity. The mode-one
coefficient is nonzero, completing the proof.
\end{proof}

The contrast tends to one because both network size and kinetics
vary. For any one finite graph, Theorem~\ref{thm:private-inverse-size}
excludes instability for all sufficiently small contrasts above one.

\begin{corollary}[A finite comparison with unidirectional rings]
\label{cor:bidirectional-below-two}
Every bidirectional cycle with $n\ge25$ substrate vertices admits
the stable onset of Theorem~\ref{thm:bidirectional} at contrast
strictly below two.
\end{corollary}
\begin{proof}
Take $b=3/2$ and $n\ge25$. At $\delta=1$ the left side of the
crossing equation exceeds the right side, since
\[
 \cot(\pi/n)\ge\cot(\pi/25)>
 \frac{25}{\pi}-\frac{\pi}{50}>\frac{47}{6}>
 \frac{10}{3}\sqrt{\frac{11}{2}} .
\]
Here we used $\sin x<x$, $\cos x>1-x^2/2$ and $\pi<22/7$.
Thus $\delta_n<1$. The critical right side of the neutral test
is below $(25/9)(11/2)<16$. For $k\ge2$ its quarter is below
four. For $k=1$ and $m\ge4$ the left side exceeds
$p^2+4p+5>16$ since $p\ge8/3$.

At this crossing write $t=\cos\theta>24/25$, so that
$b_2=3(1+t)$ and $4<\omega^2=4+3\delta_n/2<11/2$.
Denote the cubic prefactor by $P$. The preceding formulas give
\[
 P=\frac{5-\omega^2+2i\omega(4+\omega^2)}{25+4\omega^2},
 \qquad R_0=\frac{i\omega}{b_2+i\omega}.
\]
Hence $|\Rea P|\le1/41$, $\Ima P>2/3$, $|R_0|<1$ and
$\Ima R_0=\omega b_2/(b_2^2+\omega^2)>1/4$.
Using $\delta_n d_2=10\omega t$, we get
\[
 R_4=\frac{16-4\omega^2+16i\omega}
 {16-4\omega^2+(8+4\delta_n)b_2+28i\omega(1-t)}.
\]
The numerator has modulus $16+4\omega^2<38$ and negative real
part. The denominator has real part greater than $40$ and positive
imaginary part. Thus $|R_4|<1$ and $\Ima R_4>0$, giving
$\Rea c_3<(9/4)/41-(2/3)/4<0$. The fixed-$n$ return to positive
$\eps$ now applies with the strict allowance $1-\delta_n$.
\end{proof}

\section{The sharp linear contrast constant for private enzymes}
\label{sec:spiral-contrast}

The distance estimate of Theorem~\ref{thm:private-inverse-size}
counts substrates but discards the directions of their complex amplitudes.
To retain those directions we use the support function of a plane convex set.
Return to the full class of Section~\ref{sec:private-graph}, including
parallel edges. Write $\delta=R-1$, and let $\Delta_n$ be the
infimum of $\delta$ for which some such graph on $n$ substrates at
a positive homogeneous equilibrium has an eigenvalue of $J-\mu D$
with strictly positive real part for some $\mu>0$.

For $0<\theta<\pi/2$ put
\[
 \Psi_\theta(l)=(2\pi-l)\tan\theta+
        \log\frac{\cos(\theta-l)}{\cos\theta},
 \qquad 0\le l<\pi/2+\theta .
\]
It decreases strictly for $l>0$, since its derivative is
$\tan(\theta-l)-\tan\theta$. It is positive at $2\theta$ and
tends to $-\infty$ at the right endpoint. Denote its unique
zero by $L(\theta)$, a continuous function by the implicit
function theorem.

\begin{theorem}[Sharp asymptotic linear threshold]
\label{thm:spiral-contrast}
If $J-\mu D$ has an eigenvalue in the closed right half-plane for
some $\mu>0$, then
\[
 n\delta>C_*,
 \qquad C_*=\inf_{0<\theta<\pi/2}
 \frac{L(\theta)}{\sin(2\theta)} ,
 \qquad 2<C_*<3\pi/4 .
\]
Moreover $\lim_{n\to\infty} n\Delta_n=C_*$.
\end{theorem}

\begin{proof}
\emph{The spectral equations.}
At equilibrium write $x_e=a_e E_e^*$ and $y_e=a_e S_i^*$.
For an eigenvalue $z$ with $\Rea z\ge0$, initially put
$q_X=z+\mu d_X$. Adding the enzyme and complex rows in the
right null system gives $q_{E_e}u_{E_e}+q_{C_e}u_{C_e}=0$.
Eliminate $u_{E_e}$ by this equation, retaining the complex row,
and transpose the remaining square matrix. Its null equation is
\begin{equation}\label{eq:spiral-transpose}
 q_{S_i}t_i=\sum_{e:i\to j} x_e(t_e-t_i),
 \qquad
 t_e=\frac{r_e t_i+k_e t_j}{r_e+k_e+q_{C_e}},
 \qquad
 r_e=b_e+y_e\frac{q_{C_e}}{q_{E_e}} .
\end{equation}
Indeed, the binding column for $S_i$ contributes $x_e$ times
the difference of the substrate and complex coordinates. The
complex column has return weight $r_e$ to $S_i$ and catalytic
weight $k_e$ to $S_j$. The ratio in $r_e$ has positive real
part, so no denominator vanishes. Singularity is equivalent
in both directions and some $t_i\ne0$. For real $z$ the second
equation gives $|t_e|<\max_i|t_i|$, contradicting the first at
a maximizing substrate after projection along $t_i$.
Take $\Ima z>0$ by conjugation.

Divide all $q_X,x_e,y_e,b_e,k_e$ by
$\Rea z+\mu\min_X d_X$, retaining the notation. Thus
\[
 q_X=A_X+i\omega,\quad 1\le A_X\le 1+\delta,\quad
 \theta=\arctan(1/\omega),\quad
 \alpha=\arctan((1+\delta)/\omega)-\theta .
\]
The arguments of $q_X$ lie in $(0,\pi/2-\theta]$ with spread
at most $\alpha$. Hence $|\arg r_e|\le\alpha$ and
$\arg(q_{C_e}/r_e)$ lies between $\arg q_{C_e}$ and $\arg q_{E_e}$.

\emph{The support function.}
Let $K$ be the closed convex hull of all
$e^{-(1+i\omega)s}t_i$, $s\ge0$. This compact set contains zero
and has strictly positive support in every direction since one
nonzero spiral traverses all directions. Set
\[
 p_\phi(w)=\Rea(e^{-i\phi}w),\qquad
 h(\phi)=\max_{w\in K}p_\phi(w)
 = e^{\phi/\omega}\max_{i,\,v\ge\phi}
                  e^{-v/\omega}p_v(t_i).
\]
The last formula follows by $v=\phi+\omega s$.
For each nonzero $t_i$, the maximum over $v$ is at $\phi$ or
the first positive local maximum, occurring at
$v=\arg t_i-\theta$ modulo $2\pi$. Later maxima are smaller.
Thus on one period $h$ has finitely many cosine and exponential
arcs. Indeed the candidate functions are piecewise analytic
with analytic extensions across the endpoints, and coincident
pieces can be merged. Where the next local maximum changes, the
old exponential meets the endpoint cosine tangentially and the
next exponential is strictly smaller there. All derivative jumps
of $h$ are therefore upward, as for a maximum of smooth functions.
The running maximum after the factor $e^{\phi/\omega}$ is
nonincreasing, so $g=h'/h\le\tan\theta$ wherever defined.

Suppose $\phi$ lies inside a smooth arc with $g<\tan\theta$.
Then $h=p_\phi(t_i)$ for some substrate and
$h'=\Ima(e^{-i\phi}t_i)$. In particular
\[
 p_\phi(q_{S_i}t_i)=A_{S_i}h-\omega h'>0 .
\]
We claim that $\phi$ is within angular distance $\alpha$ of a
direction in which two distinct points among the $t_j$ maximize
$p_\phi$ over substrates. Otherwise $t_i$ maximizes the substrate
projection throughout $[\phi-\alpha,\phi+\alpha]$. For any
outgoing edge abbreviate $q=q_{C_e},\,r=r_e,\,k=k_e$. We have
\[
 |r+k+q|^2(t_i-t_e)=
 |k+q|^2\left(t_i-\frac{k}{k+q}t_j\right)
 +k\bar r(t_i-t_j)+\bar r q t_i .
\]
The first term projects nonnegatively since
\[
 \frac{k}{k+q}t_j
 =\int_0^\infty k e^{-ks}e^{-(A_{C_e}-1)s}
                     e^{-(1+i\omega)s}t_j\,ds\in K ,
\]
using convexity and $0\in K$. The second projects nonnegatively
by the interval of maximizing directions. For the last term take
$\beta=\arg(q/r)\in(0,\pi/2-\theta]$. Then
$p_\phi(e^{i\beta}t_i)=h\cos\beta-h'\sin\beta>0$.
This contradicts the projected substrate equation.

The substrate polygon has at most $n$ such exceptional directions,
one per side, with two for a segment and none for a singleton.
Thus the total angular length $l$ of the arcs with $g<\tan\theta$
is at most $2n\alpha$. If $l<\pi/2+\theta$, start a period
inside an exponential arc. On the cosine arcs $\arctan g$ has
derivative $-1$, on exponential arcs it equals $\theta$, and all
jumps are upward. After cumulative cosine length $u$ it is at
least $\theta-u>-\pi/2$. Integrating gives
\[
 0=\int_0^{2\pi}g(\phi)\,d\phi
 \ \ge\ (2\pi-l)\tan\theta+\int_0^l\tan(\theta-u)\,du
 =\Psi_\theta(l).
\]
Hence $l\ge L(\theta)$, also immediate for $l\ge\pi/2+\theta$.
This forces $\delta>0$. Strict concavity of the arctangent on
the positive axis now yields
\[
 L(\theta)\le 2n\alpha<n\delta\sin(2\theta).
\]

\emph{The minimum.}
In fact the minimizing angle is unique and the minimum is
nondegenerate. Write $T=2\pi-L$, $u=T(\cot L+\tan\theta)>0$,
where positivity follows from $\cos(\theta-L)>0$. Implicit
differentiation and then substitution of $\cot L=u/T-\tan\theta$
give
\[
 L'=1+u,\qquad
 L''=-uT\left[1+\left(\tan\theta-\frac{1+u}{T}\right)^2\right].
\]
In particular $L$ is strictly concave with $L(0+)=0$, the latter
following by passage to the limit in
$\cos(\theta-L)=\cos\theta\,e^{-T\tan\theta}$.
The quotient $L/\sin(2\theta)$ diverges at both endpoints. At zero,
\[
 2\pi\tan\theta
 =\int_0^L \bigl(\tan\theta-\tan(\theta-v)\bigr)\,dv=O(L^2)
\]
by boundedness of $\sec^2$ near zero. At $\pi/2$ use $L>2\theta$.

Here are elementary bounds to locate the minimum. At $\theta=3/8$
one has $L>1.77$. Indeed
$\cos(1.395)>0.174$, $\cos(3/8)<0.931$,
$0.393<\tan(3/8)<0.394$, and $e^{1.77}>5.5$ by the Taylor
bounds through degree seven, so $\Psi_{3/8}(1.77)>0$.
For $0<\theta\le3/8$ concavity gives
$L/\sin(2\theta)>1.77/(2\cdot3/8)>3\pi/4$.
At $\pi/4$ the ratio is strictly below $3\pi/4$, and beyond
$\pi/4$ it increases. On $[3/8,\pi/4]$,
\[
 3.9<T<4.52,\qquad
 0<u\le u(3/8)<4.52(0.394-0.198)<0.9 ,
\]
using $\cot(1.77)<-0.198$ from $\tan x>x$ at
$x=1.77-\pi/2$. Consequently
$|\tan\theta-(1+u)/T|<0.8$, and
$L''+4L>4(1.77)-0.9(4.52)(1+0.8^2)>0$.
The derivative of the numerator $L'\sin(2\theta)-2L\cos(2\theta)$
of the quotient rule is $(L''+4L)\sin(2\theta)>0$.
This proves the assertion about the minimum. On the same interval
$L>1.77+\theta-3/8>2\sin(2\theta)$, since the maximum of
$2\sin(2\theta)-\theta$ is
$(\sqrt{15}-\arccos(1/4))/2<1.35$
by $\cos(1.2)>1/4$. Thus $C_*>2$.

\emph{The matching construction.}
Fix $\theta\in(0,\pi/2)$ and $c>L(\theta)/\sin(2\theta)$.
Take $\mu=1$, all substrate diffusivities one, $\delta=c/n$,
and initially $z=i\cot\theta$. Choose $\vartheta>\theta$ close
enough to $\theta$ that $B=L(\vartheta)<c\sin(2\theta)$.
Consider the chord from $1$ to $p(B)$ followed by the arc
\[
 p(t)=e^{(t-2\pi)\tan\vartheta} e^{it},
 \qquad B\le t\le 2\pi .
\]
The tangent direction is $t+\pi/2-\vartheta$. The chord points in
the initial tangent direction. Indeed its projection on the normal
$B-\vartheta$ vanishes by $\Psi_\vartheta(B)=0$, and its imaginary
part is positive. At $1$ the curve turns through angle $B$.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{figures/support_polygon.png}
\caption{How the polygon constrains the phase. At $\vartheta=0.36$
we join $1$ to the tangency point $p(B)$ and sample the spiral in
sixteen equal angular steps. Each grey curve is the projection of
one vertex onto the normal at angle $\phi$. The upper envelope is the support function. Its corners mark
changes of maximizing vertex. This numerical illustration uses the formula for
$p$ above. The proof allows arbitrarily fine meshes.}
\label{fig:phase-polygon}
\end{figure}

Replace the spiral arc by sufficiently fine equal-step chords
(Figure~\ref{fig:phase-polygon}).
Their directions tend uniformly to the tangent at either endpoint,
and each chord direction lies strictly between those tangents by
integration of $p'$. The polygon therefore has strictly positive
turns less than $\pi$ summing to $2\pi$ and is convex. To see the
last fact, after traversing any given side the signed distance from
its oriented line first increases and then decreases to zero as
the remaining sides are traversed. At each vertex $p(t)\ne1$,
the vector $(1+i\cot\theta)p(t)$ lies strictly inside the cone of
the two differences to its neighbors. Its direction exceeds the
limiting forward tangent direction by $\vartheta-\theta\in(0,\pi)$,
and the incoming and outgoing side directions both approximate
that tangent, including the initial chord at $p(B)$.

Fix the mesh fine enough that the turn $\beta$ at $1$ satisfies
$\beta<c\sin(2\theta)$, and let $m$ be the number of other
vertices. For $n>m$ replace the corner at $1$ by $n-m$ vertices,
each turning through $\gamma=\beta/(n-m)$. Explicitly take a
small circle inside the polygon tangent to the two incident sides
and insert supporting tangents at equally spaced normal angles
between the original two normals. Successive intersections give
the new vertices. A small enough radius keeps both original sides
of positive length and preserves the incident directions at the
$m$ retained vertices. Denote the resulting $n$ vertices by $t_i$.
Since $2n\alpha\to c\sin(2\theta)$, for all large $n$ we have
$\gamma<2\alpha$ and $\gamma+2\alpha<\pi$.

Include directed edges from each vertex to both neighbors.
At retained vertices set $d_{C_e}=d_{E_e}=1$, $b_e=y_e=1$,
$k_e=H$. Then $t_e-t_i\to t_j-t_i$ as $H\to\infty$ in
\eqref{eq:spiral-transpose}. At each new vertex use two parallel
edges to each neighbor with diffusivity pairs
$(d_{C_e},d_{E_e})=(1,1+\delta)$ and $(1+\delta,1)$, and set
$b_e=1$, $k_e=H$, $y_e=H^2$. Now
\[
 H(t_e-t_i)\longrightarrow \frac{q_{E_e}}{q_{C_e}}(t_j-t_i).
\]
The two rotations have angles $\pm\alpha$. The four limiting
directions have cyclic gaps $2\alpha$, $\pi-\gamma-2\alpha$,
$2\alpha$, $\pi+\gamma-2\alpha$, all strictly below $\pi$.
Thus their positive cone is the whole plane, since no closed
half-plane through zero contains them.

For each sufficiently large fixed $n$, strict containment of
$q_{S_i}t_i$ in the interior of the outgoing cone persists first
for sufficiently large finite $H$, then for sufficiently small
positive $\Rea z$ with the imaginary part unchanged. We can
therefore solve the first equations in \eqref{eq:spiral-transpose}
with every $x_e>0$. Indeed assign each outgoing vector a sufficiently
small positive coefficient and express the remainder in the cone.

Finally choose a positive stationary vector $S^*$ of the irreducible
substrate chain with edge rates $x_e k_e/(b_e+k_e)$ and set
\[
 a_e=y_e/S_i^*,\qquad E_e^*=x_e/a_e,\qquad
 C_e^*=\frac{x_e S_i^*}{b_e+k_e}.
\]
These choices give the prescribed $x_e,y_e$ and balance every
complex. Substrate balance follows from stationarity since the net
edge flux is $k_e C_e^*$. The equilibrium determines positive masses.
Reversing the elimination now gives an eigenvalue with positive real
part at contrast $c/n$. Taking the infimum over $c$ and $\theta$
completes the proof.
\end{proof}

The lower bound applies in particular to first Hopf crossings.
The polygon construction proves sharpness for linear instability.
It does not impose isolation of the critical mode or a sign on
the cubic coefficient.

\begin{remark}[Simple bidirected cycles suffice]
The same linear limit holds if every substrate has just one
outgoing edge to each neighbor on a cycle. Before choosing $H$,
decrease $\delta$ slightly if necessary, keeping $2\alpha>\gamma$
and avoiding the finitely many coincidences of target directions
with limiting rays. This is possible since $\alpha$ varies strictly
with $\delta$, each $t_i\ne0$ and all $q_{S_i}$ stay fixed.
At a new vertex measure angles from the forward side. The two
forward rays $f_\pm$ have angles $\pm\alpha$ and the backward rays
$b_\pm$ have angles $\pi-\gamma\pm\alpha$. The target lies strictly
in a gap between consecutive rays. If the rays come from different
neighbors keep just these two. The open gap from $f_-$ to $f_+$
is contained in the open arc from $f_-$ to $b_-$, and the open gap
from $b_-$ to $b_+$ is contained in the open arc from $f_+$ to
$b_+$. Both larger arcs have length $\pi-\gamma<\pi$.
In these cases keep the two edges bounding the larger arc.
Every target thus remains strictly inside the corresponding cone.
The rest of the realization works unchanged at contrast at most
$c/n$.
\end{remark}

\section{An exact contrast formula and its first lattice correction}
\label{sec:exact-contrast-infimum}

Keep the private enzymes, excess contrast $\delta=R-1$ and linear
infimum $\Delta_n$ of Section~\ref{sec:spiral-contrast}. Write
$\Delta_n^{\rm H}$ for the infimum of $\delta$ at a simple transverse
first-mode Hopf crossing on the Neumann interval $(0,\pi)$, with
only diffusion varying, all other modes and the remaining spectrum
strictly stable at fixed masses, and negative real cubic coefficient.

Use the angular functions of Section~\ref{sec:spiral-contrast}. For $0<\theta<\pi/2$ write
$y=\tan\theta$, $s=\sin(2\theta)$ and set
\[
 \Phi(l)=yl-\log\frac{\cos(\theta-l)}{\cos\theta},
 \qquad
 d_\theta(b)=-\log\frac{\cos(\theta+b)}{\cos\theta}-yb
\]
for $0\le l<\pi/2+\theta$, $0\le b<\pi/2-\theta$. Both functions
are strictly convex and have value and derivative zero at zero.
Let $L=L(\theta)$ satisfy $\Phi(L)=2\pi y$, and put $C=L/s$.
By the proof of Theorem~\ref{thm:spiral-contrast}, $C$ diverges at
both endpoints and has a unique nondegenerate minimum $C_*$ at $\theta_*$.

\begin{theorem}[Exact finite-size contrast infimum]\label{thm:exact-contrast-infimum}
For all sufficiently large $n$,
\[
 \Delta_n=\Delta_n^{\rm H}
 =\min_{\theta,m}\left(\frac{\tan(\theta+l/(2n-m))}{\tan\theta}-1\right).
\]
Here $m$ is an integer with $1\le m<2n$, and $l$ solves
\begin{equation}\label{eq:finite-phase-budget}
 \Phi(l)=2\pi y+m d_\theta(\beta),\qquad \beta=(2\pi-l)/m .
\end{equation}
Restrict to the above domains of $\theta,l,\beta$ and require
$l/(2n-m)<\pi/2-\theta$. A solution, if present, is unique by
monotonicity. The infima remain unchanged on simple bidirectional
cycles with $5n$ species and two diffusivities. Neither infimum is
attained by a finite positive realization.
\end{theorem}

The minimum is over angular data. Every finite network with a
nondecaying mode needs strictly more contrast. We first locate the
minimizing allocation of $m$ angular increments to the delay and
$2n-m$ to phase advance. We then count changes of supporting
vertex to prove strictness. Finally a scalar equation with $m-1$
delay stages gives crossings approaching the bound on finite networks.

\begin{lemma}[Size of the minimizing delay]\label{lem:delay-size}
For sufficiently large $n$ the displayed minimum exists. For any
fixed sufficiently large $B_0$, every candidate with
$n\delta\le C_*+B_0/\sqrt n$ has $\theta\to\theta_*$ and
$m/\sqrt n$ bounded above and away from zero, uniformly as $n$ grows.
\end{lemma}
\begin{proof}
For a fixed angle near $\theta_*$ and $m$ tending to infinity,
the right side of \eqref{eq:finite-phase-budget} is analytic in $1/m$
near zero. The implicit function theorem gives $l=L+O(1/m)$.
Thus $m$ nearest $\sqrt n$ and $\theta=\theta_*$ give an upper
bound $C_*+O(n^{-1/2})$ on $n$ times the proposed minimum.
We can restrict both candidate minimizers and possible violations
of the lower bound to $n\delta\le C_*+B_0/\sqrt n$ for a fixed
sufficiently large $B_0$.

For a candidate in this range, let
$\alpha=\arctan((1+\delta)y)-\theta=l/(2n-m)$. Concavity gives
$L\le l\le 2n\alpha<n\delta s$. Thus $\theta\to\theta_*$,
$2n\alpha-L=O(n^{-1/2})$ and $2n\alpha<\pi/2+\theta$ uniformly
for large $n$. As $m\alpha\le 2n\alpha-L$, we have $m=O(\sqrt n)$.
Conversely $d_\theta(b)\ge b^2/2$ and
$\Phi(l)-\Phi(L)=O(n^{-1/2})$ give $m\ge c\sqrt n$ for some $c>0$.
This confines all low candidates to compact sets of $\theta,m/\sqrt n$
away from their excluded boundaries. The root near $L$ is the only one.
In particular the minimum exists.
\end{proof}

\begin{lemma}[Counting changes of supporting vertex]\label{lem:strict-phase}
For sufficiently large $n$, any nondecaying nonconstant linear mode
requires excess contrast strictly above the minimum in
Theorem~\ref{thm:exact-contrast-infimum}.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:delay-size} and its trial value it suffices to
consider $n\delta\le C_*+B_0/\sqrt n$.
\emph{The adjoint equations.}
Suppose $z$ is an eigenvalue on a spatial mode $\nu>0$ with
$\Re z\ge0$. Put $q_X=z+\nu d_X$, $x_e=a_e E_e^*$ and
$y_e=a_e S_i^*$. Eliminating the enzyme deviation via
$q_{E_e}u_{E_e}=-q_{C_e}u_{C_e}$ and transposing gives
\[
 q_{S_i}t_i=\sum_{e:i\to j} x_e(t_e-t_i),\qquad
 t_e=\frac{r_e t_i+k_e t_j}{r_e+k_e+q_{C_e}},\qquad
 r_e=b_e+y_e q_{C_e}/q_{E_e}.
\]
All denominators have positive real part, and some $t_i\ne0$.
Real $z$ is impossible by projection along a largest $t_i$.
Conjugate if necessary and divide $q_X,x_e,y_e,b_e,k_e$ by
$\Re z+\nu\min d_X$. Then $q_X=A_X+i\omega$ with
$1\le A_X\le1+\delta$, $\omega>0$. Use $y=1/\omega$,
$\theta=\arctan y$, $\alpha=\arctan((1+\delta)y)-\theta$.
The spread of the arguments of $q_X$ is at most $\alpha$,
$|\arg r_e|\le\alpha$ with strict inequality for $\alpha>0$,
and $0<\arg(q_{C_e}/r_e)\le\pi/2-\theta$.

Write $p_\phi(v)=\Re(e^{-i\phi}v)$,
$H(\phi)=\max_i p_\phi(t_i)$ and $F=e^{-y\phi}H$.
There are at most $n$ switches of maximizing point per period, by
the sides of the convex hull, counting two for a segment. Let
$B_\alpha$ be their open $\alpha$-neighborhood. On smooth positive
arcs $g=H'/H$ has $(\arctan g)'=-1$, and its jumps are upward.
The following implication is useful whenever the maximizing point
is unique, $H>0$, $g\le y$ and $\phi\notin B_\alpha$:
\begin{equation}\label{eq:exact-forward-jump}
 (\cos b-y\sin b)H(\phi+b)>H(\phi)
 \quad\text{for some }0<b<\pi/2-\theta .
\end{equation}
Indeed, with $i$ maximizing, the projection of $q_{S_i}t_i$ is
nonnegative. On an outgoing edge abbreviate $q=q_{C_e},r=r_e,k=k_e$.
In the identity
\[
 |r+k+q|^2(t_i-t_e)=
 |k+q|^2\left(t_i-\frac{k}{k+q}t_j\right)
 +k\bar r(t_i-t_j)+\bar r q t_i
\]
the last two terms project nonnegatively. The middle term projects
strictly positively for $t_j\ne t_i$ by the switch distance.
Write $k/(k+q)=a e^{-ib}$, with
$0<a=\cos b-A_{C_e}y\sin b\le\cos b-y\sin b$.
If $t_j=t_i$, then $a(\cos b+g\sin b)<1$.
Thus some first term must project strictly negatively, proving
\eqref{eq:exact-forward-jump}.

The function $e^{y\phi}\max_{v\ge\phi}F(v)$ is exactly the spiral
support $h$ in the proof of Theorem~\ref{thm:spiral-contrast}.
There we proved that its cosine arcs have total length at most
$2n\alpha$ and that $L\le 2n\alpha<n\delta s$. Since
$n\delta\le C_*+B_0/\sqrt n$, we have $\theta\to\theta_*$
and $2n\alpha<\pi/2+\theta$ for large $n$. In particular $h$ has
an exponential arc.

\emph{An exact count of turns and advances.}
Start at $\phi_0$ with $F(\phi_0)>0$ maximizing $F$ over its
future and $g(\phi_0)=y$. Such a point is obtained by taking a
future maximum from strictly inside an exponential piece away from
cosine contacts. A positive maximum is smooth since derivative jumps
are upward. The endpoint $\phi_0+2\pi$ has the same properties.

Traverse the period as follows, using right derivatives at switches.
Follow smooth arcs where $g>y$, splitting at each switch. Such an
arc of length $b$ gains at least $d_\theta(b)$ in $\log F$, by
integrating $g-y$ backwards from its end where the left ratio is
at least $y$. In particular $b<\pi/2-\theta$. Where $g\le y$ in
$B_\alpha$, follow a loss run until this condition ends. It starts
at $g=y$ and after distance $v$ its ratio is at least
$\tan(\theta-v)$. Its length $l_i$ is at most $2n\alpha$, so $H$
stays positive and its loss is at most $\Phi(l_i)$.

Where $g\le y$ outside $B_\alpha$, take a jump maximizing the left
side of \eqref{eq:exact-forward-jump}. It ends at a smooth positive
point with $g=\tan(\theta+b)>y$ by differentiation. The gain is
strictly greater than $d_\theta(b)$. If it overshoots the period,
truncate it at $\phi_0+2\pi$. The gain can only increase by the
future maximum property, so the strict bound holds with the shorter
length. Every jump skips a switch because on an unchanged positive
cosine starting with $g\le y$ the function $F$ decreases. A jump
ending at the period boundary must skip at least two switches.
Indeed if there were only one, the final piece of length $v<b$
would end with $g=y$ and gain exactly $d_\theta(v)$, with positive
$H$ all the way back to that switch. The initial piece decreases
$F$, a contradiction. This also proves finiteness of the traversal,
as there are finitely many switches and boundaries and at most one
crossing of $g=y$ on each positive smooth cosine arc.

Let $r$ be the number of switches strictly inside loss runs,
$h$ the number of remaining switches outside jump interiors,
$J$ the number of jumps and $G$ the number of smooth gain pieces.
Put $\epsilon=1$ if a jump ends at the period boundary and zero
otherwise. Then
\[
 J\le n-r-h-\epsilon,\qquad G\le J+h .
\]
Indeed each gain piece begins at a jump landing or an upward switch.
There is no initial gain piece since $g(\phi_0)=y$.

Absorb into each loss run its immediately preceding smooth gain
piece if that piece has length less than $\alpha$, reading cyclically.
Call the number absorbed $a_0$. The enlarged runs, kept separate
even if adjacent, still lose at most $\Phi$ of their length since
each starts at a ratio at least $y$. To count length, a run with
$r_i$ interior switches before absorption has at most $2r_i\alpha$
covered by them. It can extend by at most $\alpha$ on the right
if it ends by an upward switch, counted in $h$. If it ends in a
jump there is no such extension since the jump starts outside
$B_\alpha$. On the left a preceding gain piece of length at least
$\alpha$ excludes coverage from any earlier switch. For an absorbed
piece the extension, including that piece, is at most $\alpha$ in
total, since its interior contains no switch. The only possible
missing preceding gain piece is at the period boundary when
$\epsilon=1$, which costs at most another $\alpha$. Thus the total
enlarged length $l$ and remaining count $m$ satisfy
\[
 l\le(2r+h+a_0+\epsilon)\alpha,\qquad
 m=G+J-a_0\le 2n-2r-h-2\epsilon-a_0 .
\]
In particular $l\le(2n-m)\alpha<\pi/2+\theta$, justifying the
enlarged loss bounds, and $m\ge1$. There is at least one loss since
$\log F$ decreases by $2\pi y$. Superadditivity of $\Phi$ and
Jensen's inequality for the $m$ gains give
\[
 \Phi(l)\ge 2\pi y+m d_\theta((2\pi-l)/m).
\]
This is strict if there is a jump, more than one enlarged loss,
or an upward switch strictly within a loss. The remaining case
would give $L\le l\le2\alpha$, impossible for large $n$.
Decreasing $l$ to equality is possible by continuity since
$d_\theta$ diverges at its upper endpoint and $\Phi(0)=0$.
The resulting candidate in \eqref{eq:finite-phase-budget} has
strictly smaller contrast. This proves the lower bound and
nonattainment.
\end{proof}

\paragraph{The scalar delay equation.}
Take a minimizing pair $\theta,m$, and write $\delta$ for its
candidate contrast. Use $\omega=\cot\theta$, $q_1=1+i\omega$,
$D=m-1$ and $d=\omega\cot\beta-1>0$. For a mode
$\nu=0,1,4,9,\ldots$ let $q=z+\nu$, $P=1+\nu\delta/q$ with
$P=1$ throughout the mean mode. Define
\[
 G_D(q)=\frac{1-(1+q/d)^{-D}}q,\qquad
 T=H_0 P^{2n-m},\qquad \mathcal D=1+TG_D ,
\]
using the removable value at zero. Put $h=\cos(\theta+\beta)/\cos\theta$.
Equation \eqref{eq:finite-phase-budget} is precisely
$\cos(\theta-l)/\cos\theta=h^m$. At $q=q_1$ we have
$(1+q/d)^{-D}=h^{m-1}e^{i(l+\beta)}$.
Thus $e^{i(\theta-l)}(1-h^{m-1}e^{i(l+\beta)})$ has zero real part
and negative imaginary part, since $l>L>2\theta$.
It follows that $\arg G_D(q_1)=l-\pi$. At $\nu=1$ the power of
$P$ contributes angle $-l$. Choose the positive $H_0$ making
$|TG_D|=1$ there.

Here and below the limiting scalar harmonic equation is
$u+TG_D[\varphi(u)]=0$, with $\varphi(u)=u/(1+u)$ and the
multiplier taken at the output harmonic. We verify its nondegeneracy
and sign before realizing it by finite networks.

\begin{lemma}[Isolation and criticality of the scalar crossing]
\label{lem:delay-crossing}
For a minimizing pair and all sufficiently large $n$, the only
roots of $\mathcal D=0$ with $\Re z\ge0$ on the Neumann modes are
$z=\pm i\omega$ at $\nu=1$. They are simple and move right as
$n\delta$ increases with $d,H_0$ fixed. The real part of the scalar
Hopf cubic is negative.
\end{lemma}
\begin{proof}
As $n\to\infty$ the multipliers converge locally analytically at
each fixed mode near the closed right half-plane to
\[
 G(q)=\frac{1-e^{-\tau q}}q,\qquad
 T_*(q,\nu)=H_*\exp(2C_*\nu/q),
 \qquad \tau=(2\pi-L(\theta_*))\tan\theta_* .
\]
Indeed $D/d\to\tau$ and $n\delta\to C_*$. The positive constant
$H_*$ is the limit given by the modulus equation, and $T_*=H_*$
on the mean. This convergence also holds for the derivatives with
respect to $n\delta$, keeping $d,H_0$ fixed for each $n$.
For $\Re z\ge0$, $|G_D|\le2/|q|$ off zero and
$|P|^{2n-m}\le e^{2n\delta}$, so no unstable root escapes.

For clarity, write $q=x+iv$ with $x\ge\nu>0$ and $v>0$, and put
$\vartheta=\arctan(x/v)$. Then
\[
 L(\vartheta)-\pi\le\arg G(q)<0 .
\]
The strict upper sign follows from the integral of a sine against
a strictly decreasing exponential, pairing successive half periods.
The minimum argument of $1-e^{-\tau q}$ over $\tau>0$ occurs
in the first negative lobe $\pi<v\tau<2\pi$, since later lobes
have smaller radii at fixed phase. Its derivative in $w=v\tau$
has the sign of
$\cos w-(x/v)\sin w-e^{-xw/v}$, with one zero in that lobe by
strict increase of $e^{xw/v}(\cos w-(x/v)\sin w)$.
This zero is $w=2\pi-L(\vartheta)$, giving the displayed bound by
the same rotation of the numerator as above. The additional angle
of $T_*$ is $-C_*(\nu/x)\sin(2\vartheta)$. Equality at total
angle $-\pi$ forces $x=\nu$, $\vartheta=\theta_*$ and
$v\tau=2\pi-L(\theta_*)$, hence $\nu=1$. At real $q\ge0$ the
multipliers are positive. At $\nu=0$, $x=0$, the imaginary part of
$G(iv)$ vanishes for $v>0$ only when $G=0$. For $\nu=0,x>0,v>0$
the sine integral again gives $\Im G<0$. These observations and
conjugation isolate the desired pair.

At $q_*=1+i\omega_*$, $\omega_*=\cot\theta_*$ and $\nu=1$, the
limiting logarithmic derivative is
\[
 f=-2C_*/q_*^2-1/q_*+\tau/(e^{\tau q_*}-1).
\]
Its real part vanishes by stationarity of the argument in $v$,
and all three imaginary parts are positive. Thus the crossing is
simple and $\Re(-2/(q_*f))>0$ gives transversality for increasing
$n\delta$. Write $\mathcal D_*=1+T_*G$ and, for $j=0,4$, set
$B_j=1-1/\mathcal D_*(j,j)$ and
$R_j=1/\mathcal D_*(j+2i\omega_*,j)$ with arguments $(q,\nu)$.
For leading term $A e^{i\omega_*t}\cos x$ plus its conjugate,
the steady and second temporal harmonics on $\cos(\sqrt j\,x)$ are
$B_j|A|^2$ and $(1-R_j)A^2/2$ by $\cos^2x=(1+\cos2x)/2$.
Projecting $-u^2+u^3$ onto the leading harmonic and dividing by
$\partial_q\mathcal D_*=-f$ gives
\[
 c_3=-\frac{3/4+R_0+R_4/2-2B_0-B_4}{f}.
\]
Both $R_j$ have positive imaginary part. For $j=4$ the total angle
is strictly between $-\pi$ and zero. For $j=0$ use
$\Im G(2i\omega_*)=-(1-\cos(2\omega_*\tau))/(2\omega_*)<0$.
Hence $\Re c_3<0$. Compact convergence and local uniqueness at
the simple pair give isolation, transversality and the same cubic
sign for all sufficiently large finite $n$ in the scalar calculation.

\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:exact-contrast-infimum}]
Lemma~\ref{lem:strict-phase} gives the strict lower bound. We now
approximate the crossing of Lemma~\ref{lem:delay-crossing} from
within the class of positive cycles. The parity of the minimizing
integer determines the final link.

\emph{Realization of both parities.}
Write $m=2p+1$ or $2p$, and $N=n-p+1$. For large $n$ we have
$p\ge2$ and $N\ge3$. Use a path $1,\ldots,N$ followed by $p$
links returning to $1$, with both orientations on every link.
All substrates have diffusivity one. On the first path give
$(E_e,C_e)$ diffusivities $(1+\delta,1)$ forward and
$(1,1+\delta)$ backward. Both diffusivities are one on the return.
For odd $m$ set $B=0,R=d$. For even $m$ take $B,R>0$ to be sent
successively to infinity, first $R$ then $B$.

Let $k$ be a large rate parameter. Prescribe $S_1^*=1$,
$S_i^*=\sqrt k$ on $1<i<N$, and on each forward return edge from
$i$ put $r_i=R$ at $N$ and $r_i=d$ otherwise. On these edges set
\[
 S_i^*=\frac{2k(d+1/k)}{r_i d},\quad
 a_e=\frac1{k S_i^*},\quad b_e=1/k,\quad k_e=d,\quad
 E_e^*=r_i/a_e,\quad C_e^*=2k/d .
\]
On every other edge let $k_e=k$, $b_e=1$ and $C_e^*=j_e$, where
$j_e$ is two forward and one backward, except on the link
$(N-1,N)$ where it is $k+1$ forward and $k$ backward. Thus every
link has net current $k$. With $0<\rho<1$ and $M>0$ prescribe gains
\[
 \begin{gathered}
 h_1^+=H_0(1+B)\rho^{-(N-2)},\qquad
 h_i^+=M\rho,\quad h_i^-=M\quad(1<i<N),\\
 h_N^-=BR+1/k,\qquad h_e=1/k
     \quad\text{on backward return edges}.
 \end{gathered}
\]
On these remaining edges take
\[
 \lambda_e=1-\frac{h_e S_i^*}{k j_e},\qquad
 E_e^*=\frac{h_e S_i^*}{k\lambda_e},\qquad
 a_e=\frac{(k+1)\lambda_e}{(1-\lambda_e)S_i^*}.
\]
At fixed remaining parameters $0<\lambda_e<1$ for large $k$ and
$\lambda_e\to1$, including at $N$ because $j_N^-=k$.
All binding balances hold and the net currents give a positive
equilibrium. The masses are fixed at its totals, independently of
$\delta$.

Write $s_i$ for substrate deviations. On a forward return edge
write $v_i$ for the unscaled complex deviation. The enzyme deviation
is $-v_i$ since the sum decouples by equal diffusion and fixed mean
mass. Hidden nonconstant sum modes have eigenvalue $-\nu$.
The equation at each harmonic is
\[
 (q+d+2/k)v_i=r_i s_i-a_e[s_i v_i].
\]
The outgoing storage plus flux is $(q+d)v_i$, and the incoming flux
at the next vertex is $d v_i$. On the other edges denote deviations
of complex and enzyme by $v_e/k,f_e/k$, with
$U_e=z+\nu d_{E_e}$, $V_e=z+\nu d_{C_e}$. Then
\[
 U_e f_e=-V_e v_e,\qquad
 (1-\lambda_e)(1+V_e/(k+1))v_e
 =h_e s_i+\lambda_e f_e+\lambda_e[s_i f_e]/S_i^* .
\]
On the mean use $f_e=-v_e$ by mass conservation. The outgoing
storage plus flux is $(1+V_e/k)v_e$ and the incoming flux is $v_e$.
Each substrate row equates $q s_i$ to incoming fluxes minus outgoing
storage and fluxes. Replace row one by the sum of rows divided
by $q$, with its removable constrained value at $q=0$ on the mean.

For $\Re z\ge0$, linear elimination on a forward return edge gives
$|v_i|\le r_i|s_i|/d$. On every other edge the pivot
$(1-\lambda_e)(1+V_e/(k+1))+\lambda_e V_e/U_e$ has real part at
least $1/(1+\delta)$, so $|v_e|\le (1+\delta)h_e |s_i|$.
Using $(q+d)v_i=r_i s_i-2v_i/k$ at a linear root, the substrate
row of largest modulus gives $|q|\le c_1+c_2|q|/k$ with fixed
$c_1,c_2$ as $k\to\infty$. A nonzero root vector must have a
nonzero substrate component by the eliminated pivots. On compact
sets the forward return tends to $(q+d)v_i=r_i s_i$.
The other outputs become $v_e=h_e(U_e/V_e)s_i$ with the limiting
gains, except that the first forward edge has input
$\varphi(u)$ in place of $u=s_1$. Indeed the limiting equation on
that edge is $0=h_1^+u+(1+u)f_e$. The reverse return edge
from $1$ has zero limiting gain and zero output. These limits
hold coefficient by coefficient through cubic order.

Set $w_i=M s_i$ on the first path interior.
As $M\to\infty$ at sufficiently small fixed $\rho$, the tridiagonal
interior matrix has diagonal $q/M+P^{-1}+\rho P$, lower diagonal
$-\rho P$ and upper diagonal $-P^{-1}$. Its inverse is uniformly
bounded on $\Re z\ge0$ for fixed $n$, since at $\rho=0$ it is
triangular with diagonal real parts at least $1/(1+\delta)$ and
bounded off-diagonal entries. The small perturbation is uniform.
The boundary forcings are $h_1^+P\varphi(u)$ and $BR P^{-1}s_N$.
At a linear root all $w_i$ are therefore bounded by a constant
times the largest substrate modulus on the return including the
endpoints, which is positive. Its row bounds $|q|$ independently
of $M$. At $M=\infty$ the net perturbation flux $F$ is constant
across the first path. From
\[
 F=h_1^+P\varphi(u)-w_2/P
   =\rho P w_i-w_{i+1}/P
   =\rho P w_{N-1}-BRs_N/P
\]
with middle equalities for $2\le i<N-1$, we obtain
\[
 F\sum_{j=0}^{N-2}(\rho P^2)^j
    =H_0(1+B)P^{2N-3}\varphi(u)-BRs_N/P .
\]
The return gives $s_N=F/(q+R)$. The substrate and complex at each
return step transmit flux by factors $(1+q/r_i)^{-1}$ and
$(1+q/d)^{-1}$ respectively. Summing their storage terms, including
the mass constraint at zero, now gives $u+\widetilde G F=0$, where
\[
 \widetilde G=\frac{1-(1+q/R)^{-1}(1+q/d)^{-(2p-1)}}q,\qquad
 F=\frac{H_0(1+B)P^{2N-3}\varphi(u)}
 {\displaystyle\sum_{j=0}^{N-2}(\rho P^2)^j+
                  B P^{-1}/(1+q/R)} .
\]
The extra denominator term has nonnegative real part because the
arguments of $P^{-1}$ and $1+q/R$ are in the same closed quadrant
and have modulus below $\pi/2$. Thus the denominator is bounded
away from zero for small $\rho$, uniformly in $q$, and
$|\widetilde G|\le2/|q|$ off zero. Send $\rho\downarrow0$.
For odd $m$ this already gives the desired $G_D$ and $T$.
For even $m$ let $R\to\infty$ first at fixed $B$. The same bounds
exclude escaping roots. The denominator becomes $1+B/P$ with
real part at least $1+B/(1+\delta)$, so $B\to\infty$ also
excludes escaping roots. This removes one return stage and
increases the exponent of $P$ by one. In either parity the final
exponent is $2n-m$ and the stage count is $m-1$.

\emph{Return to finite parameters.}
For each fixed sufficiently large $n$ restore the limits in reverse
order. The scalar frequency and contrast equations have nonsingular
real Jacobian by simplicity and transversality. All displayed local
eliminations converge analytically near the crossing and the four
quadratic output harmonics, using $1/B,1/R$ when needed,
$\rho,1/M,1/\sqrt k$ as separate small parameters in order. At
the $\rho$ step use the cancelled scalar formula. On restoring
$1/M$ the interior is invertible, and the remaining linear equations
at fixed $u$ are invertible at the limit by the return recursion
and nonzero denominator. On restoring $1/\sqrt k$ the enzyme
pivots and scaled equations have the stated nonsingular limits.
Hence at every step the implicit function theorem preserves a simple
transverse crossing arbitrarily close to its previous value. The
root bounds and local uniqueness exclude any other closed right
half-plane eigenvalue by compactness, since a bounded $q$ permits
only finitely many modes.

The same eliminations give continuous quadratic solves on the
mass leaf and continuous projected third-order forcing. In the
scalar steps even a diverging $h_1^+$ has already cancelled, since
only $\varphi(u)$ is nonlinear. For the finite steps, if $A(z)$
is the harmonic matrix, let $r$ solve all but the retained row
with $u=1$ and let $\ell$ be the row elimination. At a root
$Ar=0$, $\ell A=0$, so the derivative of the scalar pivot
$\ell Ar$ is $\ell A' r$. This is the amplitude derivative
factor, including after any analytic row scaling. Consequently
the finite Hopf cubic in the same normalization retains negative
real part. Positive diagonal diffusion, polynomial reactions
and the spectral gap on the fixed-mass space give locally stable
small standing waves by the Neumann Hopf argument of Proposition~\ref{prop:pdehopf}.
The branch is positive by uniform smallness. Thus the asserted
infimum for stable onset is approached on cycles. Transversality
also supplies growing modes at arbitrarily close contrasts. This
completes the proof.
\end{proof}

\begin{corollary}[Selection on the circle]
The cycles approaching the infimum in Theorem~\ref{thm:exact-contrast-infimum}
can be chosen so that
the same standing waves are orbitally asymptotically stable on the
circle of length $2\pi$, modulo time and space translations, at fixed
masses. The two small travelling branches are unstable.
\end{corollary}

\begin{proof}
The periodic spectrum duplicates the first spatial mode, with no
further changes in the set of eigenvalues. In the limiting harmonic
calculation write $\omega=\omega_*$, $H=H_*$, $T=T_*$ and use $A_+e^{ix}+A_-e^{-ix}$ at frequency $\omega$.
For the self-interaction the steady correction is $2B_0|A_+|^2$
and the double-frequency correction is $(1-R_4)A_+^2e^{2ix}$.
For the mixed interaction the steady spatial harmonics have
coefficients $2B_0|A_-|^2$ and $2B_4 A_+\overline{A_-}$ at
wavenumbers zero and two, and the double-frequency mean has
coefficient $2(1-R_0)A_+A_-$. Thus the coefficients of
$A_+|A_+|^2$ and $A_+|A_-|^2$, respectively, are
\[
 c_s=-\frac{1-4B_0+2R_4}{f},\qquad
 c_c=-\frac{2-4B_0-4B_4+4R_0}{f}.
\]
It suffices to show $\Ima R_4>2\Ima R_0$, since then
$\Rea c_s<\Rea c_c<0$.

Here are elementary bounds with all terminating decimals interpreted
as rationals. Write $l=L(\theta)$, $d=2\pi-l$,
$g(l)=\cos l+\tan\theta\sin l-e^{-d\tan\theta}$ and
$J=L'\sin(2\theta)-2L\cos(2\theta)$, where
$L'=1+d(\cot l+\tan\theta)$. Direct substitution gives
\[
\begin{array}{c|cc|cc|c}
\theta & l_- & l_+ & 10^5g(l_-) &10^5g(l_+) & 10^3J\\\hline
0.648 & 2.1830 & 2.1831 & (2,3)&(-11,-10)&(-7,-5)\\
0.650 & 2.1854 & 2.1855 & (8,9)&(-5,-4)&(8,10)
\end{array}
\]
The last column uses the brackets in the first two columns after
$\theta$. These bounds and the elementary estimates below can be
checked with $3.1415926<\pi<3.1415927$ and the Maclaurin polynomials
through degree $24$ for $\sin,\cos,\exp$ on $[-4,4]$, bounding each
remainder by $55\cdot4^{25}/25!<5\cdot10^{-9}$.
By the minimizer argument of Theorem~\ref{thm:spiral-contrast},
$0.648<\theta_*<0.650$. Hence with $l=L(\theta_*)$,
\[
 2.183<l<2.186,\quad 1.315<\omega<1.321,\quad
 2.26<C_*<2.28,\quad \tau>3,
\]
\[
 0.30<H=\frac{\omega e^{-l/\omega}}{\sin l}<0.315 .
\]
Since $\sin(2\omega\tau)=-\sin(2l)>0$, we have
$\Rea G(2i\omega)>0$, so $2\Ima R_0\le 2H/\omega<0.48$.
For $q=4+2i\omega$ write $T(q,4)G(q)=r e^{-i\beta}$.
As $|e^{-q\tau}|<e^{-12}<10^{-5}$,
\[
 \left|\frac{2r\sqrt{4+\omega^2}}{H\exp(8C_* /(4+\omega^2))}-1\right|
 <10^{-5},\qquad
 \left|\beta-\frac{4C_*\omega}{4+\omega^2}
             -\arctan(\omega/2)\right|<10^{-4}.
\]
Using $0.57<\arctan(\omega/2)<0.60$ yields
$1.4<r<1.7$, $2.62<\beta<2.72$, whence
\[
 \Ima R_4=\frac{r\sin\beta}{(r-1)^2+2r(1+\cos\beta)}
 >\frac{1.4\cdot0.4}{0.7^2+3.4\cdot0.14}>0.57 .
\]
The strict signs persist for the finite choices by the same four
harmonic inversions as before. In the $O(2)$ Hopf reduction of
Section~\ref{sec:pdehopf} set $s=\Rea c_s$, $b=\Rea c_c$ and let $\sigma>0$ denote
the real part of the critical eigenvalue after crossing. Both
branches are supercritical with radial exponent $-2\sigma+o(\sigma)$.
For standing waves the amplitude difference has exponent
$-2\sigma(s-b)/(s+b)+o(\sigma)<0$, while the opposite travelling
direction grows at $\sigma(1-b/s)+o(\sigma)>0$. The two neutral
standing phases correspond to the two translations, and the
complement is strictly stable.
\end{proof}

\section{The cost of a finite number of substrates}
\label{sec:finite-size-contrast}

We next determine the correction to the leading contrast threshold. The substrate states
that supply the closing delay cannot all be used to turn the corner
of the supporting polygon. Each such state can nevertheless supply
two stages of delay, by using its outgoing complex as well.

\begin{theorem}[Size law, Theorem A]\label{thm:contrast-correction}
Use the notation of Theorems~\ref{thm:spiral-contrast}
and~\ref{thm:exact-contrast-infimum}. For $0<\theta<\pi/2$ write
\[
 \begin{gathered}
 s=\sin(2\theta),\qquad C(\theta)=L(\theta)/s,\qquad
 T=2\pi-L(\theta),\\
 u=T(\cot L(\theta)+\tan\theta),\qquad
 K(\theta)=\sqrt{C(\theta)Tu/s}.
 \end{gathered}
\]
Let $\theta_*$ minimize $C$ and set $K_*=K(\theta_*)$.
For either $\Delta=\Delta_n$ or $\Delta=\Delta_n^{\rm H}$,
\[
 n\Delta=C_*+\frac{K_*}{\sqrt n}+O(n^{-1}).
\]
The same holds if the only permitted graphs are simple bidirectional
cycles with $5n$ species. In particular the minimum size for stable
Hopf onset satisfies
\[
 N(\eta)=\frac{C_*}{\eta}+\frac{K_*}{\sqrt{C_*\eta}}+O(1).
\]
\end{theorem}

\begin{proof}
Write $t=n^{-1/2}$ and $x=mt$. The bounds of
Lemma~\ref{lem:delay-size} bound $x$ above
and away from zero and localize $\theta$ near $\theta_*$. Put
$D=\tan\theta-\tan(\theta-L)>0$. Taylor expansion of
\eqref{eq:finite-phase-budget} gives, uniformly there,
\[
 l=L+\frac{a}{m}+O(m^{-2}),\qquad
 a=\frac{T^2\sec^2\theta}{2D}=\frac{Tu}{2}.
\]
Thus the expression to be minimized, multiplied by $n$, is
\[
 C(\theta)+\frac{t}{s}\left(\frac{Lx}{2}+\frac{a}{x}\right)+O(t^2).
\]
The term in parentheses is minimized at $x=\sqrt{2a/L}$, giving
coefficient $K(\theta)$ after division by $s$. The nondegenerate
minimum of $C$ and a local bound on $K'$ give the lower estimate
$C_*+tK_*-O(t^2)$ by completing a square in $\theta-\theta_*$.
For the upper estimate take $\theta=\theta_*$ and the nearest
integer to $\sqrt{2a/L}/t$ for $m$. Rounding changes $x$ by $O(t)$.
Theorem~\ref{thm:exact-contrast-infimum} gives the same estimates
on the restricted cycles. Finally $n\eta=C_*+K_*/\sqrt n$ has
solution $C_*/\eta+K_*/\sqrt{C_*\eta}+O(1)$. Bounded shifts of
$n$ absorb the $O(1/n)$ error and the strict contrast inequality,
since $n\eta-K_*/\sqrt n$ increases with derivative at least $\eta$.
\end{proof}

\section{The cost of comparable catalytic rates}
\label{sec:comparable-catalysis}

We keep the two onset criteria of Section~\ref{sec:exact-contrast-infimum}
and the angular functions $L,s,T,u,C,K$ of
Theorem~\ref{thm:contrast-correction}. Write $k_e$ for the catalytic
rate of edge $e$. Bounding the ratio of fastest to slowest catalytic rates
increases the second term by a factor of $\sqrt2$
(Figure~\ref{fig:contrast-size}).

\begin{theorem}[Bounded catalytic ratios]\label{thm:comparable-catalysis}
Fix $R_{\rm cat}\ge1$. Under $\max_e k_e/\min_e k_e\le R_{\rm cat}$, let
$\Delta_n^{\rm cat}$ be the infimum of $\delta$ for either linear growth or
stable onset. In both cases
\[
 n\Delta_n^{\rm cat}=C_*+\frac{\sqrt2 K_*}{\sqrt n}+O_{R_{\rm cat}}(n^{-1}).
\]
The same expansion holds even on simple bidirectional cycles with
two diffusivities and $a_e=b_e=k_e=1$ on every edge in fixed
dimensionless units. The least substrate count for $\delta<\eta$ is
therefore
\[
 N_{\rm cat}(\eta)=C_*/\eta+\frac{\sqrt2 K_*}{\sqrt{C_*\eta}}+O_{R_{\rm cat}}(1).
\]
If one also imposes a fixed cap
$\lambda_e=a_e S_i^*/(b_e+k_e+a_e S_i^*)\le\lambda_0\le1$,
$\lambda_0>0$, every nonconstant closed right half-plane mode requires
\[
 \lambda_0 n\delta
 \ \ge\ C_*+\frac{\sqrt2 K_*}{\sqrt n}-O_{R_{\rm cat},\lambda_0}(n^{-1}).
\]
\end{theorem}

The equal-rate construction uses unrestricted equilibrium
concentrations and enzyme totals. The extra saturation cap
$\lambda_0<1$ raises even the leading lower bound to $C_*/\lambda_0$.
We do not know whether this last bound is sharp.

\begin{proof}
\emph{The catalytic clock.}
Let $z$ be an eigenvalue with $\Rea z\ge0$. Use the transposed
equations \eqref{eq:spiral-transpose} with $\Ima z>0$, writing
$W_e=k_e+r_e+q_{C_e}$ for the denominator. As there, divide
$q,x,y,b,k$ by $\Rea z+\mu\min_X d_X$ and form $W_e$ in these
units. Thus
$q_X=A_X+i\omega$ with $1\le A_X\le1+\delta$, $\omega>0$.
Set $\theta=\arctan(1/\omega)$ and
$\alpha=\arctan((1+\delta)/\omega)-\theta$.
The support estimate of Theorem~\ref{thm:spiral-contrast}
gives $L\le2n\alpha<n\delta s$. Below we need only consider
$\lambda_0 n\delta\le C_*+B/\sqrt n$ with fixed $B>\sqrt2 K_*$.
Consequently $\theta$ stays in a compact subinterval of $(0,\pi/2)$.
Constants in the lower bound may depend on $\lambda_0$ throughout.

At a substrate with maximal modulus divide its equation by $t_i$
and take real parts. For at least one outgoing edge, abbreviating
$q=q_{C_e}$, $k=k_e$, $r=r_e$, $W=W_e$, $v=\Rea r$, one has
\[
 k(|W|-\Rea W)>\Rea(q\bar W)\ge k+v+|q|^2.
\]
Indeed $\Rea(q\bar r)\ge v$ since
$A_E|q_C|^2\ge A_E A_C+\omega^2$. But
$|\Ima r|\le v\delta\omega/(1+\omega^2)\le v\delta/2$, so
\[
 k(|W|-\Rea W)
 =\frac{k(\omega+\Ima r)^2}{|W|+\Rea W}
 \le \omega^2+\frac{k v^2\delta^2}{4(k+v)}.
\]
Thus $k>4/\delta^2$. All normalized catalytic rates exceed
$4/(R_{\rm cat}\delta^2)$. In the original clock this implies, in particular,
$\mu\min_X d_X<\delta^2\max_e k_e/4$.

\emph{Counting turns without skipping arcs.}
For every edge,
\[
 \frac{W_e}{b_e+k_e+y_e}
 =1+\lambda_e\frac{A_{C_e}-A_{E_e}}{q_{E_e}}
   +\frac{q_{C_e}}{b_e+k_e+y_e}.
\]
Uniformly, $|\arg W_e|<\beta$ with
$\beta=\lambda_0\delta s/2+c_{R_{\rm cat}}\delta^2$, choosing $c_{R_{\rm cat}}$ sufficiently
large on the compact angle interval. Indeed the imaginary part of
the middle term is bounded by $\lambda_0\delta\omega/(1+\omega^2)$
and the last term is $O_{R_{\rm cat}}(\delta^2)$. Moreover
$0<\arg(q_{C_e}/W_e)<\pi/2-\theta$, by writing
$W_e/q_{C_e}=1+(k_e+b_e)/q_{C_e}+y_e/q_{E_e}$.

Let $H(\phi)=\max_i\Rea(e^{-i\phi}t_i)$, and put $g=H'/H$
on positive smooth arcs and $y=\tan\theta$. Changes of maximizing
point occur in at most $n$ directions per period, since they are
normals of the substrate polygon. On positive arcs
$(\arctan g)'=-1$, and all jumps of $g$ are upward. Wherever
$H>0$ and $g\le y$ on a smooth arc, the direction must be within
$\beta$ of a change. Otherwise the maximizing substrate $i$
also maximizes throughout $[\phi-\beta,\phi+\beta]$. In
\[
 t_i-t_e=\frac{k_e}{W_e}(t_i-t_j)+\frac{q_{C_e}}{W_e}t_i
\]
the first term projects nonnegatively on direction $\phi$, the
second strictly positively by the angle estimate. Yet $q_{S_i}t_i$
projects to $(A_{S_i}-\omega g)H\ge0$, contradicting the substrate
equation.

For clarity, first use the positive support of the spiral hull
\[
 \widetilde H(\phi)= e^{y\phi}\max_{v\ge\phi}e^{-yv}H(v).
\]
As in the spiral estimate, the candidates are endpoint cosines
and the next positive maxima of each damped cosine. Hence finitely
many smooth arcs suffice, all derivative jumps are upward, and
$\widetilde g=\widetilde H'/\widetilde H\le y$.
Where $\widetilde g<y$ the endpoint realizes the maximum and the
previous projection applies. These arcs have total length
$l\le 2n\beta$. If $l<\pi/2+\theta$, start on an exponential arc,
so $\arctan\widetilde g=\theta$ initially. After cumulative cosine
length $v$ it is at least $\theta-v$. Integrating gives
$0\ge (2\pi-l)y+\log(\cos(\theta-l)/\cos\theta)$.
Consequently $L\le2n\beta$ in either case. In particular
$\theta\to\theta_*$, $2n\beta-L=O(n^{-1/2})$, and
$2n\beta<\pi/2+\theta$ for large $n$.

There is a positive smooth contact $H>0$, $g=y$ where the future
maximum on an exponential arc is attained. A corner cannot be such
a maximum since all derivative jumps are upward. Traverse one period
of $H$ from this contact. On any run with $g\le y$ starting at $g=y$,
the angle $\arctan g$ drops by at most the length traversed.
All such runs have total length at most $2n\beta$, so $H$ stays
positive. On arcs $g>y$ it increases. This proves positivity on
the period and requires no forward jumps in direction.

Let $l_i$ be the lengths of the runs with $g\le y$, $l=\sum_i l_i$,
$\ell=\max_i l_i$, and $G$ the integral of $g-y$ on the complement.
Write $\Phi(v)=yv-\log(\cos(\theta-v)/\cos\theta)$.
Each run loses at most $\Phi(l_i)$ in $\log H-y\phi$.
Since $\Phi(0)=\Phi'(0)=0$ and $\Phi''\ge1$,
\[
 \Phi(L)+G=2\pi y+G\le\sum_i\Phi(l_i)
 \le\Phi(l)-\tfrac12 l(l-\ell).
\]
Hence $L\le l\le2n\beta$, $l-\ell=O(n^{-1/2})$ and
$\Phi(L)+G\le\Phi(\ell)+O(n^{-1})$.
The longest run requires at least $\ell/(2\beta)-1$ changes of
maximizer inside it, by discarding length $\beta$ at each end.
Off it there are at most $m_0=n-\ell/(2\beta)+4$ smooth gain pieces,
since $g$ decreases along each smooth cosine arc.
On a gain piece of length $a$ the gain is at least
$\sec^2\theta\,a^2/2$, by integrating $-g'=1+g^2$ backward
from its end. Thus
\[
 G\ge\frac{\sec^2\theta\,(2\pi-l)^2}{2m_0}.
\]
It follows that $m_0$ is bounded above and below by positive multiples
of $\sqrt n$. Using $\Phi'(L)=T\sec^2\theta/u$ gives
\[
 \ell\ge L+\frac{Tu}{2m_0}-O(n^{-1}),\qquad
 \lambda_0 n\delta
 \ge C+C\frac{m_0}{n}+\frac{Tu}{2s m_0}-O(n^{-1})
 \ge C+\frac{\sqrt2 K}{\sqrt n}-O(n^{-1}).
\]
Here $2n\beta=\lambda_0 n\delta s+O(n^{-1})$ and $2\beta\ge L/n$.
Completing the square at the nondegenerate minimum of $C$ proves
the asserted lower bound.

\emph{Equal-rate realization.}
Evaluate $T,L,u,s$ at $\theta_*$ and put
$\omega=\cot\theta_*$, $\tau=T/\omega$, $q_*=1+i\omega$.
Use $\delta=c/n$ with bifurcation parameter $c$.
For $p$ of order $\sqrt n$ put $N=n-p+1$. Orient
a cycle from $1$ to $N$ along consecutive integers, then from $N$
back to $1$ through the other $p-1$ vertices. Include both directions
on every link. Substrates and all closing-path species have diffusivity
one. The first path uses $(d_E,d_C)=(1+\delta,1)$ forward and
$(1,1+\delta)$ backward.

Choose $0<\rho<1$ and $M,k>0$. Write $h_i^\pm$ for auxiliary rates
of jumps to the next and previous vertex. For a constant $H_0>0$
chosen below take
\[
 h_1^+=H_0\rho^{-(N-2)},\qquad
 h_i^+=M\rho,\quad h_i^-=M\quad (1<i<N),\qquad h_N^-=\rho.
\]
Closing edges have forward rate $d=p/\tau$ and reverse rate $1/k$.
Let $\pi$ be the positive stationary vector for these rates normalized
by $\pi_1=1$. Take every $a_e=b_e=k_e=k$ and set
\[
 S_i^*=\sqrt{1+(k+2\sqrt k)\pi_i}-1,\qquad
 E_e^*=\frac{h_e(2+S_i^*)}{k},\qquad C_e^*=\frac{E_e^*S_i^*}{2}.
\]
Binding equals $2kC_e^*$ and
$kC_e^*=(k+2\sqrt k)\pi_i h_e/2$ balances at every vertex.
These positive data determine all masses independently of $c$.
In particular $S_1^*=\sqrt k$. Dividing all rates and diffusivities
by $k$ at the end merely changes the clock.

\emph{Harmonic equations and the first limit.}
For a temporal exponent $z$ and Neumann strength $m=0,1,4,9,\ldots$,
put $q=z+m$, $U_e=z+m d_{E_e}$ and $V_e=z+m d_{C_e}$.
Write substrate, enzyme and complex deviations as
$\sqrt k\,s_i$, $f_e/\sqrt k$ and $v_e/\sqrt k$ respectively.
A product in brackets denotes taking the specified output harmonic
after multiplication. With $\lambda_i=S_i^*/(2+S_i^*)$,
direct substitution gives
\begin{align*}
 q s_i+k^{-1}\sum_{e:\,i\to} V_e v_e
  &=\sum_{e:\,\to i} v_e-\sum_{e:\,i\to}v_e,\qquad
 U_e f_e=-V_e v_e,\\
 \left(1-\lambda_i+\frac{V_e}{k(2+S_i^*)}\right)v_e
  &=h_e s_i+\lambda_i f_e+
       \frac{\sqrt k}{2+S_i^*}[s_i f_e].
\end{align*}
At $m=0$ impose $f_e=-v_e$ and replace the first vertex equation by
$\sum_i s_i+\sum_e v_e/k=0$ to fix the conserved masses.
For $m>0$ use the sum row divided by $q$ in its place.
The linear pivot after eliminating $f_e$ has real part at least
$1/(1+\delta)$ for $\Rea z\ge0$, interpreting $V_e/U_e=1$ at $m=0$.
In particular $|v_e|\le(1+\delta) h_e |s_i|$. At a substrate of
largest modulus and with $|V_e|\le(1+\delta)|q|$, this implies
\[
 |q|\left(1-(1+\delta)^2\sum_e h_e/k\right)
 \le 2(1+\delta)\sum_e h_e.
\]
No roots can escape to infinity in mode or frequency as $k\to\infty$
at fixed $n,\rho,M$.

At $k=\infty$ the reverse closing gains vanish, with all forward
gains positive. The stationary vector remains positive and depends
analytically on $1/k$ near zero by the normalized linear equations.
Write $\pi$ also for its limit. Now $\lambda_i\to1$ and
$\sqrt k/(2+S_i^*)\to1/\sqrt{\pi_i}$.
Solving coefficient by coefficient through cubic order gives
\[
 v_e=(U_e/V_e)\,h_e\phi_i(s_i),\qquad
 \phi_i(w)=\frac{w}{1+w/\sqrt{\pi_i}},
\]
where the ratio acts at the output harmonic, with value one on
the mean. Indeed the limiting complex equation first solves for
$f_e=-h_e\phi_i(s_i)$. Storage terms in the substrate and sum rows
vanish. The ratios on the first path are $P=1+cm/(nq)$ forward
and $P^{-1}$ backward, with $P=1$ for $m=0$.

\emph{The two path limits.}
The stationary jump current $J_0$ is constant around the cycle.
The closing vertices $i=N,\dots,n$ have $\pi_i=J_0/d$. On the first
path $J_0=\pi_i h_i^+-\pi_{i+1}h_{i+1}^-$, whence
\[
 H_0=J_0\left(\sum_{\ell=0}^{N-2}\rho^\ell+\rho/d\right).
\]
In particular $M\pi_i$ is strictly positive and independent of $M$
for $1<i<N$, by backward substitution. With $w_i=M s_i$ at these
vertices the nonlinear factors $M\phi_i(w_i/M)$ converge to $w_i$
through cubic order with error $O(M^{-1/2})$ for fixed $n,\rho$.

The interior linear equations have diagonal $q/M+P^{-1}+\rho P$,
lower diagonal $-\rho P$ and upper diagonal $-P^{-1}$, with inputs
$h_1^+P s_1$ and $\rho P^{-1}s_N$. The inverse is uniformly bounded
for $\Rea z\ge0$ and all $M>0$ at fixed $n$ and sufficiently small
$\rho$, since at zero $\rho$ the matrix is triangular with
$\Rea P^{-1}\ge1/(1+\delta)$ and $|P^{-1}|\le1$. A Neumann
series gives the claim, considering the matrix separately from
the inputs. At each fixed small positive $\rho$ all $w_i$ are
therefore bounded by a constant times $\max(|s_1|,|s_N|)$.
The largest substrate deviation on the closing path including both
ends is nonzero at a linear root. Its equation now bounds $|q|$
independently of $M$.

At $M=\infty$ every first-path link carries the same deviation
current $F$. For $U=s_1$, its equations are
\[
 F=h_1^+P\phi_1(U)-w_2/P
   =\rho P w_i-w_{i+1}/P
   =\rho P w_{N-1}-\rho P^{-1}\phi_N(s_N)
\]
for $2\le i<N-1$, with only the first and last expressions used
when $N=3$. Elimination yields the harmonic identity
\[
 F\sum_{\ell=0}^{N-2}(\rho P^2)^\ell
 =H_0P^{2N-3}\phi_1(U)-\rho P^{-1}\phi_N(s_N).
\]
At linear order $s_N=F/(q+d)$. Define
\[
 G_p(q)=\frac{1-(1+q\tau/p)^{-p}}q,\qquad
 T_\rho(q,m)=\frac{H_0P^{2N-3}}
 {\sum_{\ell=0}^{N-2}(\rho P^2)^\ell+\rho P^{-1}/(q+d)} .
\]
The remaining linear pivot is $1+G_p T_\rho$ by the sum row,
with $G_p(0)=\tau$. The denominator of $T_\rho$ tends uniformly
to one as $\rho\downarrow0$, since $|P|\le1+c/n$.
For $c$ in a fixed bounded positive interval, $|P|^{2N-3}\le e^{2c}$
and $|G_p|\le2/|q|$ away from zero. These estimates bound roots
uniformly as $\rho\downarrow0$ and then as $n\to\infty$.
At fixed $n$ the harmonic equations for $F$ and the closing path
through third order have a regular limit at $\rho=0$, since
$J_0\to H_0$, the powers of $\rho$ in the first input have cancelled
and the displayed linear denominator stays nonzero. The limit is
$F=H_0P^{2N-3}\phi_1(U)$ with $\phi_1(U)=U/(1+U)$.

\emph{The closing path through cubic order.}
It is essential to retain the nonlinear terms here because
$\pi_i=J_0/d$ tends to zero as $p$ increases. Put $Y_{N-1}=F$ and
$Y_i=d\phi_i(s_i)$ for $N\le i\le n$. Then
\[
 s_i=\frac{Y_i/d}{1-Y_i/\sqrt{J_0d}},\qquad
 q s_i+Y_i=Y_{i-1}.
\]
For the finitely many output harmonics up to order three near the
crossing, all $q$ are bounded and on the closed right half-plane,
including the constrained mean. The linear output multiplies its
input by $(1+q/d)^{-1}$ of modulus at most one. For bounded input
coefficients of degrees one to three, the linear coefficients are
therefore uniformly bounded. The forcing at degree two from the
quadratic part of $s_i$ is $O(d^{-3/2})$ per stage. Summing over
$p=\tau d$ stages gives a uniformly bounded second-degree output
with error $O(d^{-1/2})$ from linear transmission of the second-degree
input. At degree three the same reasoning applies to the mixed
linear and quadratic product, and the cubic part of $s_i$ costs
only $O(d^{-2})$ per stage. Thus $\sum_{i=N}^n s_i=G_p F$
exactly at linear order and up to $O(p^{-1/2})$ at degrees two
and three. This argument also holds for $q=0$ since it uses
no division by $q$. All assertions are coefficientwise, with
no uniform radius of convergence in $n$ required.

\emph{The limiting scalar crossing.}
The sum row now converges through cubic degree to
$U+\mathcal T G[\phi_1(U)]=0$, with output multipliers
\[
 G(q)=\int_0^\tau e^{-qv}\,dv,\qquad
 \mathcal T(q,m)=H_0\exp(2cm/q),\qquad D(q,m)=1+\mathcal T G .
\]
For $m=0$ the exponential is one. In particular $G$ is entire.
Choose $H_0=|\exp(2C_*/q_*)G(q_*)|^{-1}$.

We include the crossing calculation to specify the limits used.
For $x=\Rea q\ge m>0$, $y'=\Ima q>0$ let
$\theta=\arctan(x/y')$. Then
\[
 L(\theta)-\pi\le\arg G(q)<0 .
\]
Indeed $\Ima G<0$ by pairing the successive half periods of the
damped sine. In the numerator $1-e^{-q\tau}$ the least argument
as the upper endpoint varies occurs in the first negative lobe,
since the radius decreases at each successive turn. With
$v=y'\tau$ the angular derivative has the sign of
$\cos v-\tan\theta\sin v-e^{-v\tan\theta}$. In $(\pi,2\pi)$
the unique zero is $v=2\pi-L(\theta)$ by the defining equation
of $L$ (where the cosine combination is positive).
At the minimum the numerator equals
$\sin L(\theta)\exp(i(L(\theta)-\theta-\pi/2))/\cos\theta$.
Subtracting $\arg q$ proves the bound, with equality only at that $v$.

At $c=C_*$ the sum of the arguments of $G$ and $\mathcal T$
therefore belongs to
\[ [L(\theta)-\pi-C_*(m/x)\sin(2\theta),0)\subseteq[-\pi,0). \]
Equality at $-\pi$ forces $x=m$, $\theta=\theta_*$ and
$y'\tau=T$, hence $m=1$ and $q=q_*$. Real positive $q$ give
positive $D$. On the mean, $\Ima G<0$ for $x,y'>0$, and on
$x=0$ a vanishing imaginary part at $y'>0$ implies $G=0$.
Also $D(0,0)=1+H_0\tau$. Thus on the closed right half-plane
the only roots are the prescribed pair by conjugation.

At the positive-frequency root put
\[
 f=\partial_q\log(\mathcal T G)
 =-2C_*/q_*^2-1/q_*+\tau/(e^{\tau q_*}-1).
\]
Its real part vanishes by stationarity of the argument in frequency.
Each term has positive imaginary part, since $\omega\tau=2\pi-L$.
Hence $D_q=-f\ne0$ and $\Rea(dz/dc)=\Rea(-2/(q_*f))>0$.

\emph{The cubic and the return to finite systems.}
Normalize the fundamental term in $U$ to
$A e^{i\omega t}\cos x$ plus its conjugate. For $m=0,4$ put
$B_m=1-D(m,m)^{-1}$ and $R_m=D(m+2i\omega,m)^{-1}$.
Since $\cos^2x=(1+\cos 2x)/2$, the zero and double temporal
harmonics at these two spatial modes have respective coefficients
$B_m|A|^2$ and $(1-R_m)A^2/2$.
The projection of $-U^2+U^3$ onto the fundamental gives the
coefficient
$9/4-2B_0-B_4-(1-R_0)-(1-R_4)/2$
of $A|A|^2$. The limiting amplitude coefficient is therefore
\[
 c_3=-\frac{3/4+R_0+R_4/2-2B_0-B_4}{f}.
\]
Indeed $\mathcal T G=-1$ at the root and $D_q=-f$.
Both $R_m$ have positive imaginary parts by the argument bounds,
using $\Ima G(2i\omega)=-(1-\cos(2T))/(2\omega)<0$ at $m=0$.
This proves $\Rea c_3<0$.

For finite $p,n$ at $\rho=0$ the linear product is
$H_0(1+cm/(nq))^{2n-2p-1}G_p(q)$.
Expanding the logarithms removes the singularities in the two
small parameters $1/p,p/n$ near the crossing. Thus simplicity
and the positive crossing derivative give a real implicit function
in frequency and $c$ with displacements $O(n^{-1/2})$.
At $m=1$ the logarithmic correction to $\log(\mathcal T G)$ is
\[
 -\frac{2c}{q}\frac pn
 -\frac{(\tau q)^2}{2p(e^{\tau q}-1)}+O(n^{-1}).
\]
Since $e^{-\tau}=\cos L+\tan\theta_*\sin L$ and $\omega\tau=T$,
we have $q_* /(e^{\tau q_*}-1)=-u/\tau$. The correction to the
argument at the limiting root is $C_*s p/n+Tu/(2p)+O(n^{-1})$.
The argument has zero frequency derivative and derivative $-s$
in $c$. Thus the finite crossing satisfies
\[
 c=C_*+C_*p/n+Tu/(2ps)+O(n^{-1}).
\]
Take $p$ nearest to $\sqrt{Tu\,n/(2sC_*)}$.

At each sufficiently large fixed $n$, restore in turn small positive
$\rho$, large finite $M$, then large finite $k$. Near the crossing
and the four quadratic output harmonics, elimination with $U$
retained is regular in $\rho$, $M^{-1/2}$ and $k^{-1/2}$ at their
respective steps. This follows from the complex pivots, interior
inverse, closing recursion and current denominator above. At the
$\rho$ step only the equations after cancelling the powers of $\rho$
are used. The implicit function theorem preserves transversality at
each step and the total additional change in $c$ can be taken below
$1/n$. At each step, including the first approximation by $p,n$,
any additional closed right half-plane roots would have a convergent
subsequence at fixed mode by the corresponding tail bound, contradicting
the local uniqueness at the simple limiting pair.

For the projected cubic, let $A(z)$ denote the full critical
linear matrix in the scaled coordinates, $r(z)$ solve all but
the retained row with $U=1$, and $\ell(z)$ be the row elimination.
At a root $\ell A=0$, $Ar=0$, so the derivative of the scalar
pivot $\ell A r$ is $\ell A'r$. This is precisely the amplitude
derivative factor in the solvability equation. Derivatives of row
changes contribute only multiples of the vanishing residual.
The quadratic solves are nonsingular on the fixed-mass space.
Their values and the projected cubic converge under each restoration
by the coefficientwise arguments above, including the closing
estimate when $p\to\infty$. Hence the finite systems retain the
strict negative real cubic. The fixed-mass parabolic Hopf theorem
applies since the reactions are polynomial, diffusion is positive
diagonal and the complement is strictly stable, with the high modes
damped quadratically for each finite system. The resulting standing
waves are orbitally asymptotically stable and positive at sufficiently
small amplitude. A slightly larger $c$ gives strict linear growth.

This proves the upper bound with second coefficient $\sqrt2 K_*$.
Finally substituting $n=C_*/\eta+\sqrt2 K_*/\sqrt{C_*\eta}+b$
gives $n\eta-C_*-\sqrt2 K_*/\sqrt n=b\eta+O(\eta)$ for bounded $b$.
The left side increases with $n$, so bounded shifts absorb strict
inequalities, the error and integer rounding. This proves the
size formula.
\end{proof}

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{figures/contrast_size.png}
\caption{How the number of substrates affects the diffusion contrast.
Left, no linear onset is possible at or below $C_*/n$. Blue points
solve \eqref{eq:finite-phase-budget} numerically at $\theta_*$ with
$m$ nearest $\sqrt{2an/L}$ as in the proof of
Theorem~\ref{thm:contrast-correction}. They are trial values, with
no assertion of optimality or attainment. Right, the same values
multiplied by $n$ and the two-term predictions
$C_*+K_*/\sqrt n$ and $C_*+\sqrt2 K_*/\sqrt n$. The curves omit
the remainders.}
\label{fig:contrast-size}
\end{figure}

\section{One shared pair removes the near-equal diffusion size barrier}
\label{sec:shared-pair-wave}

Consider the directed substrate graphs of Section~\ref{sec:private-graph}, allowing several
edges to use one free enzyme. Each edge still has its own complex.
The conserved averages are the total substrate, including all complexes,
and the total of each enzyme, including its complexes. These laws are
complete since binding followed by catalysis equates the coefficients of
the source and destination substrates in every conservation law.

\begin{theorem}[Sharing enzymes on three substrates]\label{thm:shared-pair-wave}
For each integer $P\ge2$ and every contrast cap $1+\eta_0>1$ there is
a strongly connected graph on three substrates with $P$ enzyme pools
and positive finite mass-action parameters and masses for which the
following hold.
\begin{enumerate}
\item The homogeneous equilibrium is strictly positive and strictly
stable on its well-mixed mass leaf.
\item On the Neumann interval $(0,\pi)$ all free species have
one diffusivity and all complexes have a strictly smaller common
diffusivity, with ratio less than $1+\eta_0$.
Varying a common diffusion multiplier
gives a simple transverse first-mode Hopf crossing with strictly
stable complement on the mass leaf. The small positive standing waves
are orbitally asymptotically stable there.
\item For $P\ge4$ just one pair of edges shares an enzyme, and all
other enzymes are private. For $P=3$ there are two pairs and one
private edge. For $P=2$ the two pools serve two and three edges.
For $P=2,3,4$ the same five-edge directed graph works without
loops or parallel edges.
\end{enumerate}
\end{theorem}

Thus two pools suffice and one cannot suffice by Proposition~\ref{prop:common-catalyst}. At four pools, replacing entirely
private catalysis by a single shared pair changes the infimum of the
onset contrast to one, already on a fixed graph. The parameters below
depend on the cap. No uniform bound on the kinetic ratios is asserted.

\begin{proof}
\emph{The backbone.}
Write $s_i$ for the three free substrates. In the edge order
$01,12,10,21$ (source first), use one kinase on the first two edges.
Use distinct private enzymes on the reverse edges when $j=0$ and one
shared enzyme $F$ there when $j=1$. Give each pool total $\varepsilon$.
Put $p=1+j$ and take catalytic, unbinding and association constants
\[
 k=(1,L,p,1/d),\qquad b_e=1,\qquad
 a_e=(1+k_e)r_e,\qquad r=(1,1,1,d).
\]
We choose $d>0$ small and then $\varepsilon>0$ small. Once chosen
these two numbers stay fixed. Use time $\varepsilon t$ and put
$z_e=C_e/\varepsilon$,
$u=s_0+\varepsilon z_{01}$, $v=s_2+\varepsilon z_{21}$,
$y=(u,v,z)$, $x=s_1=M-u-v-\varepsilon(z_{12}+z_{10})$.
Here $M$ counts the substrate in the backbone. Allow all backbone
enzyme totals $T$ to vary near $\varepsilon$ in each coordinate.
In these coordinates the fixed-total reaction equation
$\dot y=f(y,M,T,L)$ is
\begin{gather*}
 \dot u=pz_{10}-z_{01},\qquad
 \dot v=Lz_{12}-z_{21}/d,\\
 \varepsilon\dot z_e=(1+k_e)
 \left[r_es_{\mathrm{src}(e)}
  \left(t_e-\sum_{a\text{ in pool of }e}z_a\right)-z_e\right],
\end{gather*}
where $t_e=T_{a(e)}/\varepsilon$ and $a(e)$ indexes the pool of $e$.

For fixed $d$ the fast derivative at $\varepsilon=0$ on each pool
is minus a positive diagonal matrix times $I+w\mathbf1^T$ with
$w_e=r_es_{\mathrm{src}(e)}>0$. A diagonal similarity makes the
product positive definite, since the rank-one term inside the
symmetrized product has entries
$\sqrt{(1+k_e)w_e(1+k_a)w_a}$. The critical graph has
$z_e=t_e w_e/(1+\sum_{a\text{ in pool}}w_a)$.
Substitute this formula in the first two equations and then let
$d\to0$. At $T=\varepsilon\mathbf1$ the reduced field is
\[
 F(u,v,x)=\left(\frac{px}{1+x}-\frac{u}{1+u+x},\quad
 \frac{Lx}{1+u+x}-\frac{v}{1+jx}\right),\qquad x=M-u-v .
\]
The substitution is smooth at $d=0$ because $z_{21}$ contains a
factor $d$. Changing one $T_a/\varepsilon$ multiplies the
terms of the corresponding pool by this factor.

\emph{A nondegenerate cusp.}
Solving $F=0$ at fixed $x$ gives
\[
 u=\frac{px(1+x)}{1-jx},\qquad
 v=L\frac{x(1-jx)(1+jx)}{(1+x)^2},\qquad
 M=m(x,L)=x+u+v .
\]
Here and below primes denote $x$ derivatives with other displayed
parameters held fixed. We need
\[
 m'=m''=0,\qquad m'''>0,\qquad \partial_Lm'<0 .
\]
For $j=0$ take $x=5/3$, $L=4096/27$ by direct differentiation.
For $j=1$ write $m=A+LB$, with $A=x+2x(1+x)/(1-x)$ and
$B=x(1-x)/(1+x)$. On $\sqrt2-1<x<1$, $B'<0$. Put
$L=-A'/B'$. Then $A''+LB''$ is negative near the left end, since
$L\to\infty$ and $B''=-4/(1+x)^3$. It is positive near the right
end since $A''=8/(1-x)^3$ dominates $L=O((1-x)^{-2})$.
At a zero, $A'''+LB'''>0$.

For the finite system first eliminate the complexes at equilibrium
in free substrate coordinates. Solve the two remaining equations
for $s_0,s_2$ with $x$ prescribed. The limiting derivative
$A_0=F_{(u,v)}|_x$ is lower triangular with both diagonal entries
negative. The implicit function theorem therefore gives smooth
positive equilibria $y_*(x,L,T)$ and substrate total $m(x,L,T)$,
including the complex masses. In these equilibrium equations $d$
and $\varepsilon$ perturb the limiting formulas smoothly, with
$T/\varepsilon$ taken as the pool parameters.
The two cusp equations persist since $m'''\partial_Lm'\ne0$.
Work now at this finite cusp, denoted by a star.

Let $A=f_y$ at the cusp, $e=y_*'$, and choose a left null row $l$
with $le=1$. Then
\[
 Ae=0,\qquad g=lf_M>0,\qquad s_{0,*}'>0 .
\]
Here zero is simple and all other eigenvalues of $A$ have negative
real part. Indeed the reduced derivative is
$J_0=A_0-F_x\mathbf1^T$ with negative trace, negative off-diagonals
and $\det J_0=(\det A_0)m'$. At the cusp its null vector is $(u',v')$
with signs $(+,-)$, and the normalized left vector $l_0$ has the
same signs. The adjugate equality
$\operatorname{adj} J_0=(\operatorname{tr}J_0)(u',v')^T l_0$
and $\det(A_0)=\det(J_0+F_x\mathbf1^T)$ give
$l_0F_x=-\det A_0/\operatorname{tr}J_0>0$.
For fixed $d$, the four fast eigenvalues after multiplication by
$\varepsilon$ converge to the stable fast spectrum. Schur elimination
for bounded spectral parameter tends to the reduced derivative.
The zero eigenvalue persists exactly by differentiating $f=0$ along
the cusp equilibrium curve. In the left null row the fast entries
are $O(\varepsilon)$, and eliminating them in $lf_M$ gives the reduced
parameter derivative projected on the slow left row. These observations
transfer the signs first to small $d$, then to small $\varepsilon$.
For $j=1$ they also give $lf_{T_F}>0$ since the reduced derivative with
respect to $T_F/\varepsilon$ has signs $(+,-)$. Finally
$(s_0 F_{\rm free})_*'>0$ in this case, since
$s_0 F_{\rm free}/\varepsilon$ tends in $C^1$ to
$u/(1+x)=2x/(1-x)$.

\emph{The sign of the conserved flux.}
Let $\mathcal B$ list the total free substrate followed by the free
enzymes in pool order. At the finite cusp set
\[
 G_0=(g,lf_T),\qquad b_*=\mathcal B_y e,\qquad H=G_0 b_*.
\]
Then $H>0$. To see this, take the same sequential limits, first
$\varepsilon\to0$ and then $d\to0$. Since $m'=0$, the total free
substrate derivative is $O(\varepsilon)$, being minus the total
complex derivative. Each $(b_*)_a/\varepsilon$ on an enzyme coordinate
converges to the derivative of the free fraction along the reduced
curve. The corresponding $\varepsilon lf_{T_a}$ converges to the
projection of that pool's reduced vector field on $l_0$, by the same
left elimination. Those projections sum to zero at equilibrium.

For $j=1$ write $P>0$ for the projection of the two reverse terms.
The kinase and reverse free fractions are $(1-x)/(1+x)^2$ and
$1/(1+x)$. Thus the limit of $H$ is
$2P(1-x)/(1+x)^3>0$. For $j=0$ write
$P_1=(l_0)_1 x/(1+x)>0$, $P_2=-(l_0)_2 v>0$ for the two reverse
projections. The kinase and two reverse free fractions are
$(1+x)^{-2},(1+x)^{-1},1$. Consequently the limit of $H$ is
\[
 \frac{2P_2-(x-1)P_1}{(1+x)^3}>0.
\]
Indeed at $x=5/3$, $u=40/9$, $v=320/9$, the column of $J_0$
corresponding to $v$ is $(-117/512,-52/3)^T$, giving
$P_2/P_1=3/4$. Choose $d$ and then $\varepsilon$ small enough to
preserve strict positivity.

\emph{The fifth edge.}
Use the following assignments, writing $Z$ for the new complex
concentration in physical units, $i$ for its source and $a$ for its
destination. The indicator $\chi$ records whether the new edge uses
the reverse pool.
\[
\begin{array}{c|c|c|c|c}
 P&j&i\to a&\text{enzyme}&\chi\\ \hline
 4&0&0\to2&\text{private, total }1&0\\
 3&1&0\to2&\text{private, total }1&0\\
2&1&0\to2&F&1
\end{array}
\]
Let $R$ be total substrate including $Z$ and $\mathcal R$ the vector
of all local totals beginning with $R$. Write $\widehat T$ for
the local enzyme totals. In the backbone use $M=R-Z$ and
$T=\widehat T_{\rm back}-\chi Z\mathbf e_F$, omitting the last term
if $\chi=0$. Extend $G_0$ and $b_*$ by a zero for the extra private
pool if present. Its equilibrium total is one.
Let $W$ be the product of free source and free enzyme on the fifth
edge, expressed in these variables, so $W=s_0(1-Z)$ for a private
edge (replacing $1$ by its local total) and
$W=s_0(T_F-\varepsilon z_{10}-\varepsilon z_{21})$ otherwise.
At the cusp with $Z=0$ put
\[
 D_*=g+\chi lf_{T_F}>0,\qquad
 P_*=W_y e>0,\qquad \alpha=H/(D_*P_*),
\]
omitting the $T$ term for $j=0$. In particular $P_*$ equals the
positive derivative computed above, since $m'=0$.

Introduce a new small parameter $\eta>0$. In slow time choose
association, unbinding and catalysis on the fifth edge to be
$\eta^2 H\alpha$, $\eta H-\eta^3$ and $\eta^3$, respectively
(multiply each by $\varepsilon$ for physical time). Thus the reaction
part of $\dot Z$ is $G=\eta H(\eta\alpha W-Z)$. For $b=0,1,2$ let
$E_b$ be the coordinate vector of $u$, zero, or the coordinate vector
of $v$, respectively. The exact reaction part of $\dot y$ is
\[
 \mathcal F=f(y,R-Z,T,L)
             -E_iG+(E_a-E_i)\eta^3 Z .
\]
The new edge is slow enough that sequestration changes the leading
spectrum while its catalytic flux does not.

Set $B=9/10$. For each small $\eta$ choose the equilibrium and $L$
by imposing
\[
 \mathcal F=0,\qquad Z=\eta\alpha W,\qquad
 m'(x,L,T)=-BH\eta/g,\qquad m''(x,L,T)=0 .
\]
Here $m$ is the backbone equilibrium total, with its derivatives
taken at fixed $T$. To see regularity, use $x,s_0,s_2,z,Z,L$ as
unknowns, recovering $R$ by addition. First substitute $G=0$,
solve the fast balances and the two free balances at fixed $x,L,Z$,
then solve for $Z$, then use the cusp Jacobian. Every step has
invertible derivative at $\eta=0$. The disturbance of the two free
balances at fixed $x,L,Z$ is $O(\eta^4)$ since $Z=O(\eta)$.
Hence the equilibrium is positive for small $\eta>0$ and its
backbone variables differ from $y_*(x,L,T),m(x,L,T)$ by $O(\eta^4)$.
Differentiating $f(y_*,m,T,L)=0$ at fixed $T,L$ gives
$f_y y_*'=-f_Mm'$. Since $lA=0$, $y_*'=e+O(\eta)$ and
$G_y=O(\eta^2)$, the actual equilibrium satisfies
\[
 l\mathcal F_y e=BH\eta+O(\eta^2),\qquad
 l\mathcal F_{\mathcal R}=G_0+O(\eta),\qquad l\mathcal F_Z=-D_*+O(\eta).
\]

\emph{The singular linear and nonlinear limit.}
Assign diffusivity $1+\eta$ to every free species and one to every
complex, and multiply by $\mu=\eta H\rho$ in slow time. Write
$U_s=E_0s_0+E_2s_2$, and include the free enzyme of the fifth edge
in $\mathcal B$ if it forms an extra pool.
With $\Delta$ the Neumann Laplacian, the diffusion terms on this
system in $(y,\mathcal R,Z)$ are exactly
\[
 \mu\Delta(y+\eta U_s),\qquad
 \mu\Delta(\mathcal R+\eta\mathcal B),\qquad \mu\Delta Z .
\]
The average of every component of $\mathcal R$ is fixed.

Let $Q=I-el$, $A_s=A|_{\ker l}$, and define $k$ in $\ker l$ by
$A_sk=-Q f_{yy}[e,e]/2$, with derivatives at the finite cusp.
Twice differentiating the equilibrium curve gives
$lf_{yy}[e,e]=0$ and $k=Qy_*''/2$. The third derivative therefore gives
\[
 l\left( f_{yy}[e,k]+\tfrac16 f_{yyy}[e,e,e]\right)
 =-g m'''/6.
\]
Write $c=g m'''/(6H)>0$. For deviations from the actual
$\eta$-dependent equilibrium use the invertible change
\begin{gather*}
 \delta y=\sqrt\eta\,ew+\eta(k w^2+v_s),\qquad
 lv_s=0,\\
 \delta\mathcal R=\eta^{3/2} r,\qquad
 \delta Z=\eta^{3/2} H z_*/D_*,
 \qquad \langle r\rangle=0 .
\end{gather*}
In this paragraph $z_*$ denotes a scalar deviation, distinct from
the backbone vector $z$. In time $\eta H$ times slow time the
equations through degree three have the limits
\begin{align*}
 w_t &= Bw+H^{-1}G_0r-z_*-c w^3+H^{-1} l f_{yy}[e,v_s]w
             +\rho\Delta w+O(\sqrt\eta),\\
 (z_*)_t &= w-z_*+\rho\Delta z_*+O(\sqrt\eta),\\
 r_t &= \rho\Delta(r+b_* w)+O(\sqrt\eta),\\
 \eta H(v_s)_t &= A_s v_s + O(\sqrt\eta).
\end{align*}
The errors refer to coefficients on any fixed finite list of
Fourier harmonics, uniformly in $\rho$ in compact positive intervals,
also after one $\rho$ derivative. Indeed the projection $l$ removes
the linear fast term at the cusp and the projected quadratic in $e$
vanishes, leaving the displayed cubic after division by
$\eta^{3/2}H$. In the fast equation $A_sk$ cancels the projected
quadratic forcing. The term from differentiating $kw^2$ is
$-2\eta Hkw w_t$ in the last equation. In the reservoir equation the
coefficient of $w$ is $D_*\alpha P_*/H=1$. The scalar mass variable
$r_0=G_0r/H$ has limiting equation $(r_0)_t=\rho\Delta(r_0+w)$,
and $r-b_*r_0$ simply diffuses in the limit. This calculation concerns only
Taylor coefficients of the smooth finite-parameter PDE. It requires
no center manifold at $\eta=0$.

\emph{All spatial modes.}
For Neumann mode $m\ge1$ put $q=\rho m^2$ and $p_0=\lambda+q$.
Eliminating $v_s$ and setting aside the $P$ eigenvalues $-q$
from the transverse mass variables gives at the limit the polynomial
\[
 p_0^3+(1-B)p_0^2+(1-B+q)p_0+q.
\]
At $m=0$ omit the fixed mean of $r$, leaving
$\lambda^2+(1-B)\lambda+1-B$, strictly stable. For $m>0$ the
coefficients of the monic cubic in $\lambda$ are positive. Writing
them as $1,T,U,V$, its second Hurwitz determinant is
\[
 TU-V=\tfrac1{100}-\tfrac{17}{25}q+\tfrac{14}{5}q^2+8q^3 .
\]
The larger positive root $q_*$ lies strictly between $3/20$ and
$4/25$ by substitution and strict increase thereafter.
At $\rho=q_*$ only $m=1$ is critical, with simple pair
$\pm i\sqrt U$ and third root $-T$. For changes in $q$ or $B$
the derivative of the real part of this pair equals
$-\partial(TU-V)/(2(U+T^2))$ at the crossing.
It is negative for $q$ and positive for $B$, since
$\partial_B(TU-V)=-U-T(1+2q)+q+q^2<0$ there.

For clarity, the large mode estimate is uniform as $\eta\to0$.
In the linear coordinates above, the reaction part in scaled time
is $\operatorname{diag}(0,A_s/(\eta H))$ plus a
matrix bounded independently of $\eta$, except for the lower left
block of order $O(\eta^{-1/2})$. Use a fixed positive definite
Lyapunov metric for $A_s$ on the fast block, Euclidean norm on the
slow coordinates $(w,z_*,r_0,r-b_*r_0)$. By Young's inequality the lower left block
is absorbed by half the fast dissipation and a bounded multiple of
the slow squared norm. The diffusion matrix divided by $\rho$
converges to the identity plus the single off-diagonal entry
$(r_0,w)=1$, whose symmetric part on the slow block has least
eigenvalue $1/2$. Indeed $U_s$ is linear in $y$, and the extra
diffusive input into $v_s$ from $w$ is $O(\sqrt\eta)$.
Thus sufficiently large modes are strictly stable uniformly.
For each remaining mode the fast eigenvalues, multiplied by $\eta H$,
converge to those of $A_s$. Schur elimination of the fast block on
bounded spectral sets gives the displayed slow equations and their
first parameter derivatives. By the simple crossing and implicit
function theorem a true first-mode crossing persists at
$\rho_\eta\to q_*$ with strictly stable complement.

\emph{Nonlinear return.}
Normalize the critical first-mode eigenvector by $w=1$.
Its fast component is $O(\sqrt\eta)$ by the last scaled equation.
For the quadratic homological equations only modes zero and two
and frequencies zero and twice the critical frequency occur.
The mean constraint is imposed throughout. Each limiting slow
resolvent is invertible there, and the quadratic forcing in every
slow equation is $O(\sqrt\eta)$ on critical inputs since the only
limiting slow quadratic contains $v_s$. In the fast equation,
with the factor $\eta H$ retained on the time derivative, the
quadratic forcing is also $O(\sqrt\eta)$. Thus all quadratic
corrections tend to zero. The same fast elimination at the resonant
frequency shows that the left eigenvector in the unmultiplied
system has fast part $O(\eta)$ and slow part converging to the
normalized limiting row. The latter has $w$ component
$\partial_B\lambda$ by simple eigenvalue differentiation. Hence
the limiting real cubic, using the coefficient of
$e^{i\omega t}\cos x$ and its conjugate, is
\[
 -\tfrac94 c\,\Re(\partial_B\lambda)<0 .
\]
Here the factor is $3$ from the temporal product and $3/4$ from
$\cos^3 x$. Equivalently one may perform the homological
substitutions directly before the pointwise quadratic coordinate
change, since that change is invertible for every fixed $\eta>0$
and preserves the amplitude coordinate $l\delta y/\sqrt\eta$.
The finite positive semilinear Neumann
problem therefore has supercritical orbitally stable small waves
at fixed masses for $\rho$ just below $\rho_\eta$. Strict positivity
follows by closeness to the positive equilibrium.

For $P>4$ add $P-4$ parallel private edges of fixed positive
kinetics and sufficiently small positive enzyme totals to the
four-pool construction after fixing $\eta$. At zero added totals
the added free enzymes and complexes vanish. In physical time the
extra block for each added edge on a mode of positive strength $q$
is
\[
 \begin{pmatrix}
 -a_es_i & b_e+k_e\\
 a_es_i & -b_e-k_e
 \end{pmatrix}-q\operatorname{diag}(1+\eta,1),
\]
strictly stable by its trace and determinant. At zero strength only
the negative eigenvalue survives the mass constraint. Thus the
enlarged linearization is triangular, the old system is invariant
and its cubic is unchanged. The homogeneous equilibrium continues
by invertibility on the fixed-mass tangent. The positive complex
formulas, the simple crossing, the strictly stable complement and
continuity of the finite homological equations give the conclusion
for small positive totals. Large modes stay stable by positive
diagonal diffusion. This completes the proof.
\end{proof}

\begin{corollary}\label{cor:shared-pair-circle}
The same examples on the periodic domain of length $2\pi$ give
orbitally asymptotically stable travelling waves and unstable standing
waves at the bifurcation, with the masses fixed.
\end{corollary}
\begin{proof}
The first harmonic now has the two spatial factors $e^{\pm ix}$.
All quadratic solves still use spatial indices $0,\pm2$ and temporal
frequencies $0,\pm2\omega$, with the same mean constraints.
Their contributions vanish in the limit by the preceding estimates.
With the two complex amplitudes normalized by their $w$ components,
the resonant products of $-cw^3$ have multiplicities three for the self
term and six for the cross term. Thus
\[
 \Re c_s\to -3c\Re(\partial_B\lambda)<0,\qquad
 \Re c_c\to -6c\Re(\partial_B\lambda)<0.
\]
The strict inequalities $\Re c_c<\Re c_s<0$ persist. In the
$O(2)$ Hopf equations a travelling branch with one nonzero amplitude
then attracts in both the radial and missing-amplitude directions,
whereas the standing branch repels in the amplitude-difference direction.
The complement is strictly stable, so the equivariant Hopf conclusion
holds for the full system, modulo the translation symmetries.
\end{proof}

\section{Scope and reproducibility}\label{sec:reproducibility}

\paragraph{What is minimized?}
The lower bound in Theorem~\ref{thm:contrast-correction} applies to
every set of positive rates and masses, even for one nondecaying
spatial mode. The upper bound allows the rates and masses to depend
on the cycle size. Theorem~\ref{thm:comparable-catalysis} keeps all
primitive rates equal but still varies concentrations and enzyme
totals. Theorem~\ref{thm:shared-pair-wave} keeps the graph fixed and
allows kinetic ratios to grow as the contrast decreases. These
constructions leave open how restrictive simultaneous bounds on
rates and concentrations would be.

\paragraph{What is the scale of the waves?}
Stability is local at fixed conserved masses. Neither the amplitude
range nor the decay rate is uniform in the size of the network.
In Theorem~\ref{thm:bidirectional} the cycle size is chosen before
the fast reaction parameter $\eps$. For each chosen cycle the
association constant grows as $\eps^{-3}$, with unbinding rate one.
The prescribed-frequency construction in
Section~\ref{sec:one-site-isolation} has the same scaling at fixed
contrast. Its finite example at contrast $14$ illustrates how large
the rate separation can be.

\paragraph{Exact checks.}
The size estimates are analytical. For the two-state examples,
\path{code/finite_amplitude_contrast.py} checks the limiting
dispersion relation, its crossing and the cubic calculation.
The separate verifier \path{code/finite_amplitude_binary_stripe.py}
uses the original six-species Jacobian at finite rates. It checks
the Routh signs, slope and cubic by rational arithmetic.
The figures illustrate the support function and the contrast bound.
The data used to draw them play no role in the proofs.

\appendix
\section{Translation-invariant cycles with unequal saturation}
\label{sec:unequal-saturation-size}

The optimal cycles of Section~\ref{sec:exact-contrast-infimum} use
different kinetics along the two paths. Let $N_{\rm sym}(\eta)$
denote the minimum in Theorem~A restricted to bidirectional cycles
whose data are invariant under cyclic shifts. The two orientations
may differ. We reverse the enzyme--complex mobility ordering between
them and vary their saturations separately. The saturation difference
survives in the quadratic response even though it disappears from
the limiting linear symbol.

\begin{theorem}[Cycles with unequal saturation]\label{thm:unequal-saturation-size}
For every $K>2\pi$ and all sufficiently large $n$, a translation-invariant
bidirectional $n$-cycle realizes stable onset with contrast below $1+K/n$.
Consequently
\[
 \limsup_{\eta\downarrow0}\eta N_{\rm sym}(\eta)\le 2\pi .
\]
\end{theorem}

\begin{proof}
\emph{Realization.}
Fix $B>1$ and positive $a_\pm$ to be chosen. With
$\theta=2\pi/n$, $\zeta=e^{i\theta}$, set
\[
 (h_++h_-)(1-\cos\theta)=B,\qquad
 (h_+-h_-)\sin\theta=-B,\qquad
 \lambda_\pm=1-a_\pm\theta.
\]
For large $n$, both $h_\pm$ are positive and $0<\lambda_\pm<1$.
At each vertex $j$ the plus arm converts to $j-1$ and the minus arm
to $j+1$, modulo $n$. For either arm take catalytic rate $k=1/\varepsilon$,
unbinding rate one and association rate $(k+1)\lambda/(1-\lambda)$.
The constant concentrations are
\[
 S^*=1,\qquad E^*=\frac{h}{k\lambda},\qquad
 C^*=\frac{h}{k(1-\lambda)}.
\]
Binding balances total complex loss, and each orientation has constant
catalytic current around the ring. Fix the masses at this equilibrium.
The plus free enzymes and minus complexes diffuse at $1+\delta$, all
other species at one. Use the crossing parameter
$c=\delta B\cot(\theta/2)$.

Write deviations as $(s,\varepsilon f_\pm,\varepsilon v_\pm)$ in
substrate, free enzyme and complex. At graph harmonic $\zeta^{lj}$,
spatial Laplacian eigenvalue $-m$ and temporal exponent $z$, let
$A=z+m$, $H=A+\delta m$, and
$(U_+,V_+)=(H,A)$, $(U_-,V_-)=(A,H)$.
The mass-action equations give
\[
\begin{aligned}
 As+\varepsilon\sum_{\pm} V_\pm v_\pm
  &=\sum_{\pm}(\zeta^{\pm l}-1)v_\pm,\\
 U_\pm f_\pm&=-V_\pm v_\pm,\\
 (1-\lambda_\pm)(1+V_\pm/(k+1))v_\pm
  &=h_\pm s+\lambda_\pm f_\pm+\lambda_\pm[s f_\pm].
\end{aligned}
\]
The first line adds the two outgoing complex balances to the substrate
balance. Brackets select the output harmonic of the pointwise product.
At $m=z=0$, enzyme masses give $f_\pm=-v_\pm$, and if also $l=0$ the
first line becomes $s+\varepsilon(v_++v_-)=0$.

\emph{Control of fast modes.}
For $m>0$ and $\Rea z\ge0$, linear elimination gives
\[
 v_\pm=W_\pm s,\qquad
 W_\pm=\frac{h_\pm}{(1-\lambda_\pm)(1+V_\pm/(k+1))
                         +\lambda_\pm V_\pm/U_\pm}.
\]
Both ratios $V_\pm/U_\pm$ have real part at least $1/(1+\delta)$.
Hence $|W_\pm|\le h_\pm(1+\delta)$, and a nonzero eigenvector requires
$s\ne0$. Since $|V_\pm|\le(1+\delta)|A|$, the first line implies
\[
 |A|\bigl(1-\varepsilon(1+\delta)^2(h_++h_-)\bigr)
 \le 2(1+\delta)(h_++h_-).
\]
Thus for each fixed $n$ and bounded $c$ the closed right half-plane
requires only bounded $m,|z|$ as $\varepsilon\downarrow0$.

\emph{The first crossing.}
At $\varepsilon=0$, write $L_\pm=U_\pm/V_\pm$. The scalar linear
symbol is
\[
 D_l=A+\sum_\pm h_\pm(1-\zeta^{\pm l})P_\pm,\qquad
 P_\pm=\frac{L_\pm}{\lambda_\pm+(1-\lambda_\pm)L_\pm}.
\]
Explicitly,
\[
 P_+=1+\frac{\lambda_+\delta m}{A+(1-\lambda_+)\delta m},
 \qquad
 P_-=1-\frac{\lambda_-\delta m}{A+\lambda_-\delta m}.
\]
For $\Rea z\ge0$ their real parts are at least $1/(1+\delta)$,
and $|\Ima P_\pm|\le\delta/2$, using
$|y|/(x^2+y^2)\le1/(2x)$ for $x>0$. By conjugacy it suffices to
consider $0\le l\theta\le\pi$. The graph mean gives $D_0=A$.
For $l>0$,
\[
 \Rea D_l\ge m+(h_++h_-)(1-\cos(l\theta))
 \left(\frac1{1+\delta}-\frac{\delta}{2}\cot(l\theta/2)\right).
\]
Put $c_*=2(1+B)$. For $0\le c\le c_*+\xi$ and sufficiently small
fixed $\xi>0$, all $l\ge2$ are excluded for large $n$, since the
subtracted term is at most $(c_*+\xi)/(4B)<1$. At $l=1$ the bound
is $m+B/(1+\delta)-c/2$, excluding $m\ge4$. For $l=m=1$ the explicit
fractions and the drift identity give
$|A|\le |B+iB|+c/\cos(\theta/2)$ at any such root.

On fixed harmonics with $A\ne0$, the limit as $n\to\infty$ is
\[
 D_l^\infty=A+T_l,\qquad
 T_l=l^2B+ilB-ilcm/A.
\]
Indeed $P_\pm=1\pm\delta m/A+O(\theta^2)$, while
$h_\pm(1-\zeta^{\pm l})=O(1/\theta)$. The expansions hold locally
with derivatives in $z,c$. For $l=m=1$ the real-part bound excludes
roots before $c_*$ in the limiting symbol. At $c=c_*$ equality
requires $z=i$ since $\omega/(1+\omega^2)\le1/2$, and direct
substitution gives a zero there. At this zero
\[
 \partial_zD_1^\infty=2+B,\qquad
 \Rea\frac{dz}{dc}=\frac{1}{2(2+B)}>0 .
\]
The implicit function theorem continues this simple crossing to
$c_n\to c_*$. Compactness and the preceding exclusions rule out
additional roots in the closed right half-plane up to the crossing:
any competing sequence would approach the same simple zero and violate
local uniqueness or transversality. At fixed sufficiently large $n$ the
fast-mode bound gives the same conclusion for small positive
$\varepsilon$, with crossing $c_{n,\varepsilon}\to c_n$. Homogeneous
stability on the mass tangent follows from Theorem~\ref{thm:private-graph}. At $c=0$ all nonconstant modes are stable by
equal diffusion.

\emph{Tuning the cubic.}
First take $\varepsilon\downarrow0$ at fixed $n$. At any fixed
harmonic write $r_\pm=-f_\pm/h_\pm$, so $v_\pm=h_\pm L_\pm r_\pm$.
Use $L_\pm=1$ at $m=z=0$. The exact limiting binding equation is
\[
 [1+(1-\lambda_\pm)(L_\pm-1)]r_\pm
     =s-\lambda_\pm[s r_\pm].
\]
The brackets on the left denote a scalar multiplier. At the finite
set of harmonics needed through order three, $L_\pm-1=O(\theta)$,
and this multiplier is $1+O(\theta^2)$. Consequently, as multilinear
coefficients through degree three,
\[
 r_\pm=s-\lambda_\pm s^2+\lambda_\pm^2s^3+O(\theta^2).
\]
This follows recursively by degree, bounding the coefficient error in
each of the finitely many products. The scalar substrate equation
multiplies these errors by at most $O(1/\theta)$, so they vanish.
For $q=0,1,2$ the output multiplier on the term of degree $q+1$,
before its alternating sign, has limit
\[
 \sum_\pm h_\pm(1-\zeta^{\pm l})L_\pm\lambda_\pm^q
 \ \longrightarrow\ T_l+ilqQ,\qquad Q=B(a_+-a_-).
\]
Here $h_\pm\theta^2\to B$, and
$\lambda_\pm^q=1-qa_\pm\theta+O(\theta^2)$.
The mean constraint at $m=z=l=0$ simply sets $s=0$ in the fast limit.

Normalize the leading substrate wave as
$\zeta^j e^{it}\cos x$ plus its conjugate in the limiting calculation.
The constant-in-time quadratic substrate responses vanish: the graph
index is zero and either the mass fixes the mean or the symbol is
$D_0^\infty(0,4)=4$ with zero forcing. For the two second harmonics set
\[
 D_m^*=D_2^\infty(2i,m),\qquad T_m^*=T_2(2i,m),
 \qquad m=0,4,
\]
at $c=c_*$. Their substrate coefficients are
$(T_m^*+2iQ)/(2D_m^*)$. At resonance put $T=T_1(i,1)=-(1+i)$.
Projecting onto the first cosine and dividing by the simple-root
derivative gives the limiting Hopf cubic
\[
 (2+B)c_3=
 (T+iQ)\left(\frac{T_0^*+2iQ}{D_0^*}
        +\frac{T_4^*+2iQ}{2D_4^*}\right)
 -\frac94(T+2iQ).
\]
Indeed the two ordered quadratic products have spatial weights $1$
and $1/2$ after the factor $1/2$ from $\cos^2x$, and the three cubic
products each have first cosine coefficient $3/4$. The scalar residue
is the one in Section~\ref{sec:pdehopf}. Since
$\Rea D_0^*=4B$ and $\Rea D_4^*=12(1+B)/5$, the coefficient of $Q^2$
in $(2+B)\Rea c_3$ is
\[
 -2\Rea\left(\frac1{D_0^*}+\frac1{2D_4^*}\right)<0 .
\]
Choose fixed $a_+>a_->0$ with difference sufficiently large.

\emph{Return and order of choices.}
All harmonic eliminations used for this cubic are regular in the
ordered limits. For fixed $n$ the mean mass equations at zero frequency
first set $s=0$ at $\varepsilon=0$ in the graph mean and determine the
two complex responses by the binding equations. At nonzero graph index
the homogeneous zero-frequency symbol has positive real part
$(h_++h_-)(1-\cos(l\theta))$. At frequency twice the critical frequency
the homogeneous enzyme pivots are nonzero and the indicated scalar
second harmonic has nonzero limiting real part. The other second-order
solves are on $m=4$, and the critical pole is simple. Hence convergence
of these solves and of the residue gives a strictly negative real cubic
first for large $n$ in the fast limit and then for small positive
$\varepsilon$ depending on $n$. Section~\ref{sec:pdehopf} now gives
positive orbitally stable standing waves on the high-contrast side.
The kinetics and all masses stay fixed along the crossing.

Finally choose $B>1$ so $2\pi(1+1/B)<K$, then the saturation difference,
then $n$ sufficiently large. Since $n\delta_n\to\pi c_*/B$
in the fast limit, choose $\varepsilon>0$ so small that the finite
crossing and a supercritical neighborhood remain below $K/n$ in excess
contrast. Taking $n=\lceil K/\eta\rceil$ and then $K\downarrow2\pi$
proves the bound.
\end{proof}

\section{A path construction at small contrast}
\label{sec:contrast-path}

Let $N_{\rm path}(\eta)$ denote the minimum in Theorem~A restricted
to bidirectional paths with two diffusivities. Without a closing edge
we can still accumulate phase by eliminating successive edges. The
two ends carry the slow substrate dynamics.

\begin{theorem}[A path upper bound]
Put $c_*=\min_{r>0}(\pi-\arctan r)(r+1/r)$. Then
\[
  \limsup_{\eta\downarrow0}\eta N_{\rm path}(\eta)\le c_*/2<3\pi/4.
\]
\end{theorem}

\begin{proof}
The derivative of the function minimized above has the sign of
$(\pi-\arctan r)(r^2-1)-r$. This expression is negative up to $1$,
strictly increasing thereafter and positive at $3/2$. Thus the unique
minimizer $w$ satisfies
\[
 1<w<3/2,\qquad c_*=\frac{1+w^2}{w^2-1}<3\pi/2,
 \qquad H:=\sqrt{1+w^2}\exp(-c_* /(1+w^2)).
\]
The strict bound on $c_*$ follows by comparison with $r=1$.

\emph{Finite kinetics.}
On $1,\ldots,n$ with $n\ge3$ write $i^\pm$ for the edge from $i$ to
$i\pm1$ whenever present. Choose $0<\alpha<1$ and $M>0$ and set
\[
 h_1^+=H\alpha^{-(n-2)},\qquad
 h_i^-=M,\quad h_i^+=\alpha M\quad(1<i<n),\qquad h_n^-=\alpha.
\]
For each edge $e$ use catalytic rate $k=1/\eps$, unbinding rate one,
binding rate $(k+1)\lambda_e/(1-\lambda_e)$ with
$\lambda_e=1-\eps h_e\in(0,1)$, and
\[
 S_i^*=C_e^*=1,\qquad E_e^*=\eps h_e/\lambda_e.
\]
All catalytic fluxes equal $k$, so opposing fluxes balance.
All substrate diffusivities equal one. On forward edges the
diffusivities of $(E,C)$ are $(1+\delta,1)$ and on backward edges
$(1,1+\delta)$, where $\delta=c/(2n-3)$ and $0\le c\le c_*+1$.
Only $c$ varies at the bifurcation.

Write $S_i=1+s_i$, $C_e=1+\eps v_e$, $E_e=E_e^*+\eps f_e$.
For a temporal exponent $z$ and Neumann eigenvalue $m=j^2$ put
$A=z+m$, $q_X=z+md_X$. In harmonic calculations brackets denote the
coefficient of the output harmonic, so that products inside brackets
are taken before extracting that coefficient. Adding the outgoing
complex equations to the free substrate equation gives exactly
\begin{align*}
 A s_i+\eps\sum_{e:i\to l} q_{C_e}v_e
   &=J_{i-1}-J_i,\qquad
 J_i=v_i^+-v_{i+1}^-\ (1\le i<n),\quad J_0=J_n=0,\\
 q_{E_e}f_e&=-q_{C_e}v_e,\\
 (1-\lambda_e)(1+q_{C_e}/(k+1))v_e
   &=h_e s_i+\lambda_e f_e+\lambda_e[s_i f_e]\qquad(e:i\to l).
\end{align*}
At $z=m=0$ impose $f_e=-v_e$ and replace one redundant substrate
equation by $\sum_i s_i+\eps\sum_e v_e=0$, keeping the masses fixed.

\emph{Successive limits.}
First let $\eps\to0$ at fixed $n,\alpha,M$. With $\phi(s)=s/(1+s)$,
the binding equations give $f_e=-h_e[\phi(s_i)]$. Define
$L=1+\delta m/A$ with $L=1$ for $m=0$. Then
\[
 J_i=h_i^+L[\phi(s_i)]-h_{i+1}^-L^{-1}[\phi(s_{i+1})].
\]
In particular $L$ acts on the output harmonic. Next write
$b_i=M\phi(s_i)$ for the interior vertices, so $s_i=b_i/(M-b_i)$.
At $M^{-1}=0$ these interior substrates have zero deviation and the
currents $J_i$ have a common value $J$. Summing the substrate
equations gives $s_n=-s_1$, using the mass constraint at the mean.
Put $t=\alpha L^2$. The forward flux at each interior vertex equals
$t$ times the preceding forward flux minus $tJ$. Iteration yields
\[
 J\sum_{a=0}^{n-2}t^a
   =H L^{2n-3}[\phi(s_1)]-\alpha L^{-1}[\phi(s_n)].
\]
Thus despite the large first edge gain the endpoint equation
$A s_1+J=0$ is regular as $\alpha\to0$. At $\alpha=0$ it becomes
\[
 A s_1+H L^{2n-3}[\phi(s_1)]=0.
\]
Finally let $n\to\infty$. For $m\ge1$ the linear symbol tends to
\[
 D(z,m)=A+H\exp(cm/A).
\]
For $m=0$ use $D=z+H$, including at the constrained mean.

\emph{Excluding escaped modes.}
We justify the spectral limits on $\Rea z\ge0$, $m\ge1$. There
$|L|\le 1+\delta$ and both $L,L^{-1}$ have real part at least
$1/(1+\delta)$. Eliminating $f_e$ from the linear binding equation
gives a pivot of real part at least $\lambda_e/(1+\delta)$, hence
$|v_e|\le2(1+\delta)h_e|s_i|$ for sufficiently small $\eps$.
Since $|q_{C_e}|\le(1+\delta)|A|$, the storage term multiplied by
$\eps$ can be absorbed at a vertex maximizing $|s_i|$. The currents
therefore bound $|A|$ uniformly as $\eps\to0$ at fixed $n,\alpha,M$.

At $\eps=0$ the linear interior system for $b_i$ has diagonal
$A/M+L^{-1}+\alpha L$, subdiagonal $-\alpha L$ and superdiagonal
$-L^{-1}$. At $\alpha=0$ it is upper triangular with diagonal real
part bounded below by $1/(1+\delta)$, so for fixed $n$ its inverse
is uniformly bounded by back substitution. The same holds for all
sufficiently small $\alpha$ by a Neumann series. Thus
\[
 \max_i |b_i|\le C_n(h_1^++\alpha)\max(|s_1|,|s_n|).
\]
The endpoint equations now bound $|A|$ independently of $M$ at
fixed $n,\alpha$. At $M^{-1}=0$ the geometric sum in the current
formula is bounded away from zero for small $\alpha$, giving a
uniform bound as $\alpha\to0$. At $\alpha=0$ we have
$|A|\le H(1+\delta)^{2n-3}\le H e^c$ independently of $n$.
Since $|A|\ge m$, each of these bounds controls both $m$ and $z$
in its indicated limit.

\emph{First crossing.}
For $m\ge1$ the limiting symbol has no zero at $z=0$. A zero at
$z=imr$ with $r>0$ requires, for some integer $a\ge0$,
\[
 c=(\pi-\arctan r+2\pi a)(r+1/r),\qquad
 m\sqrt{1+r^2}=H\exp(c/(1+r^2)).
\]
Up to $c=c_*$ this forces $c=c_*$, $r=w$ and $m=1$. Conversely
these values give a root. There $D_z=1+c_*/A$ and
$dz/dc=A/(A+c_*)$ has strictly positive real part.

The compact bounds and simplicity isolate this crossing, with its
conjugate, on $[0,c_*+\xi]$ for some $\xi>0$. Indeed a sequence of
other imaginary roots approaching $c_*$ would converge along a
subsequence to one of these two roots, contradicting local uniqueness
for the two real equations in frequency and $c$. The same argument
returns the crossing successively to large finite $n$, small positive
$\alpha$, large finite $M$ and small positive $\eps$, keeping earlier
choices fixed. At each step the reduced equations converge with first
derivatives locally at the root. The interior and enzyme pivots just
bounded are invertible, and the sum of the endpoint rows after interior
elimination determines $s_n$ from $s_1$ since its limiting coefficient
is $A\ne0$. Thus the implicit function theorem preserves simplicity
and the positive crossing speed. No other imaginary roots appear,
by compactness at each step. For the finite system the homogeneous
mass tangent is strictly stable by Theorem~\ref{thm:private-graph}. At $c=0$ diffusion is scalar, so every
nonconstant mode starts strictly stable. Consequently the complementary
spectrum at the first crossing is strictly stable.

\emph{Sign of the cubic.}
Normalize the critical deviation in $s_1$ to $e^{iwt}\cos x$, with
its conjugate understood. In the limit put
\[
 U_{\ell,m}=\frac{i\ell w+m}{D(i\ell w,m)}
 \qquad(\ell=0,2,\quad m=0,4).
\]
In particular $U_{0,0}=0$ because the constrained mean equation is
$H[\phi(s_1)]_{0,0}=0$. Since $\phi(s)=s-s^2+s^3+O(s^4)$, the
quadratic correction is $1-U_{\ell,m}$ times the corresponding
coefficient of the square of the leading deviation. The square has
coefficients $1,1$ at the two zero-frequency harmonics and
$1/2,1/2$ at twice the frequency. Multiplication by $\cos x$ projects
the constant and $\cos(2x)$ onto the first mode with weights $1,1/2$.
Hence the resonant coefficient in $\phi(s_1)-s_1$ equals
\[
 \frac94-2\left(1+\frac{1-U_{0,4}}2\right)
 -(1-U_{2,0})-\frac{1-U_{2,4}}2
 =-\frac94+U_{0,4}+U_{2,0}+\frac{U_{2,4}}2.
\]
The scalar solvability factor is the negative of the nonlinear
multiplier divided by $D_z$, since a secular term $t e^{iwt}$
contributes $D_z(iw,1)e^{iwt}$ at resonance. Thus
\[
 c_3=\frac{(1+iw)^2}{1+iw+c_*}
 \left(-\frac94+U_{0,4}+U_{2,0}+\frac{U_{2,4}}2\right).
\]
The prefactor is positive imaginary by the minimizing identity for
$c_*$. Now $U_{0,4}$ is real and $U_{2,0}=2iw/(2iw+H)$ has positive
imaginary part. The argument of $U_{2,4}^{-1}-1$ is
\[
 -\frac{2c_* w}{4+w^2}-\arctan(w/2)
 \ \in\ (-18\pi/25-3/4,0)\subset(-\pi,0).
\]
Therefore $U_{2,4}$ also has positive imaginary part, giving
$\Rea c_3<0$.

These finite harmonic calculations pass through the same successive
limits. At the mean use the constrained equations above and at
$m=0$, $z=2iw$ use $f_e=-v_e$. The resulting scalar denominators are
$H$ and $2iw+H$. The $m=4$ denominators are nonzero by isolation.
At fixed $\alpha$ the interior substitution is analytic in $M^{-1}$
at zero, and after this limit the exact endpoint current is regular
in $\alpha$. Thus the quadratic solves and resonant projection,
including the derivative of the scalar symbol, converge in the stated
order. We may choose all four parameters to preserve the strict sign.

The reduction in Section~\ref{sec:pdehopf} now
gives positive, locally orbitally exponentially stable standing waves.
For any $C>c_*/2$ take $n=\lceil C/\eta\rceil$. Since the crossing
value of $c$ can be chosen to tend to $c_*$, the ratio
$1+c/(2n-3)$ is strictly below $1+\eta$ for all sufficiently small
$\eta$. Letting $C$ decrease to $c_*/2$ proves the assertion.
\end{proof}

\section*{Declarations}

\subsection*{Use of artificial intelligence}
During preparation of this work, the author used Fable (Claude Code),
Astra (OpenAI Codex) and Deep Review (Google) to assist with mathematical
exploration, proof development, manuscript revision and verification code.
The author reviewed and edited the content as needed and takes full
responsibility for the publication.

\subsection*{Competing interests}
The author declares no conflict of interest.

\subsection*{Data and code availability}
The reserved Zenodo DOI for this paper is
\href{https://doi.org/10.5281/zenodo.25840966}{\nolinkurl{10.5281/zenodo.25840966}}.
The archive \path{verification.tar.gz} contains the exact
verification programs and inputs for the two-state examples.
In the extracted directory containing \path{SHA256SUMS}, run
\texttt{make} to check the hashes and replay the calculations in
Section~\ref{sec:reproducibility}.

\bibliographystyle{plainurl}
\bibliography{references}

\end{document}